\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{graphicx,booktabs,array,microtype,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={A minimax characterization of the interleaving distance for merge trees},
  pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\anc}{\operatorname{anc}}
\graphicspath{{figures/}}
\begin{document}

\title[Minimax characterization of the interleaving distance]{A minimax characterization of the\\ interleaving distance for merge trees}

\author{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}

\date{December 8, 2026}

\subjclass[2020]{Primary 55N31; Secondary 05C05, 54E45, 68U05}
\keywords{Merge trees, real trees, interleaving distance, monotone maps, minimax formula, cophenetic matrices, attainment, exact certificates}

\begin{abstract}
We prove a scalar minimax formulation of Pegoraro's Conjecture~1 for merge trees. For finite trees, the interleaving distance is the minimum, over ancestor-preserving map pairs, of the maximum of two absolute height errors and two halved path-distance return errors, each measured by a supremum over the whole tree. An explicit ancestral raising construction converts every finite-cost pair into an interleaving at that cost. The same optimum is obtained from ancestor-preserving maps, continuous ancestor-preserving maps, or arbitrary continuous maps. We also obtain a one-sided certificate based on upward height errors and common ancestors. Both variational identities extend to arbitrary oriented real height trees as equalities of extended infima. The infima are attained at finite distance when every bounded closed height slab is compact, equivalently when the trees are complete with compact height fibers. Counterexamples show that either condition alone is insufficient, that unrestricted set maps destroy the identity, and that an inner minimum cannot replace the inner maximum. The established finite leaf-map formula provides exact certificates on edges and upper rays.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:p1-introduction}

A merge tree records how the connected components of the sublevel sets of a function are born and merge. Its height function provides a preferred upward direction and, once an unbounded ray is attached above the root, a unique ancestor of every point at every higher level. The interleaving distance compares two such height trees through two maps that shift every height by the same amount $\varepsilon$ and whose two composites move every point exactly $2\varepsilon$ upward. These equalities make the distance geometrically meaningful, but they are rigid: a pair of maps produced by a matching heuristic, a numerical optimizer or a combinatorial search usually satisfies them only approximately. It is therefore natural to ask which approximate errors of a candidate pair already determine the distance.

Pegoraro~\cite[Conjecture~1, p.~13041]{pegoraro2025} proposed such a characterization for finite merge trees: one should penalize the height discrepancy of each map and one half of the intrinsic path distance between each point and its image under the corresponding composite. The displayed formula places the four costs after a minimum over continuous monotone maps without an explicit inner aggregation. Its preceding definitions use maxima for the pointwise errors on the full trees; because the upper rays are unbounded, these maxima need not exist for an arbitrary candidate pair. The theorems below settle the scalar minimax formulation of this conjecture, identify the readings that fail, and extend the characterization from finite merge trees to oriented real height trees with infinitely many branches.

\subsection{The four costs}
\label{subsec:p1-intro-costs}

The geometric conventions are fixed in Section~\ref{sec:p1-preliminaries}; we recall only what is needed to state the results. For a merge tree $T$ with height $h_T$, write $x\preceq z$ when $z$ is an ancestor of $x$, write $x\vee z$ for the least common ancestor, and let $d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z)$ be the intrinsic path distance. A map $\alpha:T\to G$ is ancestor preserving if $x\preceq z$ implies $\alpha(x)\preceq\alpha(z)$. For maps $\alpha:T\to G$ and $\beta:G\to T$ put
\begin{align*}
 H_T^G(\alpha)&=\sup_{x\in T}|h_G(\alpha x)-h_T(x)|,
 &H_G^T(\beta)&=\sup_{y\in G}|h_T(\beta y)-h_G(y)|,\\
 D_T(\beta\alpha)&=\tfrac12\sup_{x\in T}d_T(x,\beta\alpha x),
 &D_G(\alpha\beta)&=\tfrac12\sup_{y\in G}d_G(y,\alpha\beta y),
\end{align*}
and let $\mathcal C(\alpha,\beta)$ be the maximum of these four numbers in $[0,+\infty]$. These formulas make sense for arbitrary maps; the admissible classes in the theorems below require ancestor preservation or continuity. The one-sided cost $\mathcal C_{\mathrm{up}}(\alpha,\beta)$ replaces the two absolute height errors by the positive parts of the upward height errors, and the two return distances by the heights $h_T(x\vee\beta\alpha x)-h_T(x)$ and $h_G(y\vee\alpha\beta y)-h_G(y)$ of the common ancestors above the starting points, again halved; it is defined in Section~\ref{sec:p1-one-sided}. Finally, for $\varepsilon\ge0$ an \emph{$\varepsilon$-interleaving} is a pair of continuous ancestor-preserving maps $A:T\to G$, $B:G\to T$ that raise every height by exactly $\varepsilon$ and whose composites $BA$ and $AB$ send every point to its unique ancestor $2\varepsilon$ higher; the \emph{interleaving distance} $d_I(T,G)$ is the infimum of the admissible $\varepsilon$ (Section~\ref{sec:p1-preliminaries}).

\subsection{Main results}
\label{subsec:p1-main-results}

The first theorem is the answer to the scalar form of Pegoraro's question.

\begin{introtheorem}[Minimax formula for finite merge trees]
\label{thm:p1-A}
Let $T$ and $G$ be finite merge trees with their upper rays. Then
\[
 d_I(T,G)=\min_{\alpha,\beta}\max\bigl\{H_T^G(\alpha),H_G^T(\beta),D_T(\beta\alpha),D_G(\alpha\beta)\bigr\},
\]
where the minimum may be taken over any of the following three classes: all ancestor-preserving pairs, continuous ancestor-preserving pairs, or all continuous pairs without an ancestor-preservation requirement. It is attained in each class. Moreover, if a pair has cost at most $\varepsilon<\infty$, then raising each image to height $h(x)+\varepsilon$ along its ancestral path defines an $\varepsilon$-interleaving by $1$-Lipschitz maps. The same holds for the one-sided cost $\mathcal C_{\mathrm{up}}$, which never exceeds $\mathcal C$ and can be strictly smaller for a fixed pair. In particular, Pegoraro's Conjecture~1~\cite[Conjecture~1]{pegoraro2025} holds when its four costs are combined by an inner maximum and measured by suprema over the full trees, whereas the reading with an inner minimum is false already for two-leaf trees with injective vertex heights.
\end{introtheorem}

The proof of Theorem~\ref{thm:p1-A} is completed in Section~\ref{rt:p1:continuous-section}, once the class of all continuous candidates has been treated. It assembles Proposition~\ref{thm:p1-monotone-minimax}, Corollary~\ref{cor:p1-one-sided-minimax} and Proposition~\ref{prop:p1-one-sided-comparison} for ancestor-preserving candidates, Proposition~\ref{rt:p1:continuous-minimax} and Corollary~\ref{rt:p1:continuous-attainment} for continuous candidates, and Propositions~\ref{prop:p1-translated-fork} and~\ref{prop:p1-fork-ray} for the two examples.

Pegoraro~\cite[Conjecture~1]{pegoraro2025} states the four costs and conjectures the characterization without an explicit inner scalar aggregation, while defining each pointwise error with a maximum; Theorem~\ref{thm:p1-A} proves the version with an inner maximum and suprema over the full trees. The choice of scalar aggregation is mathematically substantive: an inner minimum gives a false identity even for two-leaf trees with distinct vertex heights and root degree two (Proposition~\ref{prop:p1-translated-fork}). A bounded error on an upper ray need not attain its supremum, so the pointwise-maximum convention does not define every candidate cost; its restricted finite optimum nevertheless agrees with the supremum formulation (Section~\ref{subsec:p1-why-suprema}). Agarwal et al.~\cite[arXiv v2, Section~2]{agarwal2018} and Beurskens et al.~\cite[Lemma~5 and Theorem~6]{beurskens2026} already convert relaxed upward maps into exact-shift maps; the new input here is that the return errors, measured in the intrinsic path metric, control the ancestral position of the return point, which is exactly what is needed to verify both composition identities.

The second theorem removes every finiteness hypothesis from the variational identity.

\begin{introtheorem}[Minimax formula on oriented real trees]
\label{thm:p1-B}
For any two oriented real height trees $T,G$, in the class defined in Section~\ref{rt:p1:section},
\[
 d_I(T,G)=\inf\mathcal C=\inf\mathcal C_{\mathrm{up}}\in[0,+\infty],
\]
the infima being taken over all ancestor-preserving pairs, over continuous ancestor-preserving pairs, or over all continuous pairs. No finiteness of the distance, compactness, separability or finite branching is assumed. In the ancestor-preserving class the initial maps need not be continuous; in the class of all continuous candidates they need not preserve ancestors. In contrast with the finite characterizations of Beurskens et al.~\cite[Lemma~5 and Theorem~6]{beurskens2026} and Gasparovic et al.~\cite[Theorem~4.1]{gasparovic2025}, no finite leaf set is required, and in contrast with Bauer, Bjerkevik and Fluhr~\cite[Theorem~1.3]{bauerBjerkevikFluhr2025}, no locally finite cell structure is required.
\end{introtheorem}

Its proof, in Section~\ref{rt:p1:continuous-section}, combines Propositions~\ref{rt:p1:minimax} and~\ref{rt:p1:continuous-minimax}.

Theorem~\ref{thm:p1-B} goes beyond the finite and locally finite characterizations. The finite-tree results of Beurskens et al.~\cite{beurskens2026} and Gasparovic et al.~\cite[Theorem~4.1]{gasparovic2025} rely on finitely many leaves, through complete up-maps or leaf-covering labelings with cophenetic matrices. The ancestor-preserving part of Theorem~\ref{thm:p1-B} has a pointwise proof, and both parts hold for real trees with infinitely many branch points and leaves, as considered by Duquesne and Winkel~\cite{duquesneWinkel2019} and by Perez~\cite{perez2022}. Bauer, Bjerkevik and Fluhr~\cite[Theorem~1.3]{bauerBjerkevikFluhr2025} also give variational identities for a possibly infinite, locally finite height-cell class of merge trees. The statement here concerns the two specified path-return minimax costs and the full oriented-real-tree class defined below; it does not require a finite leaf set or a locally finite cell decomposition.

The third theorem identifies when the infima are minima.

\begin{introtheorem}[Attainment under compact height slabs]
\label{thm:p1-C}
Let $T,G$ be oriented real height trees in which every bounded closed height slab $\{a\le h\le b\}$ is compact. This holds if and only if the trees are complete and every height fiber, that is, every set $\{h=t\}$ of points of one height, is compact. If $d_I(T,G)<\infty$, then there is an optimal interleaving, and both infima in Theorem~\ref{thm:p1-B} are attained by the same continuous pair. In particular, for compact rooted real-tree cores with attached upper rays (Section~\ref{subsec:p1-compact-cores}) the distance is finite and attained, and it is a metric on height-preserving isometry classes. This extends the existence of optimal interleavings for finite merge trees, due to Beurskens et al.~\cite[Theorem~6]{beurskens2026}, to trees with infinitely many leaves and branch points.
\end{introtheorem}

Its proof, at the end of Section~\ref{subsec:p1-compact-cores}, combines Propositions~\ref{rt:p1:slab-equivalence} and~\ref{rt:p1:attainment} with Corollaries~\ref{rt:p1:compact-core} and~\ref{rt:p1:metric}.

For finite trees, attainment is already known: it is stated in the earlier arXiv version of Gasparovic et al.~\cite[arXiv v2, Corollary~4.4]{gasparovic2025} and established by Beurskens et al.~\cite[Theorem~6]{beurskens2026}. Here finite attainment also follows from the finite leaf-map formula of Pineda Montoya et al.~\cite[Lemma~4.1]{pinedaLeaf2026}, reproduced as Theorem~\ref{thm:p1-exact-leaf-maps}. Theorem~\ref{thm:p1-C} gives attainment for trees with infinitely many leaves, where no finite search is available, under a hypothesis that is strictly weaker than compactness of all height sublevels: the oriented real line satisfies it.

The last theorem shows that the hypothesis of Theorem~\ref{thm:p1-C} cannot be split.

\begin{introtheorem}[Limits of completeness and compact fibers]
\label{thm:p1-D}
For every $\delta>0$ there are oriented real height trees with compact height fibers at interleaving distance $\delta$ that admit no $\delta$-interleaving, and there are complete separable oriented real height trees, countably branching stars (Section~\ref{subsec:p1-stars}), at positive finite interleaving distance that admit no optimal interleaving. The finite analogues of these stars have exactly computable, attained distances whose values converge to that of the infinite pair, although the finite trees stay at interleaving distance one from the infinite ones.
\end{introtheorem}

Its proof, at the end of Section~\ref{sec:p1-nonattainment}, combines Propositions~\ref{rt:p1:open-ray-nonattainment}, \ref{rt:p1:complete-star-nonattainment}, \ref{rt:p1:finite-star-values} and~\ref{rt:p1:finite-star-nonconvergence}. Completeness alone and compactness of fibers alone are therefore each insufficient for attainment, and the slab condition of Theorem~\ref{thm:p1-C} cannot be weakened to either of its two halves.

\subsection{Method}
\label{subsec:p1-method}

The construction behind Theorems~\ref{thm:p1-A} and~\ref{thm:p1-B} is explicit. Given a bound $\varepsilon$ on the costs of an ancestor-preserving pair, each image is raised to the height of its source point plus $\varepsilon$. The height inequalities guarantee that the raised points exist, and order preservation is inherited. An exact height shift together with ancestor preservation forces the $1$-Lipschitz bound for the intrinsic metrics, so continuity of the corrected maps is automatic. The decisive step is the inequality $h_T(x\vee z)-h_T(x)\le d_T(x,z)$: a return error of at most $2\varepsilon$ places the common ancestor of a point and its return below height $h_T(x)+2\varepsilon$, and uniqueness of ancestors at a fixed height then identifies the raised composite with the exact shift $x\mapsto x^{\uparrow2\varepsilon}$. Both composition identities are verified at every point, including the upper rays. The argument uses only upward height bounds and common-ancestor return bounds, which is why the one-sided cost gives the same optimal value. For continuous candidates that do not preserve ancestors, the image of each ancestral segment is connected and contains the arc between its endpoint images. This gives the corresponding common-ancestor height bounds and makes the raised maps ancestor preserving; Section~\ref{rt:p1:continuous-section} verifies the two return identities in this case separately.

For finite trees, Section~\ref{sec:p1-exact-leaf-maps} reproduces the finite formula of Pineda Montoya et al.~\cite[Lemma~4.1]{pinedaLeaf2026} with its complete proof: every pair of maps between the leaf sets has a computable cost, every such pair extends to an interleaving of that cost, and every interleaving induces a pair of no larger cost. Attainment then follows from minimizing over a finite set, without any compactness argument in a space of maps. Section~\ref{sec:p1-certificates} adds a leaf-covering relation certificate and shows how finitely many vertex images determine the maps on every edge and ray.

Attainment for infinite trees in Theorem~\ref{thm:p1-C} uses a different argument. Exact interleaving maps are uniformly $1$-Lipschitz, compact target slabs keep pointwise image sequences in compact sets, and compact source slabs provide a countable dense set. A diagonal extraction produces limiting maps, and both return identities pass to the limit after controlling compositions in which the inner and outer maps vary simultaneously.

Figure~\ref{fig:p1-dependencies} shows how the results depend on each other. Each of Theorems~\ref{thm:p1-A}--\ref{thm:p1-D} is proved by assembling the propositions in its row; the arrows between rows show where an argument for one theorem is reused for another.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000},
  res/.style={draw, rounded corners=2pt, align=center, text width=4.3cm, inner sep=3pt, minimum height=0.95cm},
  low/.style={draw, rounded corners=2pt, align=center, text width=3.4cm, inner sep=3pt, minimum height=0.95cm},
  main/.style={draw, very thick, rounded corners=2pt, align=center, text width=2.8cm, inner sep=3pt, minimum height=0.95cm, fill=black!7},
  dep/.style={-{Stealth[length=1.8mm]}, semithick},
]
\node[low]  (t31)  at (1.85, 0)      {Theorem~\ref{thm:p1-exact-leaf-maps}\\ finite leaf-map formula};
\node[res]  (p41)  at (7.0, 0.72)    {Prop.~\ref{thm:p1-monotone-minimax}, Cor.~\ref{cor:p1-one-sided-minimax}, Prop.~\ref{prop:p1-one-sided-comparison}\\ raising; one-sided cost};
\node[res]  (ex7)  at (7.0, -0.72)   {Props.~\ref{prop:p1-ray-distance}--\ref{prop:p1-fork-ray}\\ rays; inner minimum; fork};
\node[main] (thA)  at (12.05, 0)     {\textbf{Theorem~\ref{thm:p1-A}}\\ finite trees};
\node[low]  (l8)   at (1.85, -2.75)  {Lemmas~\ref{rt:p1:exact-height}, \ref{rt:p1:connected-arcs}\\ exact-height maps; arcs};
\node[res]  (p82)  at (7.0, -2.75)   {Props.~\ref{rt:p1:minimax}, \ref{rt:p1:continuous-minimax}, Cor.~\ref{rt:p1:continuous-attainment}\\ ancestor-preserving and continuous candidates};
\node[main] (thB)  at (12.05, -2.75) {\textbf{Theorem~\ref{thm:p1-B}}\\ oriented real trees};
\node[low]  (c8)   at (1.85, -4.5)   {Prop.~\ref{rt:p1:slab-equivalence}, Lemma~\ref{rt:p1:map-compactness}\\ compact slabs; limits of maps};
\node[res]  (p810) at (7.0, -4.5)    {Prop.~\ref{rt:p1:attainment}, Cors.~\ref{rt:p1:compact-core}, \ref{rt:p1:metric}\\ optimal interleavings; compact cores};
\node[main] (thC)  at (12.05, -4.5)  {\textbf{Theorem~\ref{thm:p1-C}}\\ attainment};
\node[low]  (l9)   at (1.85, -6.25)  {Lemmas~\ref{rt:p1:star-geometry}--\ref{rt:p1:close-length-bijection}\\ stars; paired branches};
\node[res]  (p9)   at (7.0, -6.25)   {Props.~\ref{rt:p1:open-ray-nonattainment}, \ref{rt:p1:complete-star-nonattainment}--\ref{rt:p1:finite-star-nonconvergence}\\ open ray; complete and finite stars};
\node[main] (thD)  at (12.05, -6.25) {\textbf{Theorem~\ref{thm:p1-D}}\\ limits of attainment};
\draw[dep] (t31.east) -- (p41.west);
\draw[dep] (t31.east) -- (ex7.west);
\draw[dep] (p41.east) -- (thA.west);
\draw[dep] (ex7.east) -- (thA.west);
\draw[dep] (t31.south) -- ++(0,-0.95) -| ([xshift=-1.2cm]p82.north);
\draw[dep] ([xshift=1.2cm]p82.north) -- ++(0,0.55) -| (thA.south);
\draw[dep] (l8) -- (p82);
\draw[dep] (p82) -- (thB);
\draw[dep] (l8) -- (c8);
\draw[dep] (c8) -- (p810);
\draw[dep] (p82) -- (p810);
\draw[dep] (p810) -- (thC);
\draw[dep] (l9) -- (p9);
\draw[dep] (p9) -- (thD);
\draw[dep] ([yshift=-2mm]l8.west) -- ++(-0.35,0) |- ([yshift=2mm]l9.west);
\draw[dep] ([yshift=-2mm]p82.east) -- ++(0.45,0) |- ([yshift=2mm]p9.east);
\end{tikzpicture}
\caption{Dependence between the results. An arrow points from a group of results to a group whose proofs use it. Lemmas~\ref{lem:p1-common-height}--\ref{lem:p1-shift-commutation}, on ancestors at a common height and exact height shifts, are used in almost every proof and are not drawn.}
\label{fig:p1-dependencies}
\end{figure}

\subsection{Relation to earlier work}
\label{subsec:p1-relation}

The ancestor geometry used here has established antecedents. Agarwal et al.~\cite[arXiv v2, Section~2]{agarwal2018} discuss relaxed upward maps and their conversion to maps with an exact shift. Beurskens et al.~\cite[Lemma~5 and Theorem~6]{beurskens2026} characterize the interleaving distance through complete up-maps and prove existence of optimal interleavings for finite trees. Gasparovic et al.~\cite[Theorem~4.1]{gasparovic2025} relate interleavings to finite leaf-covering labelings and their cophenetic matrices. Their arXiv v2, Corollary~4.4, states attainment, while Corollary~4.4 in the journal version concerns intrinsicness. We keep these version-dependent statements distinct. The exact finite leaf-map formula used below is already stated in Pineda Montoya et al.~\cite[Section~4.1, Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026}; its diagonal constraints and halved return terms agree with ours. Its proof is reproduced here so that the attainment and sharp-certificate arguments can be read without another manuscript.

Bauer, Bjerkevik and Fluhr~\cite[Theorem~1.3]{bauerBjerkevikFluhr2025} identify the interleaving, functional distortion, functional contortion and universal distances on their merge-tree class. Their functional distortion uses the height-range metric
\[
 \Delta_T(x,z)=h_T(x\vee z)-\min\{h_T(x),h_T(z)\},
\]
which differs from the intrinsic path metric used here: for equal-height leaves whose common ancestor lies $a>0$ higher, the former distance is $a$ and the latter is $2a$. Functional distortion tests pairs in a correspondence induced by the two maps, whereas our return costs compare each point with its own composite image. Functional contortion uses connectedness in specified height bands. Thus the known equalities are important antecedents, but their fixed-pair objectives are not the four-error or one-sided objectives below. Their geometric definition assumes finitely many cells in each bounded height interval; our oriented-real-tree class permits arbitrary branching without that local finiteness. The results below specify the two costs, show how either cost corrects a candidate pair to an exact interleaving, and separate the variational identity from the hypotheses for attainment.

Real trees and the passage from continuous data to trees are established frameworks. Duquesne and Winkel~\cite{duquesneWinkel2019} study hereditary growth of real trees and L\'evy forests, and Perez~\cite{perez2022} develops the relation between $C^0$-persistent homology and trees. The real-tree setting and the root-distance height construction are not claimed as new; the statements proved here concern the minimax costs, their explicit correction, and the hypotheses for attainment.

The finite enumeration of Section~\ref{sec:p1-exact-leaf-maps} is an exact certificate for small inputs. It is not presented as the first exact interleaving algorithm, nor as a polynomial-time algorithm; exact computational approaches and a practical implementation already exist, see Beurskens et al.~\cite{sea2026}. The already established leaf-map formula~\cite[Lemma~4.1]{pinedaLeaf2026} is included, with its full proof, to make the attainment and certificate arguments self-contained. No probability measures, optimal transport assumptions or conclusions from numerical sampling are used in any proof. The transport side of the comparison between Gromov--Wasserstein and interleaving distances, raised by Pegoraro and Secchi~\cite[Remark~7]{pegoraroSecchi2026}, is treated in the companion manuscripts~\cite{compII,compIII}.

\subsection{Organization}
\label{subsec:p1-organization}

Section~\ref{sec:p1-preliminaries} fixes the conventions for finite trees and proves that exact-shift maps are $1$-Lipschitz. Section~\ref{sec:p1-exact-leaf-maps} proves the finite leaf-map formula and its metric consequences. Sections~\ref{sec:p1-monotone-minimax} and~\ref{sec:p1-one-sided} prove Theorem~\ref{thm:p1-A} for ancestor-preserving candidates, with the four-error and with the one-sided cost. Section~\ref{sec:p1-certificates} gives leaf-covering certificates, and Section~\ref{sec:p1-examples} contains the examples on the inner minimum, the suprema and the one-sided improvement. Section~\ref{rt:p1:section} proves Theorems~\ref{thm:p1-B} and~\ref{thm:p1-C}, including the continuous-candidate extension, which completes the proof of Theorem~\ref{thm:p1-A}, and the counterexample for unrestricted set maps; Section~\ref{sec:p1-nonattainment} proves Theorem~\ref{thm:p1-D}, Section~\ref{sec:p1-scope} draws the conclusions of Theorems~\ref{thm:p1-A}--\ref{thm:p1-D}, and Section~\ref{sec:p1-code} describes the archived code that checks the explicit examples.

\section{Geometric conventions and exact-height maps}
\label{sec:p1-preliminaries}
This section fixes the finite trees with their upper rays, their intrinsic metric and the interleaving distance, and proves that an exact height shift forces continuity. These facts are used in every later argument.

\subsection{Finite trees with an upper ray}
The objects compared throughout Sections~\ref{sec:p1-preliminaries}--\ref{sec:p1-examples} are finite trees with a height function and an unbounded ray above the root. This subsection fixes them, their ancestor order and their intrinsic metric.

A finite rooted tree is a finite nonempty connected graph without
cycles, together with a distinguished vertex called the root. The
unique simple path from a nonroot vertex to the root determines its parent;
vertices for which it is the parent are its children. Its geometric
realization replaces each graph edge by a closed interval, identifying
interval endpoints at their vertices.

Throughout, a \emph{finite merge tree} is this geometric realization,
equipped with a continuous real
height function that increases strictly along every nonconstant
segment toward the root, together with an infinite ray attached at
the root and parameterized by all greater heights. Each finite edge
is parameterized by its height interval. A tree consisting of one
finite vertex is permitted; after the ray is attached it is a
one-leaf ray. A finite vertex with one child may be retained or
suppressed without changing the geometric height tree.

For a tree $T$ with height function $h_T$, the ancestors of a point
$x$ are the points on its path toward the finite root and then along
the attached upper ray, including $x$ itself. Write $x\preceq z$
when $z$ is an ancestor of $x$; equivalently, $x$ is a descendant of
$z$. A leaf is a minimal point for this order: it has no distinct
descendant.
Every point has at least one descendant leaf. For a point in the
finite part, follow descendant edges until a terminal vertex is
reached; finiteness prevents an infinite descent. A point on the
upper ray has the same descendant leaves as the finite root.

The ancestral rays above two points eventually coincide, since both
contain the ray above the finite root. Their common part is a closed
ancestral ray with a unique initial point: in the finite part this
follows from uniqueness of simple paths in a tree, and on the upper
ray it follows from the usual order of a real interval. This initial
point is their \emph{least common ancestor}, abbreviated LCA, and is
denoted $x\vee z$. In particular, $x\vee x=x$.
For any $t\ge h_T(x)$, the point $x$ has a unique ancestor at height
$t$, denoted $\anc_T(x,t)$. Existence follows by following the
ancestral path and then, when necessary, the upper ray. Uniqueness
follows from strict increase of height on that path. For $s\ge0$,
write
\[
 x^{\uparrow s}=\anc_T(x,h_T(x)+s).
\]
In particular, $x^{\uparrow0}=x$, and uniqueness gives
$(x^{\uparrow s})^{\uparrow t}=x^{\uparrow(s+t)}$ for $s,t\ge0$.

The length of an ancestral segment is its increase in height. The
associated intrinsic path metric is
\begin{equation}
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
 \label{eq:p1-path-height}
\end{equation}
Indeed, the unique path from $x$ to $z$ first travels from $x$ to
$x\vee z$ and then from that point to $z$. Its two lengths are
$h_T(x\vee z)-h_T(x)$ and $h_T(x\vee z)-h_T(z)$. Both are
nonnegative, and their sum is the displayed expression. This is the
usual path metric: it is nonnegative, vanishes only when both
nonnegative segment lengths vanish and hence $x=z$, and is symmetric.
For a third point $w$, concatenating the paths from $x$ to $w$ and
from $w$ to $z$ produces a path of length $d_T(x,w)+d_T(w,z)$.
The unique simple path from $x$ to $z$ is obtained by removing any
retraced segments, so its length is no greater. This proves the
triangle inequality. The metric induces the usual geometric tree
topology: on an edge it is the interval topology,
and a metric neighborhood at a vertex consists of short intervals in
each incident edge. The same description holds at the attachment of
the upper ray. Use the corresponding notation $h_G,d_G,\anc_G$
for a second tree $G$. The symbols $\preceq$, $\vee$, and
$\uparrow s$ are interpreted in the tree containing their arguments;
we never compare points from different trees by $\preceq$.

The following elementary facts about ancestors are used in almost
every proof below, so they are isolated in a lemma. None of them
requires distinct heights at incomparable points.

\begin{lemma}[Ancestors at a common height]
\label{lem:p1-common-height}
Let $x,z$ be points of a finite merge tree $T$.
\begin{enumerate}
\item If $p,q$ are ancestors of $x$, then $p\preceq q$ if and only if
      $h_T(p)\le h_T(q)$. In particular, two ancestors of $x$ with
      the same height are equal.
\item If $x,z\preceq w$, then $x\vee z\preceq w$.
\item If $t\ge h_T(x\vee z)$, then
      $\anc_T(x,t)=\anc_T(z,t)=\anc_T(x\vee z,t)$.
\item If $w$ is an ancestor of $x$ and $t\ge h_T(w)$, then
      $\anc_T(x,t)=\anc_T(w,t)$; in particular $w\preceq\anc_T(x,t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Following the ancestral path of $x$ and then the upper ray, the height increases strictly and takes every value $t\ge h_T(x)$ exactly once. The ancestors of the point reached at height $t$ are the points of this path beyond it. Hence
\[
 \{\text{ancestors of }x\}=\{\anc_T(x,t):t\ge h_T(x)\},\qquad
 \anc_T(x,t)\preceq\anc_T(x,t')\iff t\le t' .
\]
For two ancestors $p,q$ of $x$ this gives $p=\anc_T(x,h_T(p))$ and $q=\anc_T(x,h_T(q))$, and therefore
\[
 p\preceq q\iff h_T(p)\le h_T(q).
\]
If $h_T(p)=h_T(q)$, both inequalities hold, so $p\preceq q\preceq p$ and $p=q$.

(2) By the definition of the least common ancestor in Section~\ref{sec:p1-preliminaries}, the common ancestors of $x$ and $z$ form the closed ancestral ray with initial point $x\vee z$:
\[
 \{w:\ x\preceq w\text{ and }z\preceq w\}=\{\anc_T(x\vee z,t):t\ge h_T(x\vee z)\}.
\]
A common ancestor $w$ is therefore an ancestor of $x\vee z$, that is, $x\vee z\preceq w$.

(3) Put $q=\anc_T(x\vee z,t)$, which exists because $t\ge h_T(x\vee z)$. Then
\[
 x\preceq x\vee z\preceq q,\qquad z\preceq x\vee z\preceq q,\qquad h_T(q)=t,
\]
so $q$ is an ancestor of $x$ and of $z$ at height $t$. By part~(1), $q=\anc_T(x,t)$ and $q=\anc_T(z,t)$.

(4) The point $\anc_T(w,t)$ satisfies
\[
 x\preceq w\preceq\anc_T(w,t),\qquad h_T\bigl(\anc_T(w,t)\bigr)=t,
\]
so it is an ancestor of $x$ at height $t$, and part~(1) gives $\anc_T(w,t)=\anc_T(x,t)$. In particular $w\preceq\anc_T(x,t)$.
\end{proof}

Part~(3) is the form in which the lemma is mostly used: two points
whose least common ancestor lies at height at most $t$ have the same
ancestor at height $t$. In the language of merge trees, their
branches have merged by height $t$.

\subsection{Interleavings}
The interleaving distance is defined by pairs of maps with an exact height shift and exact composites. The composition convention and the class of maps are fixed first.

For maps $F_1:X_1\to X_2$ and $F_2:X_2\to X_3$, composition is written
$F_2F_1=F_2\circ F_1$, so $(F_2F_1)(x)=F_2(F_1(x))$: the rightmost
map is applied first. When a letter already denotes a tree, it is not reused for a
map in that argument. The identity map on a set $X$, denoted
$\mathrm{id}_X$, sends every point to itself.

A map $F:T\to G$ is \emph{ancestor preserving}, or \emph{monotone},
if $x\preceq z$ implies $F(x)\preceq F(z)$. Unless continuity is
explicitly imposed, monotonicity alone is meant. A
\emph{height-preserving ancestor isomorphism} is a bijection that
preserves height and for which both the map and its inverse preserve
ancestors.

For $\varepsilon\ge0$, an \emph{$\varepsilon$-interleaving} is a pair
of continuous ancestor-preserving maps $A:T\to G$ and $B:G\to T$
such that, for every $x\in T$ and $y\in G$,
\begin{align}
 h_G(A(x))&=h_T(x)+\varepsilon,&
 h_T(B(y))&=h_G(y)+\varepsilon,
 \label{eq:p1-interleaving-height}\\
 B(A(x))&=x^{\uparrow2\varepsilon},&
 A(B(y))&=y^{\uparrow2\varepsilon}.
 \label{eq:p1-interleaving-composition}
\end{align}
The \emph{interleaving distance} is
\[
 d_I(T,G)=\inf\{\varepsilon\ge0:
             \text{an $\varepsilon$-interleaving exists}\}.
\]
The infimum of an empty set is initially interpreted as $+\infty$.
The finite formula in Section~\ref{sec:p1-exact-leaf-maps} will show
that this set is nonempty and that its infimum is attained.

\subsection{Automatic continuity and shift compatibility}
An exact height shift combined with ancestor preservation already controls the metric behavior of a map. This is why no continuity is required of the candidate maps in the minimax formulas.

\begin{lemma}[Exact height shift implies a Lipschitz bound]
\label{lem:p1-exact-shift-lipschitz}
Suppose $F:T\to G$ preserves ancestors and satisfies
$h_G(F(x))=h_T(x)+c$ for a fixed real number $c$ and all $x\in T$.
Then
\[
 d_G(F(x),F(z))\leq d_T(x,z)
 \qquad\text{for all }x,z\in T.
\]
In particular, $F$ is continuous.
\end{lemma}

\begin{proof}
Put $w=x\vee z$. Both $x\preceq w$ and $z\preceq w$ hold.
Ancestor preservation therefore gives $F(x)\preceq F(w)$ and
$F(z)\preceq F(w)$.  Thus $F(w)$ is a common ancestor of $F(x)$ and
$F(z)$, so their least common ancestor lies below it:
\[
 F(x)\vee F(z)\preceq F(w),
 \qquad
 h_G(F(x)\vee F(z))\leq h_G(F(w)).
\]
Using \eqref{eq:p1-path-height} and then the exact height shift gives
\begin{align*}
 d_G(F(x),F(z))
 &=2h_G(F(x)\vee F(z))-h_G(F(x))-h_G(F(z))\\
 &\leq2h_G(F(w))-h_G(F(x))-h_G(F(z))\\
 &=2(h_T(w)+c)-(h_T(x)+c)-(h_T(z)+c)\\
 &=2h_T(w)-h_T(x)-h_T(z)\\
 &=d_T(x,z).
\end{align*}
This inequality is the stated $1$-Lipschitz bound. In particular,
for any $x\in T$ and any tolerance $r>0$, every $z$ satisfying
$d_T(x,z)<r$ also satisfies $d_G(F(x),F(z))<r$. This is continuity
at $x$ in the path-metric topology. Since $x$ was arbitrary, $F$
is continuous on the whole tree, and that topology is the ordinary
geometric topology of the finite tree and its ancestral ray.
\end{proof}

\begin{lemma}[Commutation with ancestral shifts]
\label{lem:p1-shift-commutation}
Suppose $F:T\to G$ preserves ancestors and
$h_G(F(x))=h_T(x)+c$ for a fixed real number $c$. Then
\[
 F(x^{\uparrow s})=F(x)^{\uparrow s}
 \qquad(x\in T,\ s\ge0).
\]
\end{lemma}

\begin{proof}
Since $x\preceq x^{\uparrow s}$, the image
$F(x^{\uparrow s})$ is an ancestor of $F(x)$. Its height is
$h_T(x)+s+c=h_G(F(x))+s$. The unique ancestor of $F(x)$ at this
height is $F(x)^{\uparrow s}$, proving the identity.
\end{proof}

\subsection{Notation and proof order}
For reference, the notation fixed so far is collected here, followed by the logical order in which the main results are proved.

The symbols in the following table have all been defined above.
Additional symbols are introduced immediately before their first use;
in particular, leaf indices and the four variational costs are not
needed for the preliminary lemmas.

\begin{center}
\begin{tabular}{@{}p{0.25\linewidth}p{0.68\linewidth}@{}}
\toprule
Notation & Meaning \\
\midrule
$h_T(x)$ & Height of a geometric point $x$ of $T$. \\
$x\preceq z$ & $z$ is an ancestor of $x$, including $z=x$. \\
$x\vee z$ & Least common ancestor of $x$ and $z$ in one tree. \\
$\anc_T(x,t)$ & Ancestor of $x$ at absolute height $t\ge h_T(x)$. \\
$x^{\uparrow s}$ & Ancestor of $x$ at height $h_T(x)+s$, for $s\ge0$. \\
$d_T(x,z)$ & Intrinsic path distance in one geometric tree. \\
$d_I(T,G)$ & Infimum of the nonnegative interleaving parameters. \\
$F_2F_1$ & Composition: apply $F_1$ first and $F_2$ second. \\
\bottomrule
\end{tabular}
\end{center}

The dependency order is as follows. Lemma~\ref{lem:p1-common-height}
and the two exact-height lemmas above use only the tree geometry. The finite leaf-map theorem next constructs
interleavings and proves attainment using those lemmas, without a
minimax theorem. The minimax proof then uses that independent
attainment result. Corollary~\ref{cor:p1-one-sided-minimax} uses the same raising
construction and finite attainment. Finally, the relation certificate
and examples use only the results already proved. This order avoids
using the minimax equality to justify its own minimizing maps.

\section{Finite leaf maps, exact distance, and attainment}
\label{sec:p1-exact-leaf-maps}
For finite trees, the interleaving distance is a minimum over finitely many pairs of maps between the two leaf sets. This section states and proves that formula, which gives finiteness and attainment of $d_I$ without any compactness argument, and derives the metric properties of $d_I$ from it.

Let $T$ and $G$ have the conventions of
Section~\ref{sec:p1-preliminaries}. Write $L(T)$ and $L(G)$ for their
sets of geometric leaves, and enumerate them as
\[
 L(T)=\{a_1,\ldots,a_n\},\qquad L(G)=\{b_1,\ldots,b_m\},
\]
with $n=|L(T)|\ge1$ and $m=|L(G)|\ge1$.
The vertical bars around a finite set denote its cardinality. Here and
below, $n,m$ are leaf counts, rather than names for common ancestors.
For $1\le i,k\le n$ and $1\le j,\ell\le m$, define the leaf
heights and \emph{cophenetic matrices} (matrices of LCA heights) by
\[
 u_i=h_T(a_i),\quad v_j=h_G(b_j),\quad
 U_{ik}=h_T(a_i\vee a_k),\quad V_{j\ell}=h_G(b_j\vee b_\ell).
\]
In particular, $U_{ii}=u_i$ and $V_{jj}=v_j$. An index map
$\sigma:\{1,\ldots,n\}\to\{1,\ldots,m\}$ chooses a target leaf for each
source leaf; an index map
$\tau:\{1,\ldots,m\}\to\{1,\ldots,n\}$ chooses a source leaf for each
target leaf. These
index maps need not be injective or surjective.

For a pair $(\sigma,\tau)$, let $E(\sigma,\tau)$ be the maximum of the following
seven finite collections of numbers:
\begin{align}
 &0,\label{eq:p1-leaf-E}\\
 &v_{\sigma(i)}-u_i &&(1\le i\le n),\nonumber\\
 &u_{\tau(j)}-v_j &&(1\le j\le m),\nonumber\\
 &V_{\sigma(i),\sigma(k)}-U_{ik} &&(1\le i,k\le n),\nonumber\\
 &U_{\tau(j),\tau(\ell)}-V_{j\ell} &&(1\le j,\ell\le m),\nonumber\\
 &\tfrac12\bigl(U_{i,\tau(\sigma(i))}-u_i\bigr) &&(1\le i\le n),\nonumber\\
 &\tfrac12\bigl(V_{j,\sigma(\tau(j))}-v_j\bigr) &&(1\le j\le m).\nonumber
\end{align}
The height inequalities in the second and third lines are also the diagonal
cases of the fourth and fifth lines. We display them separately to make the
construction and its existence conditions explicit. Every expression
is a finite real number, and the initial entry zero makes
$E(\sigma,\tau)$ nonnegative. For each of the $n$ source indices there
are $m$ choices for its image, so there are $m^n$ maps $\sigma$.
Independently there are $n^m$ maps $\tau$. Hence there are exactly
$m^n n^m\ge1$ candidate pairs.

The following formula is Pineda Montoya et al.~\cite[Section~4.1,
Lemma~4.1 and equation~(4.1)]{pinedaLeaf2026}, written with the
diagonal height constraints displayed separately. We retain the
complete proof because the subsequent minimax and certificate
arguments use both directions of the construction. The finite
formula and its enumeration are prior supporting results.

\begin{theorem}[Exact finite leaf-map formula]
\label{thm:p1-exact-leaf-maps}
For finite merge trees,
\[
 d_I(T,G)=\min_{\sigma,\tau}E(\sigma,\tau).
\]
The minimum ranges over $m^n n^m$ pairs of index maps. Every minimizing pair
constructs an interleaving attaining the distance.
\end{theorem}

\begin{proof}
We prove both directions, including the extension from leaves to the entire
trees.

\emph{Sufficiency.}
Fix index maps $\sigma,\tau$, and let $\varepsilon=E(\sigma,\tau)$. For a point
$x\in T$, choose a leaf $a_i\preceq x$. Define $A(x)$ to be the ancestor of
$b_{\sigma(i)}$ at height $h_T(x)+\varepsilon$. This point exists because
\[
 v_{\sigma(i)}\le u_i+\varepsilon\le h_T(x)+\varepsilon;
\]
the first inequality is the second line of \eqref{eq:p1-leaf-E}, and the
second holds because the height increases from the leaf $a_i$ to its
ancestor $x$.
If another leaf $a_k$ also lies below $x$, then
\[
 V_{\sigma(i),\sigma(k)}\le U_{ik}+\varepsilon
                         \le h_T(x)+\varepsilon.
\]
Here $U_{ik}=h_T(a_i\vee a_k)\le h_T(x)$ because $x$ is a common
ancestor of $a_i$ and $a_k$ (Lemma~\ref{lem:p1-common-height}(2)).
Thus the least common ancestor of the two chosen target leaves
$b_{\sigma(i)},b_{\sigma(k)}$ lies at height at most
$h_T(x)+\varepsilon$, and Lemma~\ref{lem:p1-common-height}(3) shows
that their ancestors at height $h_T(x)+\varepsilon$ are the same point.
This proves that $A$ is independent of the chosen leaf.

If $x\preceq z$, a leaf $a_i$ below $x$ is also below $z$. Using that
same leaf in both definitions, $A(x)$ and $A(z)$ are the ancestors of the
single point $b_{\sigma(i)}$ at the heights $h_T(x)+\varepsilon\le
h_T(z)+\varepsilon$, so $A(x)\preceq A(z)$ by
Lemma~\ref{lem:p1-common-height}(1). The map therefore preserves ancestor
order, and it has exact height shift
\[
 h_G(A(x))=h_T(x)+\varepsilon.
\]
An order-preserving map with this exact height shift is continuous. More
precisely, the path metric on a merge tree satisfies
\[
 d_T(x,z)=2h_T(x\vee z)-h_T(x)-h_T(z).
\]
Since $A(x\vee z)$ is an ancestor of both $A(x)$ and $A(z)$,
\begin{align*}
 d_G(A(x),A(z))
 &\le 2h_G(A(x\vee z))-h_G(A(x))-h_G(A(z))\\
 &=2h_T(x\vee z)-h_T(x)-h_T(z)=d_T(x,z).
\end{align*}
Hence $A$ is $1$-Lipschitz. For completeness, define $B(y)$ by choosing
$b_j\preceq y$ and taking the ancestor of $a_{\tau(j)}$ at height
$h_G(y)+\varepsilon$. It exists since
$u_{\tau(j)}\le v_j+\varepsilon\le h_G(y)+\varepsilon$.
If $b_\ell\preceq y$ is another choice, the fifth line of
\eqref{eq:p1-leaf-E} gives
$U_{\tau(j),\tau(\ell)}\le V_{j\ell}+\varepsilon\le h_G(y)+\varepsilon$,
where $V_{j\ell}\le h_G(y)$ because $y$ is a common ancestor of $b_j$ and
$b_\ell$. Lemma~\ref{lem:p1-common-height}(3) then shows that both
ancestors coincide. If $y\preceq w$, the same leaf below $y$ computes both
values, so $B(y)$ and $B(w)$ are ancestors of one source leaf at ordered
heights, and Lemma~\ref{lem:p1-common-height}(1) gives $B(y)\preceq B(w)$.
Finally $B(y\vee w)$ is a common ancestor of $B(y)$ and $B(w)$, so
\[
 d_T(B(y),B(w))
 \le2(h_G(y\vee w)+\varepsilon)-(h_G(y)+\varepsilon)
       -(h_G(w)+\varepsilon)=d_G(y,w).
\]
This proves continuity of $B$ and its exact height shift.

We next check the compositions. The leaf $b_{\sigma(i)}$ lies below $A(a_i)$.
It may therefore be used when evaluating $B$ at that point. Consequently,
$B(A(a_i))$ is the ancestor of $a_{\tau(\sigma(i))}$ at height
$u_i+2\varepsilon$. The sixth line of \eqref{eq:p1-leaf-E} says that
\[
 U_{i,\tau(\sigma(i))}\le u_i+2\varepsilon.
\]
Lemma~\ref{lem:p1-common-height}(3), applied to $a_i$ and
$a_{\tau(\sigma(i))}$ at height $t=u_i+2\varepsilon$, shows that their
ancestors at that height coincide. Thus $B(A(a_i))$ is precisely the
ancestor of $a_i$ at height $u_i+2\varepsilon$, that is,
$a_i^{\uparrow2\varepsilon}$.

For an arbitrary point $x\in T$, choose $a_i\preceq x$. Order preservation
of $A$ and then of $B$ gives $B(A(a_i))\preceq B(A(x))$, so $B(A(x))$ is an
ancestor of $a_i$. Its height is $h_T(x)+2\varepsilon$, by the two exact
height shifts. By Lemma~\ref{lem:p1-common-height}(1) it is therefore the
unique ancestor of $a_i$ at that height, and by
Lemma~\ref{lem:p1-common-height}(4), applied with $w=x$, this is also the
ancestor of $x$ at that height. We have proved
that $BA$ is the ancestral shift by $2\varepsilon$ on all of $T$.
For a target leaf $b_j$, its chosen source leaf $a_{\tau(j)}$ lies
below $B(b_j)$. Hence $A(B(b_j))$ is the ancestor of
$b_{\sigma(\tau(j))}$ at height $v_j+2\varepsilon$. The seventh line of
\eqref{eq:p1-leaf-E} gives
$V_{j,\sigma(\tau(j))}\le v_j+2\varepsilon$, so by
Lemma~\ref{lem:p1-common-height}(3) this ancestor equals
$b_j^{\uparrow2\varepsilon}$. If $y\in G$ and $b_j\preceq y$, then
$A(B(b_j))\preceq A(B(y))$ by the order preservation of both maps.
The latter point has height $h_G(y)+2\varepsilon$; by
Lemma~\ref{lem:p1-common-height}(1) and~(4) it is therefore the
unique ancestor of $b_j$, and also of $y$, at that height. Consequently
$AB(y)=y^{\uparrow2\varepsilon}$ on all of $G$.
Both composition identities hold, so $(A,B)$ is an
$\varepsilon$-interleaving.

\emph{Necessity.}
Conversely, suppose $(A,B)$ is any $\varepsilon$-interleaving. For each
$i$, choose a leaf $b_{\sigma(i)}\preceq A(a_i)$, and for each $j$, choose a
leaf $a_{\tau(j)}\preceq B(b_j)$. Because height cannot decrease when one passes to an ancestor,
these choices and the exact height shifts give
\[
 v_{\sigma(i)}\le h_G(A(a_i))=u_i+\varepsilon,
 \qquad
 u_{\tau(j)}\le h_T(B(b_j))=v_j+\varepsilon.
\]
Furthermore,
\[
 b_{\sigma(i)}\vee b_{\sigma(k)}
 \preceq A(a_i)\vee A(a_k)
 \preceq A(a_i\vee a_k).
\]
The first order comparison holds because
$A(a_i)\vee A(a_k)$ is a common ancestor of the two chosen target
leaves. The second holds because ancestor preservation makes
$A(a_i\vee a_k)$ a common ancestor of $A(a_i)$ and $A(a_k)$.
Taking heights and using the exact shift gives
$V_{\sigma(i),\sigma(k)}\le U_{ik}+\varepsilon$.
In the reverse direction,
\[
 a_{\tau(j)}\vee a_{\tau(\ell)}
 \preceq B(b_j)\vee B(b_\ell)\preceq B(b_j\vee b_\ell).
\]
Here $B(b_j)\vee B(b_\ell)$ is a common ancestor of the two
chosen source leaves, and $B(b_j\vee b_\ell)$ is a common ancestor
of $B(b_j),B(b_\ell)$. Taking heights and using the exact shift
gives $U_{\tau(j),\tau(\ell)}\le V_{j\ell}+\varepsilon$,
which verifies the fifth collection of inequalities.

For the composition constraints, ancestor preservation and the interleaving
identity give
\[
 a_{\tau(\sigma(i))}\preceq B(b_{\sigma(i)})
                \preceq B(A(a_i))=a_i^{\uparrow 2\varepsilon},
\]
where $a_i^{\uparrow 2\varepsilon}$ denotes the ancestor of $a_i$ obtained by
increasing its height by $2\varepsilon$. Thus this point is a common ancestor
of $a_i$ and $a_{\tau(\sigma(i))}$, and
$U_{i,\tau(\sigma(i))}\le u_i+2\varepsilon$. For the other composition constraint, the identity for $AB$ gives
\[
 b_{\sigma(\tau(j))}\preceq A(a_{\tau(j)})
                \preceq A(B(b_j))=b_j^{\uparrow 2\varepsilon},
\]
so $V_{j,\sigma(\tau(j))}\le v_j+2\varepsilon$.
Every quantity defining $E(\sigma,\tau)$ is therefore at most $\varepsilon$.

To pass from these implications to the equality, let
$e_* = \min_{\sigma,\tau}E(\sigma,\tau)$. This is a finite real
number: the set of pairs is finite and nonempty, and each cost is
finite. Applying sufficiency to a minimizing pair produces an
$e_*$-interleaving, so the admissible set in the definition of $d_I$
is nonempty and $d_I(T,G)\le e_*$. Necessity gives
$e_*\le\varepsilon$ for every admissible interleaving parameter.
Thus $e_*$ is a lower bound on that nonempty parameter set, and
$e_*\le d_I(T,G)$ by the defining property of the infimum. The two inequalities give
$d_I(T,G)=e_*$. The already-constructed maps for a minimizing pair
therefore attain the distance. Nothing in the construction divided
by $\varepsilon$ or required it to be positive, so the proof includes
$e_*=0$.
\end{proof}

\begin{remark}[Exact arithmetic and the scope of enumeration]
If all input heights are integers, $2E(\sigma,\tau)$ is an integer for every
pair of maps. Enumerating these maxima therefore computes $2d_I$ using
integer arithmetic only. For rational heights, let $Q$ be a positive integer such that every
input height is an integer multiple of $1/Q$. Every doubled candidate
cost is then an integer multiple of $1/Q$, and consequently
$2Qd_I$ is an integer. The finite formula is an exact
certificate and enumeration procedure; the count $m^n n^m$ does not claim
polynomial complexity.
\end{remark}

\subsection{Metric consequences and affine changes of height}

For completeness, the finite formula also gives the elementary metric
facts needed to interpret zero and positive values of $d_I$.

\begin{corollary}[Metric on height-tree isomorphism classes]
\label{cor:p1-metric}
The finite-tree distance $d_I$ is finite, nonnegative, and symmetric,
satisfies the triangle inequality, and vanishes exactly when the two
trees admit a height-preserving ancestor isomorphism. Such an
isomorphism is also an isometry for their intrinsic path metrics.
\end{corollary}

\begin{proof}
Finiteness and attainment were proved in
Theorem~\ref{thm:p1-exact-leaf-maps}. Every admissible parameter is
nonnegative, so its infimum is nonnegative. Interchanging the two maps
in an interleaving exchanges source and target and preserves the
parameter; hence $d_I(T,G)=d_I(G,T)$. The identity maps give a
$0$-interleaving of a tree with itself.

If $d_I(T,G)=0$, attainment gives a $0$-interleaving $(A,B)$.
The composition identities are $BA=\mathrm{id}_T$ and
$AB=\mathrm{id}_G$, so $A,B$ are inverse bijections. They are
continuous, preserve ancestors, and preserve heights. Thus they give
the required isomorphism. Lemma~\ref{lem:p1-exact-shift-lipschitz}
applied to both maps gives, for $x,z\in T$,
\[
 d_G(Ax,Az)\le d_T(x,z)
 =d_T(BAx,BAz)\le d_G(Ax,Az).
\]
The two distances are equal. Conversely, a height-preserving ancestor
isomorphism and its inverse have exact height shift zero. Both are
continuous by Lemma~\ref{lem:p1-exact-shift-lipschitz}, so they meet
the continuity requirement in the definition of an interleaving.
Their two compositions are the respective identity maps, which are
the shifts by zero. They therefore form a $0$-interleaving.

To prove the triangle inequality, introduce a third finite merge tree
$W$. Let $A_1:T\to G$, $B_1:G\to T$ be an
$\varepsilon$-interleaving and let $A_2:G\to W$, $B_2:W\to G$
be a $\delta$-interleaving. The maps $A_2A_1:T\to W$ and
$B_1B_2:W\to T$ are continuous as composites of continuous maps.
They preserve ancestors because each factor does. Their height
shifts are $\varepsilon+\delta$: for example,
\[
 h_W(A_2(A_1(x)))=h_G(A_1(x))+\delta
                 =h_T(x)+\varepsilon+\delta,
\]
and the reverse composite has height
$h_T(B_1(B_2(z)))=h_W(z)+\delta+\varepsilon$ for $z\in W$.

For every $x\in T$,
\begin{align*}
 (B_1B_2)(A_2A_1)(x)
 &=B_1\bigl((B_2A_2)(A_1(x))\bigr)\\
 &=B_1\bigl(A_1(x)^{\uparrow2\delta}\bigr)\\
 &=B_1(A_1(x))^{\uparrow2\delta}\\
 &=(x^{\uparrow2\varepsilon})^{\uparrow2\delta}
  =x^{\uparrow2(\varepsilon+\delta)}.
\end{align*}
The second equality is the return identity for the second
interleaving, the third is Lemma~\ref{lem:p1-shift-commutation}
applied to $B_1$, and the fourth is the return identity for the
first interleaving. For every $z\in W$, the other composition is
\begin{align*}
 (A_2A_1)(B_1B_2)(z)
 &=A_2\bigl((A_1B_1)(B_2(z))\bigr)\\
 &=A_2\bigl(B_2(z)^{\uparrow2\varepsilon}\bigr)\\
 &=A_2(B_2(z))^{\uparrow2\varepsilon}\\
 &=(z^{\uparrow2\delta})^{\uparrow2\varepsilon}
  =z^{\uparrow2(\varepsilon+\delta)}.
\end{align*}
Here the second equality uses the first interleaving, the third
uses the shift-commutation lemma for $A_2$, and the fourth uses the
second interleaving. Thus the two composite maps form an
$(\varepsilon+\delta)$-interleaving. Attainment permits the choices
$\varepsilon=d_I(T,G)$ and $\delta=d_I(G,W)$. The definition of
the distance then gives
$d_I(T,W)\le d_I(T,G)+d_I(G,W)$.

It remains to explain why this is a metric on isomorphism classes,
rather than just on chosen representatives. If $T'$ is
height-preserving ancestor isomorphic to $T$, and $G'$ to $G$,
the zero-distance characterization already proved gives
$d_I(T',T)=d_I(G,G')=0$. Two applications of the triangle inequality
give
\[
 d_I(T',G')\le d_I(T',T)+d_I(T,G)+d_I(G,G')=d_I(T,G).
\]
Interchanging primed and unprimed trees gives the reverse inequality.
Hence the distance is independent of the representatives, and it
vanishes between two classes exactly when the classes coincide.
\end{proof}

\begin{corollary}[Common affine changes of height]
\label{cor:p1-affine}
Let $\lambda>0$ and $c\in\mathbb R$. Replace both height functions
by $\widetilde h_T=\lambda h_T+c$ and
$\widetilde h_G=\lambda h_G+c$, retaining the same underlying trees.
Then
\[
 d_I((T,\widetilde h_T),(G,\widetilde h_G))
   =\lambda d_I((T,h_T),(G,h_G)).
\]
\end{corollary}

\begin{proof}
The positive affine transformation preserves ancestor order and the
underlying topology. If $(A,B)$ is an $\varepsilon$-interleaving
for the original heights, then
\[
 \widetilde h_G(Ax)
  =\lambda(h_T(x)+\varepsilon)+c
  =\widetilde h_T(x)+\lambda\varepsilon.
\]
The reverse map has the same transformed shift. The original ancestor
$x^{\uparrow2\varepsilon}$ is exactly the ancestor of $x$ whose new
height exceeds $\widetilde h_T(x)$ by $2\lambda\varepsilon$;
therefore both composition identities also have the transformed
parameter $\lambda\varepsilon$. Consequently
\[
 d_I((T,\widetilde h_T),(G,\widetilde h_G))
 \le\lambda d_I((T,h_T),(G,h_G)),
\]
by applying the construction to an optimal original interleaving.
The inverse change of height is
$h=\lambda^{-1}\widetilde h-c/\lambda$, again a positive affine
change. Applying the same construction to an optimal interleaving
for the transformed heights gives
\[
 d_I((T,h_T),(G,h_G))
 \le\lambda^{-1}d_I((T,\widetilde h_T),(G,\widetilde h_G)).
\]
Multiplying the latter inequality by $\lambda>0$ and combining the
two inequalities proves the asserted equality.
\end{proof}

\section{The minimax characterization}\label{sec:p1-monotone-minimax}
The ancestor-preserving case of Theorem~\ref{thm:p1-A} is proved first; the class of all continuous candidates is added in Section~\ref{rt:p1:continuous-section}. The four costs are introduced first; a pair of bounded cost is then raised to an interleaving, and the reverse inequality and attainment are proved.

\subsection{The four costs and the ancestor-preserving minimax formula}
The four costs of the introduction are now defined precisely, on two classes of candidate maps, and the minimax formula for ancestor-preserving candidates is stated in its constructive form.

Recall from Section~\ref{sec:p1-preliminaries} that a map
$\alpha:T\to G$ is ancestor preserving if $x\preceq z$ implies
$\alpha(x)\preceq\alpha(z)$.
Let $\mathcal M(T,G)$ be the set of all such maps, without an initial
continuity requirement, and let $\mathcal M_c(T,G)$ be its continuous
subclass. For a pair
$(\alpha,\beta)\in\mathcal M(T,G)\times\mathcal M(G,T)$, define
\begin{align*}
 H_T^G(\alpha)&=\sup_{x\in T}
             |h_G(\alpha(x))-h_T(x)|,\\
 H_G^T(\beta)&=\sup_{y\in G}
             |h_T(\beta(y))-h_G(y)|,\\
 D_T(\beta\alpha)&=\frac12\sup_{x\in T}
             d_T(x,\beta(\alpha(x))),\\
 D_G(\alpha\beta)&=\frac12\sup_{y\in G}
             d_G(y,\alpha(\beta(y))).
\end{align*}
The domains $T,G$ are nonempty and every pointwise discrepancy is a
finite nonnegative number. Each supremum therefore lies in
$[0,+\infty]$; it is allowed to be infinite and need not be attained
at a point. The factor $1/2$ is part of the definition of each
return cost $D_T,D_G$, but not of the height costs $H_T^G,H_G^T$.
The scalar cost of the pair is
\begin{equation}
 \mathcal C(\alpha,\beta)
  =\max\{H_T^G(\alpha),H_G^T(\beta),
                D_T(\beta\alpha),D_G(\alpha\beta)\}.
 \label{eq:p1-minimax-cost}
\end{equation}

\begin{proposition}[Ancestor-preserving candidates on finite trees]
\label{thm:p1-monotone-minimax}
For finite merge trees with the conventions just stated,
\begin{align}
 d_I(T,G)
 &=\inf_{\substack{\alpha\in\mathcal M(T,G)\\
                  \beta\in\mathcal M(G,T)}}
                     \mathcal C(\alpha,\beta)\label{eq:p1-minimax-all}\\
 &=\inf_{\substack{\alpha\in\mathcal M_c(T,G)\\
                  \beta\in\mathcal M_c(G,T)}}
                     \mathcal C(\alpha,\beta).
 \label{eq:p1-minimax-continuous}
\end{align}
Both infima are minima.  More constructively, whenever an
ancestor-preserving pair has
$\mathcal C(\alpha,\beta)\leq\varepsilon$ for a parameter
$0\le\varepsilon<\infty$, the formulas
\begin{equation}
 \begin{split}
 A(x)&=\operatorname{anc}_G\bigl(\alpha(x),h_T(x)+\varepsilon\bigr),\\
 B(y)&=\operatorname{anc}_T\bigl(\beta(y),h_G(y)+\varepsilon\bigr)
 \end{split}
 \label{eq:p1-raising-formulas}
\end{equation}
define an $\varepsilon$-interleaving.  The maps $A$ and $B$ are
$1$-Lipschitz for the intrinsic path metrics, even when $\alpha$ and
$\beta$ were not assumed continuous.
\end{proposition}

\subsection{Raising a bounded-cost pair to an interleaving}
The constructive half of Proposition~\ref{thm:p1-monotone-minimax} is proved first. Its steps check that the raised points exist, that the raised maps preserve ancestors and are continuous, and that both composition identities hold at every point.

\begin{proof}[Constructive direction of Proposition~\ref{thm:p1-monotone-minimax}]
Let $\alpha\in\mathcal M(T,G)$ and $\beta\in\mathcal M(G,T)$ satisfy
$\mathcal C(\alpha,\beta)\leq\varepsilon<\infty$.
The four bounds contained in this hypothesis are, for every $x\in T$
and $y\in G$,
\begin{align}
 |h_G(\alpha(x))-h_T(x)|&\leq\varepsilon,
 &|h_T(\beta(y))-h_G(y)|&\leq\varepsilon,
 \label{eq:p1-height-error-bounds}\\
 d_T(x,\beta(\alpha(x)))&\leq2\varepsilon,
 &d_G(y,\alpha(\beta(y)))&\leq2\varepsilon.
 \label{eq:p1-return-error-bounds}
\end{align}

\paragraph{Existence and exact heights of the raised points.}
The first bound in \eqref{eq:p1-height-error-bounds} implies
$h_G(\alpha(x))\leq h_T(x)+\varepsilon$.
Consequently $\alpha(x)$ has a unique ancestor at height
$h_T(x)+\varepsilon$, and the definition of $A(x)$ in
\eqref{eq:p1-raising-formulas} is valid.  It gives
\[
 \alpha(x)\preceq A(x),\qquad
 h_G(A(x))=h_T(x)+\varepsilon.
\]
The second height-error bound proves that $B(y)$ exists and satisfies
\[
 \beta(y)\preceq B(y),\qquad
 h_T(B(y))=h_G(y)+\varepsilon.
\]
This uses the upward ray when the specified height is above the finite
critical part of the tree.

\paragraph{Ancestor preservation of $A$.}
Suppose $x\preceq x'$ in $T$.  Since $\alpha$ preserves ancestors,
$\alpha(x)\preceq\alpha(x')$.  The point $A(x')$ is an ancestor of
$\alpha(x')$, and hence also of $\alpha(x)$.  The point $A(x)$ is likewise
an ancestor of $\alpha(x)$.  These two raised points lie on the same
ancestral ray.  Their heights satisfy
\[
 h_G(A(x))=h_T(x)+\varepsilon
          \leq h_T(x')+\varepsilon=h_G(A(x')).
\]
On one ancestral ray, the point of smaller height lies below the point
of greater height, with equality of heights forcing equality of points
(Lemma~\ref{lem:p1-common-height}(1)).
Therefore $A(x)\preceq A(x')$.

\paragraph{Ancestor preservation of $B$ and continuity of both maps.}
If $y\preceq y'$ in $G$, then $\beta(y)\preceq\beta(y')$.
Both $B(y)$ and $B(y')$ are ancestors of $\beta(y)$, and
\[
 h_T(B(y))=h_G(y)+\varepsilon
          \leq h_G(y')+\varepsilon=h_T(B(y')).
\]
Thus $B(y)\preceq B(y')$.  Both raised maps preserve ancestors and have
the exact height shift $\varepsilon$.
Lemma~\ref{lem:p1-exact-shift-lipschitz} now shows that $A$ and $B$ are
$1$-Lipschitz, and hence continuous.  No continuity property of the
initial maps was used.

\paragraph{The composition $B\circ A$.}
Fix $x\in T$, put $z=\beta(\alpha(x))$, and put $w_T=x\vee z$.
Formula \eqref{eq:p1-path-height} gives
\[
 d_T(x,z)
  =\bigl(h_T(w_T)-h_T(x)\bigr)
   +\bigl(h_T(w_T)-h_T(z)\bigr).
\]
Each parenthesized term is nonnegative because $w_T$ is an ancestor of
both points.  The first term is therefore no larger than their sum.
Using \eqref{eq:p1-return-error-bounds}, we obtain
\[
 h_T(w_T)-h_T(x)\leq d_T(x,z)\leq2\varepsilon,
 \qquad h_T(w_T)\leq h_T(x)+2\varepsilon.
\]
Thus $w_T$ is an ancestor of $x$ whose height does not exceed
$t=h_T(x)+2\varepsilon$. Lemma~\ref{lem:p1-common-height}(4), applied
with $w=w_T$, gives $x^{\uparrow2\varepsilon}=\anc_T(x,t)=\anc_T(w_T,t)$.
Hence $x^{\uparrow2\varepsilon}$ is an ancestor of $w_T$, and therefore
also of $z\preceq w_T$, at height $h_T(x)+2\varepsilon$.

On the other hand, $\alpha(x)\preceq A(x)$ and ancestor preservation of
$\beta$ imply
\[
 z=\beta(\alpha(x))\preceq\beta(A(x)).
\]
The definition of $B$ gives $\beta(A(x))\preceq B(A(x))$.
Thus $B(A(x))$ is also an ancestor of $z$.  Its height is
\[
 h_T(B(A(x)))=h_G(A(x))+\varepsilon
             =h_T(x)+2\varepsilon.
\]
By Lemma~\ref{lem:p1-common-height}(1) there is only one ancestor of
$z$ at this height.  The two identified ancestors must consequently agree:
\[
 B(A(x))=x^{\uparrow2\varepsilon}.
\]
This proves the first composition identity for every point $x$, including
points on the upward ray.

\paragraph{The composition $A\circ B$.}
Fix $y\in G$, put $w=\alpha(\beta(y))$, and put $w_G=y\vee w$.
Again,
\[
 d_G(y,w)
  =\bigl(h_G(w_G)-h_G(y)\bigr)
   +\bigl(h_G(w_G)-h_G(w)\bigr),
\]
with both terms nonnegative.  The second return bound in
\eqref{eq:p1-return-error-bounds} therefore gives
\[
 h_G(w_G)-h_G(y)\leq2\varepsilon.
\]
Lemma~\ref{lem:p1-common-height}(4), applied to the ancestor $w_G$ of
$y$ at the level $h_G(y)+2\varepsilon\ge h_G(w_G)$, shows that
$y^{\uparrow2\varepsilon}$ is an ancestor of $w_G$, and hence of $w$,
at height $h_G(y)+2\varepsilon$.
Since $\beta(y)\preceq B(y)$ and $\alpha$ preserves ancestors,
\[
 w=\alpha(\beta(y))\preceq\alpha(B(y))\preceq A(B(y)).
\]
The exact height shifts give
\[
 h_G(A(B(y)))=h_T(B(y))+\varepsilon
             =h_G(y)+2\varepsilon.
\]
Thus $A(B(y))$ and $y^{\uparrow2\varepsilon}$ are ancestors of the same
point $w$ at the same height.  Uniqueness on its ancestral ray,
Lemma~\ref{lem:p1-common-height}(1), proves
\[
 A(B(y))=y^{\uparrow2\varepsilon}.
\]
We have verified both exact height shifts, both composition identities,
ancestor preservation, and continuity. Hence $(A,B)$ is an
$\varepsilon$-interleaving. These arguments also apply when
$\varepsilon=0$: inequalities between equal-height ancestors force
equality of points, and no step required a positive shift.
\end{proof}

\subsection{The reverse inequality and equality of the two infima}
Conversely, an interleaving is itself a candidate pair whose four costs equal its parameter. This gives the reverse inequality and identifies the infima over all ancestor-preserving pairs and over continuous ancestor-preserving pairs.

\begin{proof}[Equality part of Proposition~\ref{thm:p1-monotone-minimax}]
Let $(A,B)$ be an arbitrary $\varepsilon$-interleaving.  Its exact height
shifts imply
\[
 H_T^G(A)=\varepsilon,
 \qquad H_G^T(B)=\varepsilon.
\]
For every $x\in T$, the composition identity says
$B(A(x))=x^{\uparrow2\varepsilon}$.  Because this point is an ancestor of
$x$, the path distance is just their height difference:
\[
 d_T(x,B(A(x)))
   =h_T(x^{\uparrow2\varepsilon})-h_T(x)
   =2\varepsilon.
\]
Taking the supremum and dividing by two gives
$D_T(BA)=\varepsilon$. For the other direction, every $y\in G$
satisfies $A(B(y))=y^{\uparrow2\varepsilon}$ and therefore
\[
 d_G(y,A(B(y)))
 =h_G(y^{\uparrow2\varepsilon})-h_G(y)=2\varepsilon.
\]
Taking the supremum over the nonempty tree $G$ and dividing by two
gives $D_G(AB)=\varepsilon$. Thus
\[
 \mathcal C(A,B)=\varepsilon.
\]
In particular, because an interleaving pair is continuous and ancestor
preserving,
\[
 \inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C
   \leq\varepsilon
\]
for every admissible interleaving parameter.  Taking the infimum over
those parameters gives
\begin{equation}
 \inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C
   \leq d_I(T,G).
 \label{eq:p1-minimax-upper}
\end{equation}

Conversely, any ancestor-preserving pair of finite cost
$c=\mathcal C(\alpha,\beta)$ produces a $c$-interleaving by the
constructive direction, with $\varepsilon=c$.  Therefore
$d_I(T,G)\leq\mathcal C(\alpha,\beta)$ for every such pair.
For a pair of infinite cost the same inequality is automatic.
Taking the infimum over all ancestor-preserving pairs gives
\begin{equation}
 d_I(T,G)
   \leq\inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C.
 \label{eq:p1-minimax-lower}
\end{equation}
Finally, the continuous ancestor-preserving class is contained in the unrestricted
ancestor-preserving class, so
\[
 \inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C
 \leq
 \inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C.
\]
Combining this inclusion inequality with
\eqref{eq:p1-minimax-upper} and \eqref{eq:p1-minimax-lower} proves both
equalities of infima.
\end{proof}

\subsection{Attainment on finite trees}
For finite trees attainment follows from the finite leaf-map formula of Section~\ref{sec:p1-exact-leaf-maps}, without a compactness argument in a space of maps.

\begin{proof}[Attainment part of Proposition~\ref{thm:p1-monotone-minimax}]
The exact finite leaf-map formula,
Theorem~\ref{thm:p1-exact-leaf-maps}, writes
\[
 d_I(T,G)=\min_{\sigma,\tau}E(\sigma,\tau),
\]
where $\sigma$ maps the finite source leaf set into the finite target leaf
set, and $\tau$ maps in the reverse direction.  The sets of choices are
finite and nonempty.  Every value $E(\sigma,\tau)$ is a maximum of finitely
many finite height expressions.  Hence a minimizing pair
$(\sigma_*,\tau_*)$ exists, with a finite value
$\varepsilon_*=d_I(T,G)$.

The constructive part of that theorem produces an
$\varepsilon_*$-interleaving $(A_*,B_*)$.
The calculation in the reverse direction above shows
\[
 \mathcal C(A_*,B_*)=\varepsilon_*=d_I(T,G).
\]
Since $A_*,B_*$ are continuous and ancestor preserving, this pair attains
the infimum over the continuous ancestor-preserving class.  The same pair belongs to the
larger ancestor-preserving class and attains its equal infimum as well.
Thus both occurrences of $\inf$ in
\eqref{eq:p1-minimax-all}--\eqref{eq:p1-minimax-continuous} may be replaced
by $\min$.
\end{proof}

\section{A one-sided ancestral-return characterization}\label{sec:p1-one-sided}

The construction also gives a more economical variational expression. The proof of Proposition~\ref{thm:p1-monotone-minimax} used only upper bounds on the heights of the images and of the least common ancestors of each point with its return; replacing the four costs by exactly these quantities gives a second certificate with the same optimal value.
Fix $(\alpha,\beta)\in\mathcal M(T,G)\times\mathcal M(G,T)$ and put
\begin{align*}
 H_{T,+}^G(\alpha)
  &=\max\left\{0,\sup_{x\in T}
                   \bigl(h_G(\alpha(x))-h_T(x)\bigr)\right\},\\
 H_{G,+}^T(\beta)
  &=\max\left\{0,\sup_{y\in G}
                   \bigl(h_T(\beta(y))-h_G(y)\bigr)\right\},\\
 R_T(\beta\alpha)
  &=\sup_{x\in T}
       \bigl[h_T(x\vee\beta(\alpha(x)))-h_T(x)\bigr],\\
 R_G(\alpha\beta)
  &=\sup_{y\in G}
       \bigl[h_G(y\vee\alpha(\beta(y)))-h_G(y)\bigr].
\end{align*}
The two height suprema may be negative, so the explicit maximum with
zero makes each upper-height cost nonnegative. The return-height
terms are already nonnegative because a least common ancestor lies
above either argument. All four costs take values in $[0,+\infty]$,
with the same supremum convention as in the preceding section. Define
\[
 \mathcal C_{\mathrm{up}}(\alpha,\beta)
  =\max\{H_{T,+}^G(\alpha),H_{G,+}^T(\beta),
           \tfrac12R_T(\beta\alpha),\tfrac12R_G(\alpha\beta)\}.
\]

\begin{corollary}[Upper-height and ancestral-return formula]
\label{cor:p1-one-sided-minimax}
For the same finite merge trees,
\[
 d_I(T,G)
 =\min_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C_{\mathrm{up}}
 =\min_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C_{\mathrm{up}}.
\]
\end{corollary}

\begin{proof}
Let $\alpha\in\mathcal M(T,G)$ and
$\beta\in\mathcal M(G,T)$ have
$\mathcal C_{\mathrm{up}}(\alpha,\beta)\le\varepsilon<\infty$.
The first two bounds give
\[
 h_G(\alpha(x))\le h_T(x)+\varepsilon,
 \qquad h_T(\beta(y))\le h_G(y)+\varepsilon
 \qquad(x\in T,\ y\in G).
\]
Define $A(x)$ and $B(y)$ by \eqref{eq:p1-raising-formulas}.
These inequalities prove the existence of both points. The definitions
give
\begin{gather*}
 \alpha(x)\preceq A(x),\quad h_G(A(x))=h_T(x)+\varepsilon,\\
 \beta(y)\preceq B(y),\quad h_T(B(y))=h_G(y)+\varepsilon.
\end{gather*}
If $x\preceq x'$, then
$\alpha(x)\preceq\alpha(x')\preceq A(x')$. Both $A(x)$ and
$A(x')$ are therefore ancestors of $\alpha(x)$, at respective
heights $h_T(x)+\varepsilon\le h_T(x')+\varepsilon$. Comparison
on that one ray gives $A(x)\preceq A(x')$.
If $y\preceq y'$, then
$\beta(y)\preceq\beta(y')\preceq B(y')$; both $B(y),B(y')$
are ancestors of $\beta(y)$ at ordered heights
$h_G(y)+\varepsilon\le h_G(y')+\varepsilon$. Thus
$B(y)\preceq B(y')$. Both maps preserve ancestors with an exact
height shift, so Lemma~\ref{lem:p1-exact-shift-lipschitz} makes
both continuous and $1$-Lipschitz.

For $x\in T$, put $z=\beta(\alpha(x))$. The return bound gives
\[
 h_T(x\vee z)\le h_T(x)+2\varepsilon.
\]
By Lemma~\ref{lem:p1-common-height}(4), applied to the ancestor
$x\vee z$ of $x$, the point $x^{\uparrow2\varepsilon}$ is consequently
an ancestor of $x\vee z$, and hence of $z$. On the other hand, ancestor
preservation of $\beta$ and the definitions of the raised maps give
\[
 z=\beta(\alpha(x))\preceq\beta(A(x))\preceq B(A(x)).
\]
The final point has height
$h_T(B(A(x)))=h_G(A(x))+\varepsilon=h_T(x)+2\varepsilon$.
Thus $B(A(x))$ and $x^{\uparrow2\varepsilon}$ are ancestors of
$z$ at the same height. They are equal.

For $y\in G$, put $w=\alpha(\beta(y))$. The other return bound
says $h_G(y\vee w)\le h_G(y)+2\varepsilon$. It follows from
Lemma~\ref{lem:p1-common-height}(4), applied to the ancestor $y\vee w$
of $y$, that $y^{\uparrow2\varepsilon}$ is an ancestor of $y\vee w$
and hence of $w$.
The other order chain is
\[
 w=\alpha(\beta(y))\preceq\alpha(B(y))\preceq A(B(y)).
\]
Moreover
$h_G(A(B(y)))=h_T(B(y))+\varepsilon=h_G(y)+2\varepsilon$.
The two ancestors of $w$ at this height agree, so
$A(B(y))=y^{\uparrow2\varepsilon}$. Both composition identities
hold for every point, proving that $(A,B)$ is an
$\varepsilon$-interleaving.

Conversely, let $(A,B)$ be an $\varepsilon$-interleaving. At every
point its forward and reverse height errors are exactly
$\varepsilon\ge0$. Both upper-height costs are therefore
$\varepsilon$. Its return at $x$ is $x^{\uparrow2\varepsilon}$,
which is already an ancestor of $x$. Hence
\[
 h_T(x\vee B(A(x)))-h_T(x)
   =h_T(x^{\uparrow2\varepsilon})-h_T(x)=2\varepsilon.
\]
This holds for every $x$, so $R_T(BA)=2\varepsilon$.
At every $y$ the reverse identity gives
\[
 h_G(y\vee A(B(y)))-h_G(y)
   =h_G(y^{\uparrow2\varepsilon})-h_G(y)=2\varepsilon,
\]
and therefore $R_G(AB)=2\varepsilon$ as well. Substitution proves
$\mathcal C_{\mathrm{up}}(A,B)=\varepsilon$.

For any ancestor-preserving pair of finite one-sided cost $c$, the
first part of the proof supplies a $c$-interleaving, so
$d_I(T,G)\le c$. For an infinite cost the same inequality is
automatic. Taking the infimum over all such pairs gives
\[
 d_I(T,G)\le\inf_{\mathcal M(T,G)\times\mathcal M(G,T)}
                    \mathcal C_{\mathrm{up}}.
\]
Inclusion of the continuous ancestor-preserving class gives
\[
 \inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C_{\mathrm{up}}
 \le\inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}
                    \mathcal C_{\mathrm{up}}.
\]
The preceding calculation for an arbitrary interleaving shows that
the last infimum is at most every interleaving parameter, hence is
at most $d_I(T,G)$. These three inequalities prove equality of all
three values. Theorem~\ref{thm:p1-exact-leaf-maps} supplies an
interleaving at the finite parameter $d_I(T,G)$. Its one-sided cost
is exactly that value, so it attains both infima.
\end{proof}

\begin{proposition}[Pointwise comparison of the certificates]
\label{prop:p1-one-sided-comparison}
Every ancestor-preserving pair satisfies
\[
 \mathcal C_{\mathrm{up}}(\alpha,\beta)
       \le\mathcal C(\alpha,\beta).
\]
\end{proposition}

\begin{proof}
For every real number $r$, $\max\{0,r\}\le |r|$.
Taking suprema of the pointwise height discrepancies, and including
zero in the one-sided definitions, gives
$H_{T,+}^G(\alpha)\le H_T^G(\alpha)$ and
$H_{G,+}^T(\beta)\le H_G^T(\beta)$.
For any two source points $x,z$, the path-distance formula gives
\[
 d_T(x,z)=\bigl(h_T(x\vee z)-h_T(x)\bigr)
          +\bigl(h_T(x\vee z)-h_T(z)\bigr).
\]
The second summand is nonnegative, so the first is at most the whole
distance. With $z=\beta\alpha(x)$, taking suprema and dividing by
two yields $\tfrac12R_T(\beta\alpha)\le D_T(\beta\alpha)$.
The target path-distance formula has the same two nonnegative
summands. Applying it to $y$ and $\alpha\beta(y)$ gives
$\tfrac12R_G(\alpha\beta)\le D_G(\alpha\beta)$.
The maximum of four quantities each bounded by its corresponding
quantity is bounded by their maximum, proving the result even if
one of the costs is infinite.
\end{proof}

The inequality need not be an equality at a particular candidate
pair. Proposition~\ref{prop:p1-fork-ray} below computes both costs
for a branch-collapse pair using only the finite leaf-map theorem
and the displayed definitions. That example does not enter the
proof of either minimax formula or of the present comparison.

\section{Leaf-covering certificates and finite output maps}
\label{sec:p1-certificates}

The finite formula optimizes over two maps of the leaf sets. A useful
alternative certificate is a relation between finitely many sampled
points. Its projection need only cover the leaves. This is the
cophenetic labeling principle in a form that also allows sampled
internal points; compare Gasparovic et al.~\cite{gasparovic2025}.
We prove the construction directly to specify the two maps on every
geometric point.

\subsection{Relations covering the leaves}
A relation between finite samples of the two trees certifies an upper bound for $d_I$ as soon as its first and second projections contain all leaves; the certificate is its cophenetic distortion.

Let $S_T\subseteq T$ and $S_G\subseteq G$ be finite sets containing
all geometric leaves. A relation $\Gamma\subseteq S_T\times S_G$ is
\emph{leaf covering} if every leaf of $T$ is the first coordinate
of at least one pair in $\Gamma$, and every leaf of $G$ is the second
coordinate of at least one pair. The partner of a leaf may be an
internal point. The letters $p,r\in S_T$ and $q,s\in S_G$ below
stand for geometric sample points, not leaf indices. Define
\begin{equation}
 \rho(\Gamma)=\max_{(p,q),(r,s)\in \Gamma}
       |h_T(p\vee r)-h_G(q\vee s)|.
 \label{eq:p1-relation-distortion}
\end{equation}
The set $\Gamma$ is nonempty because each finite nonempty tree has a leaf.
The maximum is over a finite nonempty set of finite real numbers,
so $\rho(\Gamma)$ is finite and nonnegative. Repeated pairs are included:
putting $(r,s)=(p,q)$ and using $p\vee p=p$, $q\vee q=q$ gives
$|h_T(p)-h_G(q)|\le\rho(\Gamma)$ for every $(p,q)\in \Gamma$.

\begin{theorem}[Explicit cophenetic certificate]
\label{thm:p1-relation-certificate}
Every finite leaf-covering relation $\Gamma$ constructs a
$\rho(\Gamma)$-interleaving. In particular, $d_I(T,G)\le\rho(\Gamma)$.
\end{theorem}

\begin{proof}
Write $\rho=\rho(\Gamma)$. Given $x\in T$, choose a leaf $p\preceq x$
and then choose a pair $(p,q)\in \Gamma$, using leaf coverage. Set
\[
 A_\Gamma(x)=\anc_G(q,h_T(x)+\rho).
\]
The repeated-pair bound gives
$h_G(q)\le h_T(p)+\rho\le h_T(x)+\rho$, so this point exists.
If another admissible choice is $(r,s)\in \Gamma$ with a leaf
$r\preceq x$, the point $x$ is a common ancestor of $p,r$ and
therefore $h_T(p\vee r)\le h_T(x)$. The relation distortion gives
\[
 h_G(q\vee s)
 \le h_T(p\vee r)+\rho\le h_T(x)+\rho.
\]
By Lemma~\ref{lem:p1-common-height}(3), the ancestors of $q$ and $s$
at height $h_T(x)+\rho$ agree. This proves independence both of the
chosen leaf and of its chosen partner, including the case $p=r$.
If $x\preceq z$, the same leaf $p$ and pair $(p,q)$ can be used
for both points. Their image heights are ordered, and both images
lie on the ancestral ray of $q$. Hence $A_\Gamma(x)\preceq A_\Gamma(z)$.

For $y\in G$, choose a target leaf $s\preceq y$ and a pair
$(r,s)\in \Gamma$, and set
\[
 B_\Gamma(y)=\anc_T(r,h_G(y)+\rho).
\]
It exists because $h_T(r)\le h_G(s)+\rho\le h_G(y)+\rho$.
For another pair $(p,q)\in \Gamma$ with a target leaf $q\preceq y$,
\[
 h_T(p\vee r)
 \le h_G(q\vee s)+\rho\le h_G(y)+\rho.
\]
By Lemma~\ref{lem:p1-common-height}(3), the ancestors of $p$ and $r$ at
the defining height coincide, establishing independence of choices. If $y\preceq w$, use the same target leaf
and pair for both values. The source images lie on one ancestral
ray at heights $h_G(y)+\rho\le h_G(w)+\rho$, proving
$B_\Gamma(y)\preceq B_\Gamma(w)$. The definitions give exact height shift
$\rho$ for both maps. Lemma~\ref{lem:p1-exact-shift-lipschitz}
therefore makes both maps continuous and $1$-Lipschitz.

To check $B_\Gamma A_\Gamma$, fix $x\in T$ and an admissible pair $(p,q)$
with a source leaf $p\preceq x$. The point $q$ need not be a leaf,
but it has a descendant leaf $s\preceq q$. By coverage choose
$(r,s)\in \Gamma$. Since $s\preceq q\preceq A_\Gamma(x)$, this is an
admissible pair in the definition of $B_\Gamma(A_\Gamma(x))$. That value is
the ancestor of $r$ at height $h_T(x)+2\rho$. Moreover,
\begin{align*}
 h_T(p\vee r)
 &\le h_G(q\vee s)+\rho\\
 &=h_G(q)+\rho\\
 &\le h_T(p)+2\rho\\
 &\le h_T(x)+2\rho.
\end{align*}
The equality uses $s\preceq q$, so $q\vee s=q$. The next
inequality is the repeated-pair bound for $(p,q)$, and the last
uses $p\preceq x$. Consequently Lemma~\ref{lem:p1-common-height}(3) shows that $p$
and $r$ have the same ancestor at height $h_T(x)+2\rho$. Because
$p\preceq x$, Lemma~\ref{lem:p1-common-height}(4) shows that the
ancestor of $p$ at that height is also the ancestor of $x$ there. Therefore
$B_\Gamma(A_\Gamma(x))=x^{\uparrow2\rho}$.

For the other composition, fix $y\in G$ and an admissible pair
$(r,s)$ with a target leaf $s\preceq y$. Choose a source leaf
$p\preceq r$ and then a pair $(p,q)\in \Gamma$. The chain
$p\preceq r\preceq B_\Gamma(y)$ makes this pair admissible for
$A_\Gamma(B_\Gamma(y))$. That value is the ancestor of $q$ at height
$h_G(y)+2\rho$. The required bounds are
\begin{align*}
 h_G(q\vee s)
 &\le h_T(p\vee r)+\rho\\
 &=h_T(r)+\rho\\
 &\le h_G(s)+2\rho\\
 &\le h_G(y)+2\rho.
\end{align*}
The equality uses $p\preceq r$, the next inequality uses the
repeated-pair bound for $(r,s)$, and the last uses $s\preceq y$.
Thus, by Lemma~\ref{lem:p1-common-height}(3), the ancestors of $q$
and $s$ at the defining height coincide, and by
Lemma~\ref{lem:p1-common-height}(4) the latter is the ancestor of
$y$ at that height. We conclude that
$A_\Gamma(B_\Gamma(y))=y^{\uparrow2\rho}$. Both composition identities
hold for every geometric point, including edge interiors and rays,
so the maps form the asserted interleaving. The definition of $d_I$
then gives $d_I(T,G)\le\rho(\Gamma)$.
\end{proof}

\subsection{Exact enumeration and representation of the maps}
This subsection records the cost of the finite enumeration and explains why finitely many vertex images describe an optimal map completely.

Theorem~\ref{thm:p1-exact-leaf-maps} gives a finite algorithm using
only the two leaf-height vectors and the two leaf LCA matrices.
There are $m^n$ choices for $\sigma$ and $n^m$ choices for $\tau$.
For each pair, evaluating the displayed collections of constraints
uses at most a constant multiple of
$n^2+m^2+n+m$ comparisons and arithmetic operations, once those
matrices have been computed. Exhaustive enumeration therefore uses
\[
 O\!\left(m^n n^m(n^2+m^2+n+m)\right)
\]
such operations. Here $O(\cdot)$ means a bound by an absolute
constant multiple of the displayed expression as the leaf counts
vary. This counts exact arithmetic operations and comparisons once
the matrices are available; it is not a bit-complexity bound for
arbitrary rational encodings. It is a finite enumeration bound,
not a polynomial bound in the leaf counts. It produces a minimizing pair and hence
two explicit optimal interleaving maps.

The following elementary fact explains what it means to export one
of these maps with finitely many data.

\begin{proposition}[Finite vertex data determine an exact-shift map]
\label{prop:p1-finite-output}
Let $F:T\to G$ preserve ancestors and satisfy
$h_G(F(x))=h_T(x)+c$ for a fixed $c\in\mathbb R$ and all $x\in T$.
Suppose its value is specified at every finite vertex of $T$. Then
these values and $c$ determine $F$ at every point on every finite edge
and on the upper ray. The statement assumes that such a map $F$
exists; it does not assert that arbitrary vertex assignments extend.
\end{proposition}

\begin{proof}
Let $v\preceq w$ be the endpoints of a finite edge and let $x$ lie
on that edge. Then $v\preceq x\preceq w$, and monotonicity gives
$F(v)\preceq F(x)\preceq F(w)$. In particular, $F(x)$ lies on the
ancestral ray of the known point $F(v)$. Its prescribed height is
$h_T(x)+c$, so uniqueness of ancestors forces
\[
 F(x)=\anc_G(F(v),h_T(x)+c).
\]
This value exists because $h_T(x)\ge h_T(v)$ and
$h_G(F(v))=h_T(v)+c$. At the upper endpoint the same formula agrees
with the known $F(w)$, since both are ancestors of $F(v)$ at height
$h_T(w)+c$. If $x$ lies on the upper ray, use its finite root $v$
in exactly the same formula. Every geometric point is either a
finite vertex, on a finite edge, or on that ray, completing the
determination.
\end{proof}

For the maps constructed in the finite formula or
Theorem~\ref{thm:p1-relation-certificate}, a target vertex image is
represented by its target ancestral edge and its height; an image
above the finite root is represented by the upper ray and its height.
Proposition~\ref{prop:p1-finite-output} then describes the complete
map. The proofs of the composition identities apply to all edge
interiors, so finite output does not replace an all-point argument
by a numerical sample of points.

\section{Examples and boundary conventions}\label{sec:p1-examples}

All examples in this section are exact geometric constructions. Their
values follow from the preceding theorems or from the displayed
calculations, without a numerical experiment.

\subsection{One-leaf rays and the inner-minimum reading}
The simplest trees already separate the inner-maximum formulation from the inner-minimum one: two rays born at different heights.

\begin{proposition}[The distance between rays]
\label{prop:p1-ray-distance}
Let $T=[u_1,\infty)$ and $G=[v_1,\infty)$, each with height equal to its
coordinate and with the usual increasing ancestor order; thus $u_1$ and
$v_1$ are the heights of their unique leaves. Then
\[
 d_I(T,G)=|u_1-v_1|.
\]
\end{proposition}

\begin{proof}
Both leaf sets have one element, and $U_{11}=u_1$, $V_{11}=v_1$. There is exactly one
pair of index maps, $\sigma(1)=1$ and $\tau(1)=1$, and the seven
collections in \eqref{eq:p1-leaf-E} are
\begin{gather*}
 0,\qquad v_{\sigma(1)}-u_1=v_1-u_1,\qquad u_{\tau(1)}-v_1=u_1-v_1,\\
 V_{11}-U_{11}=v_1-u_1,\qquad U_{11}-V_{11}=u_1-v_1,\\
 \tfrac12\bigl(U_{11}-u_1\bigr)=0,\qquad\tfrac12\bigl(V_{11}-v_1\bigr)=0 .
\end{gather*}
Hence $E(\sigma,\tau)=\max\{0,v_1-u_1,u_1-v_1\}=|u_1-v_1|$, and
Theorem~\ref{thm:p1-exact-leaf-maps} gives the claim.

For an explicit optimal interleaving, set $c=|u_1-v_1|$, identify each point with its coordinate, and use
$A(x)=x+c$ and $B(y)=y+c$. The inequalities $u_1+c\ge v_1$ and
$v_1+c\ge u_1$ show that these maps have the required codomains. They
are continuous and increasing, they raise height by $c$, and
\[
 B(A(x))=x+2c=x^{\uparrow2c},\qquad A(B(y))=y+2c=y^{\uparrow2c}.
\]
These are the two ancestral shifts required for a $c$-interleaving.
\end{proof}

This example separates the inner maximum in Theorem~\ref{thm:p1-A} from
an inner minimum. Fix $c>0$, and take $T=[0,\infty)$ and
$G=[c,\infty)$. Define
\[
 \alpha(x)=x+c,\qquad \beta(y)=y-c.
\]
The maps have the stated domains and codomains. Both are continuous
and increasing. Their compositions are the identity maps, so
$D_T(\beta\alpha)=D_G(\alpha\beta)=0$. Each absolute height error
is the constant $c$, so $H_T^G(\alpha)=H_G^T(\beta)=c$.
An inner minimum of the four costs would therefore be zero for this
pair; an infimum over pairs would also be zero, since all four costs
are nonnegative. Proposition~\ref{prop:p1-ray-distance} gives the
strictly positive distance $c$. Consequently a reading with an
inner minimum cannot equal the interleaving distance, even on
one-leaf trees. The next proposition verifies the same obstruction
within the original class in~\cite[Definition~3 and
Assumption~1(G)]{pegoraro2025}, where the finite root has degree
greater than one and the vertex heights are injective.

\begin{proposition}[Two-leaf counterexample to an inner minimum]
\label{prop:p1-translated-fork}
Let $T$ have leaves $a_0,a_1$ at heights $0,1$, respectively,
merging at a root $r$ of height $3$, followed by its upper ray.
For $c>0$, let $G$ be an identical rooted tree with every height
increased by $c$. Then $d_I(T,G)=c$, and there are continuous
ancestor-preserving maps $\alpha:T\to G$ and $\beta:G\to T$ with
\[
 \bigl(H_T^G(\alpha),H_G^T(\beta),
       D_T(\beta\alpha),D_G(\alpha\beta)\bigr)=(c,c,0,0).
\]
Consequently
\[
 \inf_{\substack{\alpha,\beta\text{ continuous}\\
                  \text{and ancestor preserving}}}
 \min\{H_T^G(\alpha),H_G^T(\beta),
       D_T(\beta\alpha),D_G(\alpha\beta)\}=0<d_I(T,G).
\]
Both trees have root degree two and pairwise distinct vertex
heights. Every pointwise supremum in this example is attained.
\end{proposition}

\begin{proof}
Let $F:T\to G$ send each finite edge and the upper ray to its
corresponding copy. If $x$ has height $t$ in $T$, its copy has
height $t+c$ in $G$. On each edge this map is a translation in
the height coordinate; it agrees at the common endpoints and
at the root. Thus $F$ and $F^{-1}$ are continuous and preserve
ancestors. Set $\alpha=F$ and $\beta=F^{-1}$. Then
\[
 h_G(\alpha x)-h_T(x)=c,\qquad
 h_T(\beta y)-h_G(y)=-c.
\]
Both absolute height errors are the constant $c$. The two
composites are the identity maps, so both return distances are
zero at every point. This proves the displayed four-tuple.
Its inner minimum is zero; all four costs for any pair are
nonnegative, so taking the infimum over candidate pairs still
gives exactly zero.

To compute the interleaving distance, suppose first that an
$\varepsilon$-interleaving exists. Its forward map must send
$a_0$, of height zero, to a point of $G$ at height $\varepsilon$.
Every point of $G$ has height at least $c$. Hence
$\varepsilon\ge c$, and taking the infimum over interleavings
gives $d_I(T,G)\ge c$.

For the reverse inequality define
\[
 A=F,\qquad B(y)=(F^{-1}y)^{\uparrow2c}.
\]
The upward shift exists at every point, because every point has ancestors at all greater heights. The map $A=F$ preserves ancestors. So does $B$: if $y\preceq y'$, then $F^{-1}y\preceq F^{-1}y'$, and $(F^{-1}y')^{\uparrow2c}$ is an ancestor of $F^{-1}y'$, hence of $F^{-1}y$, of height $h_T(F^{-1}y')+2c\ge h_T(F^{-1}y)+2c$; by Lemma~\ref{lem:p1-common-height}(1),
\[
 B(y)=(F^{-1}y)^{\uparrow2c}\preceq(F^{-1}y')^{\uparrow2c}=B(y').
\]
Their heights satisfy
\[
 h_G(Ax)=h_T(x)+c,\qquad
 h_T(By)=h_G(y)-c+2c=h_G(y)+c.
\]
Lemma~\ref{lem:p1-exact-shift-lipschitz}
therefore makes them continuous. The map $F$ preserves ancestors and shifts every height by the constant $c$, so Lemma~\ref{lem:p1-shift-commutation} gives $F(x^{\uparrow s})=(Fx)^{\uparrow s}$ for every $s\ge0$.
It follows that
\[
 BA(x)=\bigl(F^{-1}(Fx)\bigr)^{\uparrow2c}=x^{\uparrow2c},\qquad
 AB(y)=F\bigl((F^{-1}y)^{\uparrow2c}\bigr)
      =\bigl(F(F^{-1}y)\bigr)^{\uparrow2c}=y^{\uparrow2c}.
\]
Thus $A,B$ form a $c$-interleaving, proving $d_I(T,G)\le c$.
The two bounds give equality. Finally, the finite vertex
heights are $0,1,3$ and $c,1+c,3+c$, respectively, and each
root has its two leaf edges as children. This verifies the
stated original-class conditions.
\end{proof}

The inner maximum and the inner minimum therefore define
different optimization problems, with different values even
under these generic finite-tree assumptions. Theorem~\ref{thm:p1-A}
concerns the former. This is the mathematical reason
for making the aggregation explicit in the reading of
Conjecture~1 proved in Theorem~\ref{thm:p1-A}.

\subsection{Why suprema are required}
\label{subsec:p1-why-suprema}

The upper ray is unbounded, and a continuous error function need not
attain its supremum. For a concrete example take
$T=G=[0,\infty)$ and
\[
 \alpha(t)=t+1-e^{-t},\qquad \beta(t)=t.
\]
The first map is continuous, satisfies $\alpha(0)=0$, and is strictly
increasing: if $s>t\ge0$, then
\[
 \alpha(s)-\alpha(t)=(s-t)+(e^{-t}-e^{-s})>0.
\]
Thus it is an admissible continuous monotone map of the ray, as is
$\beta$. Its height error is $1-e^{-t}$. This error lies in $[0,1)$
for every finite $t$ and tends to $1$ as $t\to\infty$. Hence
$H_T^G(\alpha)=1$, but no point realizes that value.
The other height error is zero. Since both compositions equal
$\alpha$ and the path metric on a ray is absolute coordinate
difference, both return costs equal $1/2$. The pair has
$\mathcal C(\alpha,\beta)=1$.
The identity pair has cost zero, so the distance is zero; the present
pair is not proposed as a minimizer. Its purpose is to show that
suprema are necessary in definitions that apply to every candidate
pair, even when all candidate maps are continuous.

The same phenomenon occurs within the two-leaf class of
Proposition~\ref{prop:p1-translated-fork}. Take $T=G$ with
vertex heights $0,1,3$. Let $\alpha$ be the identity below the
root, and on the upper ray send height $t\ge3$ to
\[
 t+1-e^{-(t-3)}.
\]
Let $\beta$ be the identity. The formula agrees with the
identity at $t=3$ and is strictly increasing along the ray,
so $\alpha$ is continuous and ancestor preserving across
the root as well as on every edge. Its absolute height error
is zero below the root and $1-e^{-(t-3)}$ above it. The
supremum is one and is not attained. Both composites equal
$\alpha$, which moves each point along its own ancestral
ray, so the two return-error suprema are one half and are
also unattained. Thus the issue is present in the original
finite-tree model, not only for one-leaf rays.

This domain-of-definition issue does not change the finite
optimal value if one instead restricts the candidate class
to pairs for which all four pointwise maxima exist. Indeed,
every such pair has identical maximum and supremum costs,
and Proposition~\ref{thm:p1-monotone-minimax} bounds its cost
below by $d_I(T,G)$. Conversely, an optimal finite
interleaving exists by
Theorem~\ref{thm:p1-exact-leaf-maps}. At every source point
each height error equals $d_I(T,G)$ and each halved return
distance equals $d_I(T,G)$. Hence all four maxima are
attained, and this pair belongs to the restricted class
with cost $d_I(T,G)$. Suprema make the formula defined on
the entire candidate class while preserving that restricted
finite optimum.

\Needspace{10\baselineskip}
\subsection{Collapsing a fork and a strict one-sided improvement}
A fork compared with a ray shows that the one-sided cost can be strictly smaller than the four-error cost for the same candidate pair, although both costs have the same minimum.

\begin{proposition}[A fork and a ray]
\label{prop:p1-fork-ray}
Let $T$ have two leaves $a_1,a_2$ at height zero, merging at a point
of height $\Lambda>0$, with its upper ray above that point. Let $G$ be a
one-leaf ray starting at height zero. Then $d_I(T,G)=\Lambda/2$.
There is a fixed continuous ancestor-preserving pair $(\alpha,\beta)$
for which
\[
 \mathcal C(\alpha,\beta)=\Lambda,
 \qquad
 \mathcal C_{\mathrm{up}}(\alpha,\beta)=\Lambda/2.
\]
\end{proposition}

\begin{proof}
Let $b_1$ be the leaf of $G$. The leaf heights and cophenetic matrices are
\[
 u=(0,0),\qquad
 U=\begin{pmatrix}0&\Lambda\\\Lambda&0\end{pmatrix},\qquad
 v=(0),\qquad V=(0).
\]
The map $\sigma$ sends both source indices to the unique target
index, and $\tau(1)=i_0$ for one of the two source indices
$i_0\in\{1,2\}$. For either choice, the collections in
\eqref{eq:p1-leaf-E} are
\begin{align*}
 v_{\sigma(i)}-u_i&=0-0=0&&(i=1,2),\\
 u_{\tau(1)}-v_1&=0-0=0,\\
 V_{\sigma(i),\sigma(k)}-U_{ik}&=0-U_{ik}\in\{0,-\Lambda\}&&(i,k=1,2),\\
 U_{\tau(1),\tau(1)}-V_{11}&=0-0=0,\\
 \tfrac12\bigl(U_{i,\tau(\sigma(i))}-u_i\bigr)&=\tfrac12U_{i,i_0}
   =\begin{cases}0,&i=i_0,\\ \Lambda/2,&i\ne i_0,\end{cases}\\
 \tfrac12\bigl(V_{1,\sigma(\tau(1))}-v_1\bigr)&=\tfrac12(V_{11}-0)=0 .
\end{align*}
Consequently every pair of index maps has
$E(\sigma,\tau)=\Lambda/2$, and the exact finite formula gives
$d_I(T,G)=\Lambda/2$.

Define $\alpha:T\to G$ by sending a point to the unique target point
of the same height. Define $\beta:G\to T$ by sending a target point
of height $t$ to the ancestor of $a_1$ at height $t$. Both maps
preserve ancestors and have height shift zero; the exact-shift lemma
shows that both are $1$-Lipschitz and continuous. Their height costs,
both absolute and one-sided, are zero. The target return
$\alpha\beta$ is the identity.

The source return $\beta\alpha$ is the identity on the ancestral
ray of $a_1$, which includes the common upper ray above height $\Lambda$.
For a point $x$ on the other branch at height $0\le t<\Lambda$, its
return is the point at height $t$ on the first branch. The least
common ancestor of these two points has height $\Lambda$. Therefore
\[
 d_T(x,\beta\alpha(x))=2\Lambda-2t,
 \qquad
 h_T(x\vee\beta\alpha(x))-h_T(x)=\Lambda-t.
\]
Both expressions decrease as $t$ increases, and their maxima occur
at $x=a_2$, with values $2\Lambda$ and $\Lambda$. All remaining source points
have zero return error. Thus
\[
 D_T(\beta\alpha)=\tfrac12\sup_{x}d_T(x,\beta\alpha x)=\tfrac12\cdot2\Lambda=\Lambda,
 \qquad
 R_T(\beta\alpha)=\sup_{x}\bigl[h_T(x\vee\beta\alpha x)-h_T(x)\bigr]=\Lambda,
\]
while the corresponding target quantities and all height costs are
zero. Substituting in the definitions,
\[
 \mathcal C(\alpha,\beta)=\max\{0,0,\Lambda,0\}=\Lambda,
 \qquad
 \mathcal C_{\mathrm{up}}(\alpha,\beta)=\max\{0,0,\tfrac12\Lambda,0\}=\tfrac\Lambda2 .
\] In particular, the one-sided construction with parameter
$\Lambda/2$ produces an optimal interleaving from this same pair.
\end{proof}

\subsection{An exact two-leaf perturbation}
Moving the birth height of a single leaf gives an example in which the distance and the costs can be computed exactly. Configurations of this type are the extremal examples for the transport comparisons in~\cite{compII}.

\begin{proposition}[A protected leaf-height change]
\label{prop:p1-protected-birth}
Let $0<\delta<1/2$. Let $T$ have leaves $a,b$ at heights $0,1$
and let $G$ have leaves $a',b'$ at heights $0,1+\delta$. In both
trees the leaves merge at height $2$, with an upper ray attached
there. Then
\[
 d_I(T,G)=\delta.
\]
\end{proposition}

\begin{proof}
Ordering the leaves as written, the cophenetic matrices are
\[
 U=\begin{pmatrix}0&2\\2&1\end{pmatrix},
 \qquad
 V=\begin{pmatrix}0&2\\2&1+\delta\end{pmatrix}.
\]
The leaf heights are $u=(0,1)$ and $v=(0,1+\delta)$. Choose the
index maps $\sigma_0,\tau_0$ that pair $a$ with $a'$ and $b$ with $b'$
in both directions. Using leaf names in place of indices, the
collections in \eqref{eq:p1-leaf-E} are
\begin{align*}
 v_{\sigma_0(a)}-u_a&=0-0=0,& v_{\sigma_0(b)}-u_b&=(1+\delta)-1=\delta,\\
 u_{\tau_0(a')}-v_{a'}&=0-0=0,& u_{\tau_0(b')}-v_{b'}&=1-(1+\delta)=-\delta,\\
 V_{a'b'}-U_{ab}&=2-2=0,& U_{ab}-V_{a'b'}&=2-2=0,\\
 \tfrac12\bigl(U_{aa}-u_a\bigr)&=\tfrac12\bigl(U_{bb}-u_b\bigr)=0,&
 \tfrac12\bigl(V_{a'a'}-v_{a'}\bigr)&=\tfrac12\bigl(V_{b'b'}-v_{b'}\bigr)=0 ,
\end{align*}
the diagonal cophenetic constraints being the leaf-height constraints
of the first two lines, and the return constraints being computed with
$\tau_0\sigma_0$ and $\sigma_0\tau_0$ equal to the identity. Hence
\[
 E(\sigma_0,\tau_0)=\max\{0,\delta,-\delta\}=\delta ,
\]
and the finite formula gives $d_I(T,G)\le\delta$.

For the reverse inequality, consider any pair of leaf index maps
and use leaf names in place of indices. If $\sigma(b)=b'$, the
forward leaf-height constraint at $b$ is $\delta$, so
$E(\sigma,\tau)\ge\delta$. If $\sigma(b)\ne b'$ but
$\sigma(a)=b'$, the forward leaf-height constraint at $a$ is
$1+\delta$, again at least $\delta$. The remaining case has
$\sigma(a)=\sigma(b)=a'$. There are two choices for $\tau(a')$.
If $\tau(a')=a$, then the source return constraint at $b$ is
\[
 \tfrac12\bigl(h_T(b\vee a)-h_T(b)\bigr)
   =\tfrac12(2-1)=\tfrac12>\delta.
\]
If $\tau(a')=b$, the source return constraint at $a$ is
\[
 \tfrac12\bigl(h_T(a\vee b)-h_T(a)\bigr)
   =\tfrac12(2-0)=1>\delta.
\]
These cases exhaust both possible values of $\sigma$ at each leaf
and both possible values of $\tau(a')$. The unused value
$\tau(b')$ cannot remove a constraint already present in the
maximum. Every pair therefore has $E(\sigma,\tau)\ge\delta$.
Taking the minimum and combining with the upper bound proves the
identity.
\end{proof}

\begin{remark}[The range of the leaf-height change]
\label{rem:p1-protected-range}
The hypothesis $\delta<1/2$ is exactly the range in which the distance
equals the change of the leaf height. For $1/2\le\delta<1$ the same
two trees are still defined, since $1+\delta<2$, and
$d_I(T,G)=1/2$. Indeed, the case analysis above shows
$E(\sigma,\tau)\ge\min\{\delta,1+\delta,\tfrac12,1\}=\tfrac12$ for
every pair. Conversely, the collapsing pair
$\sigma(a)=\sigma(b)=a'$, $\tau(a')=a$, $\tau(b')=b$ has forward
height constraints $0,-1$, reverse height constraints $0,-\delta$,
forward cophenetic constraints $0-U_{ik}\le0$, reverse cophenetic
constraints $U_{ab}-V_{a'b'}=0$, $U_{aa}-V_{a'a'}=0$ and
$U_{bb}-V_{b'b'}=-\delta$, source return constraints $0$ at $a$ and
$\tfrac12(U_{ba}-u_b)=\tfrac12$ at $b$, and target return constraints
$0$ at $a'$ and $\tfrac12(V_{b'a'}-v_{b'})=\tfrac12(1-\delta)$ at $b'$.
Its value is $E=\tfrac12$. Hence $d_I(T,G)=\min\{\delta,\tfrac12\}$
for $0<\delta<1$.
\end{remark}

\section{Oriented real trees and attainment under compact height slabs}
\label{rt:p1:section}

The finite leaf formula proves attainment by a finite minimization. The
correction of a candidate pair to an exact interleaving, however, does
not use a finite leaf set. We now separate these two facts. First we
prove the two variational formulas on oriented real trees, with values
in the extended nonnegative real numbers. We then give a compactness
argument for attainment under compactness of finite height slabs.
This condition is equivalent to metric completeness together with
compactness of every height fiber. It includes compact rooted real
trees with infinitely many branch points or leaves after an upper ray
has been attached, and also allows trees whose heights are unbounded
below.

\subsection{The geometric class and its elementary properties}
The class of trees used from now on keeps the three features that the raising construction needs, namely unique arcs, coherent upward rays parametrized by height, and least common ancestors, and drops every finiteness requirement.

A \emph{real tree} is a nonempty metric space $(T,d_T)$ in which every
two distinct points $x,z$ are joined by a unique arc, and this arc is
isometric to the real interval $[0,d_T(x,z)]$, with its endpoints mapped
to $x,z$. Here an arc means the image of an injective continuous path
from a closed real interval. We write $[x,z]_T$ for the unique arc,
and set $[x,x]_T=\{x\}$.

An \emph{oriented real height tree} is a real tree equipped with a
function $h_T:T\to\mathbb R$ and, for each $x\in T$, an isometric map
\[
 \gamma_x:[h_T(x),\infty)\longrightarrow T
\]
with the following properties:
\begin{enumerate}
\item $\gamma_x(h_T(x))=x$ and $h_T(\gamma_x(t))=t$ for every
      $t\ge h_T(x)$.
\item If $y=\gamma_x(t)$, then $\gamma_y(s)=\gamma_x(s)$ for every
      $s\ge t$.
\item The images of $\gamma_x$ and $\gamma_z$ intersect in the image
      of $\gamma_w$ for a point $w\in T$, for every $x,z\in T$.
\end{enumerate}
The second condition is coherence of the upward rays. The third says
that any two such rays eventually merge and that their common ray has
an initial point. That initial point is unique: on either isometric
ray there is only one point at each height. We denote it by $x\vee z$.
Define $x\preceq z$ when $z$ belongs to the image of $\gamma_x$.
The first condition gives reflexivity, the second gives transitivity,
and the height parameter gives antisymmetry. Thus $\preceq$ is an
order. Its elements above $x$ are called the ancestors of $x$.
For $t\ge h_T(x)$ and $u\ge0$, respectively, put
\[
 \anc_T(x,t)=\gamma_x(t),\qquad
 x^{\uparrow u}=\gamma_x(h_T(x)+u).
\]
The initial common point $x\vee z$ is the least common ancestor, since
every other common ancestor lies further along the common ray. These
definitions agree with those in Section~\ref{sec:p1-preliminaries}
when the underlying tree is finite.

Put $w=x\vee z$.
The restriction of $\gamma_x$ to $[h_T(x),h_T(w)]$ is an isometric
path from $x$ to $w$, so its image $\Sigma_x$ is an arc of length
$h_T(w)-h_T(x)\ge0$; likewise $\gamma_z$ gives an arc $\Sigma_z$ of length $h_T(w)-h_T(z)\ge0$ from
$z$ to $w$. These arcs have no common point other than $w$. Indeed,
a common point $p$ lies on both upward rays, hence on the image of
$\gamma_w$ by property~(3), so $h_T(p)\ge h_T(w)$; since also
$h_T(p)\le h_T(w)$ on $\Sigma_x$, the point $p$ is the point of
$\gamma_x$ at height $h_T(w)$, namely $w$. Running through
$\Sigma_x$ from $x$ to $w$ and then through $\Sigma_z$ from $w$ to
$z$ is therefore an injective continuous path, and its image
$\Sigma_x\cup\Sigma_z$ is an arc from $x$ to $z$. Uniqueness of arcs
in a real tree identifies it with $[x,z]_T$. This arc is isometric
to $[0,d_T(x,z)]$ and passes through $w$. On an isometric copy of an interval, the distance
between the endpoints is the sum of the distances from an interior
point to the two endpoints, and the distances from $w$ to $x$ and to $z$ are the lengths of $\Sigma_x$ and $\Sigma_z$. Therefore
\begin{equation}
 \begin{split}
 d_T(x,z)&=d_T(x,w)+d_T(w,z)
  =\bigl(h_T(w)-h_T(x)\bigr)+\bigl(h_T(w)-h_T(z)\bigr)\\
 &=2h_T(x\vee z)-h_T(x)-h_T(z).
 \end{split}
 \label{rt:p1:path-formula}
\end{equation}
In particular, the height is automatically $1$-Lipschitz. Indeed,
the two numbers $h_T(x\vee z)-h_T(x)$ and
$h_T(x\vee z)-h_T(z)$ are nonnegative, their sum is $d_T(x,z)$,
and the absolute value of their difference is
$|h_T(x)-h_T(z)|$. Hence
\begin{equation}
 |h_T(x)-h_T(z)|\le d_T(x,z).
 \label{rt:p1:height-lipschitz}
\end{equation}
No separate continuity hypothesis on $h_T$ is needed.

Three further facts will be used below.
First,
\begin{equation}
 x\preceq z
 \quad\Longleftrightarrow\quad
 d_T(x,z)=h_T(z)-h_T(x).
 \label{rt:p1:closed-order}
\end{equation}
The forward implication follows because $x,z$ lie on one isometric
upward ray. For the reverse implication, substitution in
\eqref{rt:p1:path-formula} gives $h_T(x\vee z)=h_T(z)$.
The points $z$ and $x\vee z$ are ancestors of $z$ at the same height,
so they coincide. Since $x\preceq x\vee z$, this proves
$x\preceq z$. Consequently the order relation is closed under limits:
if $x_n\preceq z_n$, $x_n\to x$, and $z_n\to z$, continuity of the
metric and of the height lets us pass to the equality in
\eqref{rt:p1:closed-order}, proving $x\preceq z$.
Second, coherence of the rays gives
\begin{equation}
 (x^{\uparrow u})^{\uparrow v}=x^{\uparrow(u+v)},
 \qquad
 d_T(x^{\uparrow u},x^{\uparrow v})=|u-v|
 \quad(u,v\ge0).
 \label{rt:p1:shift-identities}
\end{equation}
Third, Lemma~\ref{lem:p1-common-height} holds verbatim for oriented
real height trees, with the same proof. That proof used only two
facts: the ancestors of a point form one ray on which the height is
an injective order-preserving parameter, which here is the isometric
ray $\gamma_x$; and the common ancestors of two points form the
ray of their least common ancestor, which here is property~(3).
All later references to Lemma~\ref{lem:p1-common-height} are made in
this generality.

\begin{lemma}[Exact-height maps on oriented real trees]
\label{rt:p1:exact-height}
Let $T,G$ be oriented real height trees. Suppose $F:T\to G$ preserves
ancestors and $h_G(Fx)=h_T(x)+c$ for every $x\in T$, where $c$ is a
fixed real number. Then $F$ is $1$-Lipschitz and
\[
 F(x^{\uparrow u})=(Fx)^{\uparrow u}
 \qquad(x\in T,\ u\ge0).
\]
\end{lemma}

\begin{proof}
For $x,z\in T$, put $w=x\vee z$. Since $x,z\preceq w$,
ancestor preservation gives $Fx,Fz\preceq Fw$. Thus the least common
ancestor $Fx\vee Fz$ lies below $Fw$, and
\begin{align*}
 d_G(Fx,Fz)
 &=2h_G(Fx\vee Fz)-h_G(Fx)-h_G(Fz)\\
 &\le2h_G(Fw)-h_G(Fx)-h_G(Fz)\\
 &=2(h_T(w)+c)-(h_T(x)+c)-(h_T(z)+c)\\
 &=d_T(x,z).
\end{align*}
This is the Lipschitz assertion and in particular proves continuity.
For the second assertion, $x\preceq x^{\uparrow u}$ gives
$Fx\preceq F(x^{\uparrow u})$, and the exact height condition gives
\[
 h_G(F(x^{\uparrow u}))=h_T(x^{\uparrow u})+c=h_T(x)+u+c=h_G(Fx)+u.
\]
There is only one ancestor of $Fx$ at that height, namely
$(Fx)^{\uparrow u}$. This proves the stated identity.
\end{proof}

An $\varepsilon$-interleaving between such trees, for a finite parameter
$\varepsilon\ge0$, means two continuous ancestor-preserving maps
$A:T\to G$ and $B:G\to T$ with exact height shift $\varepsilon$ and
\[
 BA(x)=x^{\uparrow2\varepsilon},\qquad
 AB(y)=y^{\uparrow2\varepsilon}
 \quad(x\in T,\ y\in G).
\]
Their interleaving distance $d_I(T,G)$ is the infimum of all such
parameters, with $\inf\varnothing=+\infty$. The continuity requirement
could be omitted without changing the class of interleavings, by
Lemma~\ref{rt:p1:exact-height}.

\subsection{The two minimax formulas without a finiteness hypothesis}
The raising construction of Section~\ref{sec:p1-monotone-minimax} is pointwise, so it applies without change to oriented real height trees; only the attainment argument of the finite case used finiteness.

For the generalized trees, let $\mathcal M(T,G)$ denote the class of
all ancestor-preserving maps and $\mathcal M_c(T,G)$ its continuous
subclass. Both classes are nonempty, since a constant map to any
chosen target point belongs to them. For a pair
$\alpha\in\mathcal M(T,G)$, $\beta\in\mathcal M(G,T)$, use the
same four discrepancies as before:
\begin{align*}
 H_T^G(\alpha)&=\sup_{x\in T}|h_G(\alpha x)-h_T(x)|,
 &H_G^T(\beta)&=\sup_{y\in G}|h_T(\beta y)-h_G(y)|,\\
 D_T(\beta\alpha)&=\tfrac12\sup_{x\in T}d_T(x,\beta\alpha x),
 &D_G(\alpha\beta)&=\tfrac12\sup_{y\in G}d_G(y,\alpha\beta y).
\end{align*}
Their maximum is denoted by $\mathcal C(\alpha,\beta)$. The one-sided
quantities are
\begin{align*}
 H_{T,+}^G(\alpha)
 &=\max\{0,\sup_{x\in T}(h_G(\alpha x)-h_T(x))\},\\
 H_{G,+}^T(\beta)
 &=\max\{0,\sup_{y\in G}(h_T(\beta y)-h_G(y))\},\\
 R_T(\beta\alpha)
 &=\sup_{x\in T}\{h_T(x\vee\beta\alpha x)-h_T(x)\},\\
 R_G(\alpha\beta)
 &=\sup_{y\in G}\{h_G(y\vee\alpha\beta y)-h_G(y)\},
\end{align*}
and
\[
 \mathcal C_{\mathrm{up}}(\alpha,\beta)
 =\max\{H_{T,+}^G(\alpha),H_{G,+}^T(\beta),
          \tfrac12R_T(\beta\alpha),\tfrac12R_G(\alpha\beta)\}.
\]
All these nonnegative costs may equal $+\infty$. Each supremum is
taken on the entire tree. No supremum is assumed to be attained.

\begin{proposition}[Ancestor-preserving candidates on oriented real trees]
\label{rt:p1:minimax}
For any two oriented real height trees,
\begin{align}
 d_I(T,G)
 &=\inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C
  =\inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C
  \label{rt:p1:minimax-four}\\
 &=\inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal C_{\mathrm{up}}
  =\inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal C_{\mathrm{up}}.
  \label{rt:p1:minimax-up}
\end{align}
The equalities hold in $[0,+\infty]$. For either cost, a candidate
pair of cost at most a finite $\varepsilon\ge0$ yields the explicit
$\varepsilon$-interleaving
\begin{equation}
 A(x)=\anc_G(\alpha x,h_T(x)+\varepsilon),\qquad
 B(y)=\anc_T(\beta y,h_G(y)+\varepsilon).
 \label{rt:p1:raising}
\end{equation}
No compactness, separability, finite branching, or continuity of the
candidate maps is assumed in this proposition.
\end{proposition}

\begin{proof}
We first compare the two costs. For a height difference, its positive
part is at most its absolute value. Taking the appropriate suprema
gives $H_{T,+}^G(\alpha)\le H_T^G(\alpha)$ and
$H_{G,+}^T(\beta)\le H_G^T(\beta)$. For any $x,z\in T$, the two
nonnegative terms in the path formula give
\[
 h_T(x\vee z)-h_T(x)\le d_T(x,z).
\]
Apply this with $z=\beta\alpha x$, take the supremum over $x$, and
divide by two. This proves
$\tfrac12R_T(\beta\alpha)\le D_T(\beta\alpha)$. For $y,w\in G$
the same path formula gives
$h_G(y\vee w)-h_G(y)\le d_G(y,w)$. Substituting
$w=\alpha\beta y$, taking the supremum, and dividing by two yields
$\tfrac12R_G(\alpha\beta)\le D_G(\alpha\beta)$. Hence
\begin{equation}
 \mathcal C_{\mathrm{up}}(\alpha,\beta)
 \le\mathcal C(\alpha,\beta).
 \label{rt:p1:cost-comparison}
\end{equation}
This argument remains valid for infinite costs.

\smallskip
\noindent\textbf{Construction from a finite one-sided bound.}\enspace
Suppose $\mathcal C_{\mathrm{up}}(\alpha,\beta)\le\varepsilon<\infty$.
The upper-height bounds give
\[
 h_G(\alpha x)\le h_T(x)+\varepsilon,
 \qquad h_T(\beta y)\le h_G(y)+\varepsilon.
\]
Therefore the unique ancestors in \eqref{rt:p1:raising} exist. They
satisfy
\begin{gather*}
 \alpha x\preceq A(x),\quad h_G(A(x))=h_T(x)+\varepsilon,\\
 \beta y\preceq B(y),\quad h_T(B(y))=h_G(y)+\varepsilon.
\end{gather*}
If $x\preceq x'$, then $\alpha x\preceq\alpha x'\preceq A(x')$.
Both $A(x),A(x')$ are ancestors of $\alpha x$ and have ordered
heights $h_T(x)+\varepsilon\le h_T(x')+\varepsilon$. Thus
$A(x)\preceq A(x')$. If $y\preceq y'$, the chain
$\beta y\preceq\beta y'\preceq B(y')$ places $B(y),B(y')$ on
the ancestral ray of $\beta y$. Their ordered heights give
$B(y)\preceq B(y')$. Both maps consequently preserve ancestors and
have exact height shift $\varepsilon$. By
Lemma~\ref{rt:p1:exact-height}, they are continuous and $1$-Lipschitz.

Fix $x\in T$ and put $z=\beta\alpha x$. The one-sided return
bound is
\[
 h_T(x\vee z)\le h_T(x)+2\varepsilon.
\]
Hence, by Lemma~\ref{lem:p1-common-height}(4) applied to the
ancestor $x\vee z$ of $x$, the point $x^{\uparrow2\varepsilon}$ is an
ancestor of $x\vee z$, and therefore of $z$. Ancestor preservation of
$\beta$ gives the other ancestral chain
\[
 z=\beta\alpha x\preceq\beta A(x)\preceq B(A(x)).
\]
The final point has height
$h_T(B(A(x)))=h_G(A(x))+\varepsilon=h_T(x)+2\varepsilon$.
It and $x^{\uparrow2\varepsilon}$ are thus ancestors of $z$ at
one common height. Uniqueness of an ancestor at a prescribed height
proves $B(A(x))=x^{\uparrow2\varepsilon}$.

For the reverse composition fix $y\in G$ and put
$w=\alpha\beta y$. The other return bound says
$h_G(y\vee w)\le h_G(y)+2\varepsilon$. Thus, by
Lemma~\ref{lem:p1-common-height}(4),
$y^{\uparrow2\varepsilon}$ is an ancestor of $y\vee w$ and hence of $w$.
Ancestor preservation of $\alpha$ gives
\[
 w=\alpha\beta y\preceq\alpha B(y)\preceq A(B(y)).
\]
The exact height shifts imply
$h_G(A(B(y)))=h_T(B(y))+\varepsilon=h_G(y)+2\varepsilon$.
The two ancestors of $w$ at this height agree, and therefore
$A(B(y))=y^{\uparrow2\varepsilon}$. This verifies all the
interleaving conditions, also when $\varepsilon=0$.
By \eqref{rt:p1:cost-comparison}, a bound on $\mathcal C$ supplies
the same construction.

\smallskip
\noindent\textbf{Costs of an interleaving.}\enspace
Conversely, let $(A,B)$ be any $\varepsilon$-interleaving. Both
absolute height errors and both upward height errors equal
$\varepsilon$. For $x\in T$, its return $BA(x)=x^{\uparrow2\varepsilon}$
lies above $x$, so
\[
 d_T(x,BA(x))=2\varepsilon,
 \qquad h_T(x\vee BA(x))-h_T(x)=2\varepsilon.
\]
Taking suprema gives $D_T(BA)=\varepsilon$ and
$R_T(BA)=2\varepsilon$. For $y\in G$, the identity
$AB(y)=y^{\uparrow2\varepsilon}$ likewise gives
\[
 d_G(y,AB(y))=2\varepsilon,
 \qquad h_G(y\vee AB(y))-h_G(y)=2\varepsilon,
\]
and hence $D_G(AB)=\varepsilon$ and $R_G(AB)=2\varepsilon$.
Both candidate costs of the interleaving are consequently exactly
$\varepsilon$.

\smallskip
\noindent\textbf{Equality of all four infima.}\enspace
For either cost $\mathcal F\in\{\mathcal C,\mathcal C_{\mathrm{up}}\}$,
the construction proves $d_I(T,G)\le\mathcal F(\alpha,\beta)$ for
every finite-cost candidate. This inequality is automatic for an
infinite-cost candidate, so it holds for every candidate. Taking
infima and using inclusion of the continuous ancestor-preserving class gives
\[
 d_I(T,G)
 \le\inf_{\mathcal M(T,G)\times\mathcal M(G,T)}\mathcal F
 \le\inf_{\mathcal M_c(T,G)\times\mathcal M_c(G,T)}\mathcal F.
\]
If $d_I(T,G)<\infty$, then for every integer $n\ge1$ the definition
of the infimum supplies an interleaving parameter
$\varepsilon_n<d_I(T,G)+1/n$. Its continuous pair has cost
$\varepsilon_n$, by the preceding calculation. The last infimum
is therefore at most $d_I(T,G)+1/n$ for every $n$, and hence at most
$d_I(T,G)$. This proves equality. If $d_I(T,G)=+\infty$, the first
inequality forces both subsequent infima to be $+\infty$.
Equivalently, a finite-cost candidate would produce a finite
interleaving parameter, contradicting the assumed infinite distance.
Thus the extended-value case is included without treating an infinite
shift as a geometric map.
\end{proof}

\subsection{Continuous candidates without ancestor preservation}
\label{rt:p1:continuous-section}

Continuity provides a second way to control the position of an
image relative to its ancestors. Let $\mathcal A(T,G)$ be the
class of all continuous maps from $T$ to $G$, without any order
condition. This class is nonempty because it contains constant
maps. The formulas for $\mathcal C$ and $\mathcal C_{\mathrm{up}}$
above use only heights, intrinsic distances and common ancestors,
so they are defined for pairs in
$\mathcal A(T,G)\times\mathcal A(G,T)$ as well. We first prove
the connected-set fact that replaces ancestor preservation of
the initial candidates.

\begin{lemma}[Connected subsets contain their connecting arcs]
\label{rt:p1:connected-arcs}
Let $T$ be a real tree. If a connected subset $\Omega\subseteq T$
contains points $p,q$, then $[p,q]_T\subseteq\Omega$. In particular,
the continuous image of an arc contains the arc between the
images of its endpoints. If $T$ is an oriented real height
tree and all points of such an image have height at most $t$, then
the least common ancestor of its endpoint images has height at most
$t$.
\end{lemma}

\begin{proof}
Fix a point $w\in T$. On $T\setminus\{w\}$ define $u\sim v$
when the arc $[u,v]_T$ avoids $w$. This relation is reflexive
and symmetric. To see transitivity, recall directly why
\[
 [u,v]_T\subseteq [u,z]_T\cup[z,v]_T
 \qquad(u,v,z\in T).
\]
The arcs from $z$ to $u$ and from $z$ to $v$ share an initial
arc: if they contain the same point, uniqueness of arcs makes
their initial segments to that point equal. The lengths of
their common initial segments form a closed bounded interval,
because both arcs are compact isometric intervals. Thus there
is a last common point. The remaining tails from that point
to $u$ and $v$ are disjoint except at their common endpoint;
their union is an arc from $u$ to $v$. Uniqueness identifies
it with $[u,v]_T$, proving the inclusion. If both arcs through
$z$ avoid $w$, their union and hence $[u,v]_T$ avoid $w$.
This proves transitivity.

Each equivalence class is open in $T\setminus\{w\}$. Indeed,
let $u\ne w$. If the arc $[u,v]_T$ passed through $w$, then, this arc being isometric to an interval,
\[
 d_T(u,v)=d_T(u,w)+d_T(w,v)\ge d_T(u,w).
\]
Hence every $v$ with $d_T(u,v)<d_T(u,w)$ satisfies $u\sim v$: the open ball of
radius $d_T(u,w)$ around $u$ lies in the class of $u$. The complement
of a class in $T\setminus\{w\}$ is a union of other classes and is also open.

Now suppose an interior point $w$ of $[p,q]_T$ were missing
from $\Omega$, so that $\Omega\subseteq T\setminus\{w\}$. Let $C_p$ be the class of $p$. Since $w\in[p,q]_T$, the point $q$ does not belong to $C_p$, and
\[
 \Omega=\bigl(\Omega\cap C_p\bigr)\cup\bigl(\Omega\setminus C_p\bigr),\qquad
 p\in\Omega\cap C_p,\qquad q\in\Omega\setminus C_p .
\]
The two sets on the right are disjoint, nonempty and relatively open in $\Omega$, contrary to connectedness. The endpoints already lie
in $\Omega$, so the whole arc lies there.

A continuous image of an arc is connected and contains the
endpoint images, proving the second assertion. In an oriented
real height tree, the least common ancestor of two points
belongs to their connecting arc, as proved before
\eqref{rt:p1:path-formula}. The final height assertion follows.
\end{proof}

\begin{proposition}[Minimax over all continuous candidates]
\label{rt:p1:continuous-minimax}
For any oriented real height trees $T,G$,
\begin{equation}
 d_I(T,G)
 =\inf_{\mathcal A(T,G)\times\mathcal A(G,T)}\mathcal C
 =\inf_{\mathcal A(T,G)\times\mathcal A(G,T)}
       \mathcal C_{\mathrm{up}}.
 \label{rt:p1:continuous-identities}
\end{equation}
The equalities hold in $[0,+\infty]$. If a continuous candidate
pair has either cost at most a finite $\varepsilon\ge0$, the
maps in~\eqref{rt:p1:raising} form an $\varepsilon$-interleaving
and are $1$-Lipschitz. No ancestor-preservation assumption is
imposed on the initial candidates.
\end{proposition}

\begin{proof}
The comparison $\mathcal C_{\mathrm{up}}\le\mathcal C$ in
\eqref{rt:p1:cost-comparison} uses only the inequalities
between a positive part and an absolute value and between
$h_T(x\vee z)-h_T(x)$ and $d_T(x,z)$. It therefore remains
valid without any order assumption on the maps. It suffices
to start with continuous maps $\alpha:T\to G$, $\beta:G\to T$
such that $\mathcal C_{\mathrm{up}}(\alpha,\beta)
\le\varepsilon<\infty$. By the definition of this cost,
\begin{align}
 h_G(\alpha x)&\le h_T(x)+\varepsilon,
 &h_T(\beta y)&\le h_G(y)+\varepsilon,
 \label{rt:p1:continuous-upper}\\
 h_T(x\vee\beta\alpha x)&\le h_T(x)+2\varepsilon,
 &h_G(y\vee\alpha\beta y)&\le h_G(y)+2\varepsilon
 \label{rt:p1:continuous-return}
\end{align}
for every $x\in T$ and $y\in G$.

\smallskip
\noindent\textbf{Existence and heights of the corrected maps.}\enspace
The two bounds in~\eqref{rt:p1:continuous-upper} make the
unique ancestors
\[
 A(x)=\anc_G(\alpha x,h_T(x)+\varepsilon),\qquad
 B(y)=\anc_T(\beta y,h_G(y)+\varepsilon)
\]
well defined. Their heights are
\begin{equation}
 h_G(Ax)=h_T(x)+\varepsilon,
 \qquad h_T(By)=h_G(y)+\varepsilon.
 \label{rt:p1:continuous-exact-heights}
\end{equation}

\smallskip
\noindent\textbf{Ancestor preservation of $A$.}\enspace
Let $x\preceq x'$ in $T$. Each point $z$ of $[x,x']_T$
satisfies $h_T(z)\le h_T(x')$. Equation
\eqref{rt:p1:continuous-upper} gives
\[
 h_G(\alpha z)\le h_T(z)+\varepsilon
                 \le h_T(x')+\varepsilon.
\]
The image $\alpha([x,x']_T)$ is connected, so
Lemma~\ref{rt:p1:connected-arcs} shows that it contains
$[\alpha x,\alpha x']_G$. In particular,
\[
 h_G(\alpha x\vee\alpha x')\le h_T(x')+\varepsilon.
\]
By Lemma~\ref{lem:p1-common-height}(3), the ancestors of
$\alpha x$ and $\alpha x'$ at height $h_T(x')+\varepsilon$
agree, and the ancestor of $\alpha x'$ there is $A(x')$. The point $A(x)$ lies on the ray from $\alpha x$
at the no greater height $h_T(x)+\varepsilon$. Thus
$A(x)\preceq A(x')$.

\smallskip
\noindent\textbf{Ancestor preservation of $B$.}\enspace
Let $y\preceq y'$ in $G$. For every $z\in[y,y']_G$,
\[
 h_T(\beta z)\le h_G(z)+\varepsilon
                 \le h_G(y')+\varepsilon.
\]
The connected image $\beta([y,y']_G)$ contains
$[\beta y,\beta y']_T$, and its upper height bound gives
\[
 h_T(\beta y\vee\beta y')\le h_G(y')+\varepsilon.
\]
By Lemma~\ref{lem:p1-common-height}(3), the ancestor $B(y')$ of
$\beta y'$ at this last height is also the ancestor of $\beta y$ at
that height. Since $B(y)$
is on the ray from $\beta y$ at height
$h_G(y)+\varepsilon\le h_G(y')+\varepsilon$, it lies below
$B(y')$. This proves $B(y)\preceq B(y')$.

Both corrected maps now preserve ancestors and have the
exact heights in~\eqref{rt:p1:continuous-exact-heights}.
Lemma~\ref{rt:p1:exact-height} proves that each is
$1$-Lipschitz and hence continuous. In particular, continuity
of the corrected maps has not been inferred from an
unproved continuity assertion about the ancestor operation.

\smallskip
\noindent\textbf{The return identity on $T$.}\enspace
Fix $x\in T$, put $t_x=h_T(x)+2\varepsilon$, and set
$z=\beta\alpha x$, $z'=\beta(Ax)$. The segment
$[\alpha x,A(x)]_G$ is ancestral and has heights at most
$h_T(x)+\varepsilon$. By~\eqref{rt:p1:continuous-upper},
every point $\beta(y_1)$ with $y_1$ in this segment has height at most
$h_G(y_1)+\varepsilon\le t_x$. The image $\beta([\alpha x,A(x)]_G)$ is
connected and contains $z$ and $z'$, so
Lemma~\ref{rt:p1:connected-arcs} gives
\[
 h_T(z\vee z')\le t_x.
\]
The first bound in~\eqref{rt:p1:continuous-return} also gives
$h_T(x\vee z)\le t_x$. Hence $p=\anc_T(z,t_x)$ exists, and
Lemma~\ref{lem:p1-common-height}(4), applied to the ancestors
$z\vee z'$ and $x\vee z$ of $z$, shows that $p$ lies above both
of them. It is therefore an ancestor of both $z'$ and $x$. By
definition $B(Ax)$ is the ancestor of $z'$ at height
$h_G(Ax)+\varepsilon=h_T(x)+2\varepsilon=t_x$, so uniqueness
of an ancestor at a prescribed height gives $B(Ax)=p$.
Since $p$ is also the ancestor of $x$ at height $t_x$,
\[
 B(Ax)=x^{\uparrow2\varepsilon}.
\]

\smallskip
\noindent\textbf{The return identity on $G$.}\enspace
Fix $y\in G$, put $t_y=h_G(y)+2\varepsilon$, and set
$w=\alpha\beta y$, $w'=\alpha(By)$. The segment
$[\beta y,B(y)]_T$ has heights at most
$h_G(y)+\varepsilon$. Its $\alpha$-image therefore has
heights at most $t_y$, by~\eqref{rt:p1:continuous-upper}, and it
is a connected set containing $w$ and $w'$.
Lemma~\ref{rt:p1:connected-arcs} implies
$h_G(w\vee w')\le t_y$. The second return bound gives
$h_G(y\vee w)\le t_y$. Thus $q=\anc_G(w,t_y)$ lies above both
common ancestors, by Lemma~\ref{lem:p1-common-height}(4), and is an
ancestor of both $w'$ and $y$.
The point $A(By)$ is the ancestor of $w'$ at height
$h_T(By)+\varepsilon=h_G(y)+2\varepsilon=t_y$. Uniqueness
gives $A(By)=q$, and its characterization as an ancestor
of $y$ gives
\[
 A(By)=y^{\uparrow2\varepsilon}.
\]
Together with the exact heights and continuity, these are
all the conditions for an $\varepsilon$-interleaving. No
step required $\varepsilon>0$, so zero cost is included.

\smallskip
\noindent\textbf{Equality of the extended infima.}\enspace
The construction shows
$d_I(T,G)\le\mathcal C_{\mathrm{up}}(\alpha,\beta)
\le\mathcal C(\alpha,\beta)$ for every finite-cost continuous
pair; the lower bound is automatic for an infinite cost.
Conversely, any exact $\varepsilon$-interleaving is a pair
in $\mathcal A(T,G)\times\mathcal A(G,T)$, and both of its
costs equal $\varepsilon$, by the calculation in the proof
of Proposition~\ref{rt:p1:minimax}. If $d_I(T,G)<\infty$, choose
interleaving parameters $\varepsilon_n<d_I(T,G)+1/n$.
The costs of these pairs bound both continuous-candidate
infima above by $d_I(T,G)+1/n$ for every $n\ge1$. Letting
$n$ increase proves equality with the lower bound $d_I$.
If $d_I(T,G)=+\infty$, a continuous pair of finite cost
would produce a finite interleaving, which is impossible.
Both infima are then $+\infty$. This proves
\eqref{rt:p1:continuous-identities} in all cases.
\end{proof}

\begin{corollary}[Continuous-candidate attainment]
\label{rt:p1:continuous-attainment}
Suppose $d_I(T,G)<\infty$. Either infimum in
\eqref{rt:p1:continuous-identities} is attained if and only
if an optimal interleaving exists. Whenever it exists, the
same optimal interleaving attains both costs in each of the
three candidate classes of Theorem~\ref{thm:p1-B}. In
particular, all these minima exist for finite merge trees.
\end{corollary}

\begin{proof}
A continuous minimizing pair has cost $d_I(T,G)$, so the
construction of Proposition~\ref{rt:p1:continuous-minimax}
corrects it to a $d_I(T,G)$-interleaving. Conversely, an
optimal interleaving is continuous and ancestor preserving,
and both of its costs equal $d_I(T,G)$. It therefore lies
in all three candidate classes and attains every displayed
infimum. Finite trees have an optimal interleaving by
Theorem~\ref{thm:p1-exact-leaf-maps}.
\end{proof}

The two propositions just proved give Theorem~\ref{thm:p1-B}, and, together with the finite results of Sections~\ref{sec:p1-monotone-minimax}--\ref{sec:p1-examples}, Theorem~\ref{thm:p1-A}.

\begin{proof}[Proof of Theorem~\ref{thm:p1-B}]
Let $T,G$ be oriented real height trees. Proposition~\ref{rt:p1:minimax} gives
\[
 d_I(T,G)=\inf\mathcal C=\inf\mathcal C_{\mathrm{up}}\in[0,+\infty]
\]
over all ancestor-preserving pairs and over continuous ancestor-preserving pairs, without continuity of the initial maps. Proposition~\ref{rt:p1:continuous-minimax} gives the same two identities over all continuous pairs, without ancestor preservation. Neither proposition assumes finiteness of the distance, compactness, separability or finite branching, and the class of Section~\ref{rt:p1:section} requires neither a finite leaf set nor a locally finite cell structure: the stars of Section~\ref{subsec:p1-stars} have countably many branches at their root.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:p1-A}]
Let $T,G$ be finite merge trees. With the conventions of Section~\ref{rt:p1:section} they are oriented real height trees, with the same ancestors, least common ancestors, path metrics and interleavings.

\emph{The identity and its attainment.} Over ancestor-preserving pairs and over continuous ancestor-preserving pairs, Proposition~\ref{thm:p1-monotone-minimax} gives $d_I(T,G)=\min\mathcal C$. Over all continuous pairs, Proposition~\ref{rt:p1:continuous-minimax} gives $d_I(T,G)=\inf\mathcal C$, and Corollary~\ref{rt:p1:continuous-attainment} shows that this infimum is a minimum, since finite trees have an optimal interleaving by Theorem~\ref{thm:p1-exact-leaf-maps}.

\emph{The raising construction.} If an ancestor-preserving pair has cost at most a finite $\varepsilon$, the formulas \eqref{eq:p1-raising-formulas} define an $\varepsilon$-interleaving by $1$-Lipschitz maps (Proposition~\ref{thm:p1-monotone-minimax}); for a continuous pair the same formulas do so by Proposition~\ref{rt:p1:continuous-minimax}.

\emph{The one-sided cost.} Corollary~\ref{cor:p1-one-sided-minimax} gives $d_I(T,G)=\min\mathcal C_{\mathrm{up}}$ over the two ancestor-preserving classes, and Proposition~\ref{rt:p1:continuous-minimax} with Corollary~\ref{rt:p1:continuous-attainment} over all continuous pairs. The inequality $\mathcal C_{\mathrm{up}}\le\mathcal C$ is Proposition~\ref{prop:p1-one-sided-comparison}, and \eqref{rt:p1:cost-comparison} for pairs that need not preserve ancestors. Proposition~\ref{prop:p1-fork-ray} exhibits a continuous ancestor-preserving pair with $\mathcal C_{\mathrm{up}}=\Lambda/2<\Lambda=\mathcal C$.

\emph{The two readings of Pegoraro's conjecture.} The identity just proved is the reading with an inner maximum and suprema over the full trees. For the inner minimum, Proposition~\ref{prop:p1-translated-fork} gives two-leaf trees with injective vertex heights for which the infimum of the inner minimum is $0$, whereas $d_I(T,G)=c>0$.
\end{proof}

The ancestor-preserving and continuous candidate classes
are different: one permits discontinuities, while the
other permits changes of branch along images of ancestral
segments. Neither Proposition~\ref{rt:p1:minimax} nor Proposition~\ref{rt:p1:continuous-minimax} allows arbitrary set maps without
either requirement, as the following construction shows.

\begin{proposition}[Failure for unrestricted set maps]
\label{rt:p1:arbitrary-maps-fail}
There are finite merge trees $T,G$ with $d_I(T,G)=1/2$ and
bijections $F_N:T\to G$, $N\ge1$, such that
\[
 \mathcal C(F_N,F_N^{-1})=\frac1{2N}.
\]
Consequently the infimum of either cost over unrestricted
pairs of set maps can be zero at positive interleaving
distance.
\end{proposition}

\begin{proof}
Let $T$ have two leaves of height zero merging at height
one, followed by the upper ray, and let $G=[0,\infty)$
with its coordinate height. Below the merger represent
points of $T$ as $(b,t)$, with $b\in\{0,1\}$ and
$0\le t<1$. At heights $t\ge1$, there is just one point of
$T$ at each height $t$. Fix a positive integer $N$, and
partition $[0,1)$ into the half-open intervals
\[
 I_k=[k/N,(k+1)/N),\qquad k=0,\ldots,N-1.
\]
For $t\in I_k$ define
\[
 F_N(b,t)=\frac{k}{N}+
          \frac{t-k/N}{2}+\frac{b}{2N},
 \qquad F_N(t)=t\quad(t\ge1).
\]
For each $k$, branch zero maps bijectively to the first
half of $I_k$ and branch one maps bijectively to its
second half. The half-open endpoints make these images
disjoint with union $I_k$. The images of all such
intervals, together with the identity image $[1,\infty)$,
partition $G$. Thus $F_N$ is a bijection and its inverse
is a well-defined set map.

Writing $u=t-k/N\in[0,1/N)$ gives
\[
 F_N(b,t)-t=-u/2+b/(2N).
\]
Its absolute value is at most $1/(2N)$ and equals that
value when $b=1$ and $u=0$. Above the merger it is zero.
The forward height cost is therefore $1/(2N)$, and
bijectivity gives the same inverse height cost. Both
composites are identities, so their return costs vanish.
This proves the asserted exact value of $\mathcal C$.

For completeness, we compute $d_I(T,G)$. The two leaves of $T$ are $(0,0)$ and $(1,0)$, and every point of $T$ of height at least one lies on the upper ray. Suppose that $(A,B)$ is an $\varepsilon$-interleaving with $\varepsilon<1/2$. The fiber of $G$ at height $\varepsilon$ is the single point $\varepsilon$, so $A(0,0)=A(1,0)$, and the return identity gives
\[
 (0,2\varepsilon)=(0,0)^{\uparrow2\varepsilon}=B\bigl(A(0,0)\bigr)=B\bigl(A(1,0)\bigr)=(1,0)^{\uparrow2\varepsilon}=(1,2\varepsilon).
\]
This is impossible, because $2\varepsilon<1$ and the two branches meet only at height one. At $\varepsilon=1/2$, define $A:T\to G$ and $B:G\to T$ by
\[
 A(x)=h_T(x)+\tfrac12,\qquad
 B(y)=\begin{cases}(0,y+\frac12),&0\le y<\frac12,\\[2pt]
 \text{the point of the upper ray of height }y+\frac12,&y\ge\frac12.\end{cases}
\]
If $x\preceq x'$, then $h_T(x)\le h_T(x')$ and $A(x)\le A(x')$; every value of $B$ lies on the ancestral ray of the leaf $(0,0)$, at the increasing height $y+\frac12$, so $B$ preserves ancestors by Lemma~\ref{lem:p1-common-height}(1). Both maps have exact height shift $1/2$ and are continuous
by Lemma~\ref{rt:p1:exact-height}. Since $A(x)\ge\frac12$ and $h_T(B(y))=y+\frac12$,
\[
 h_T\bigl(B(A(x))\bigr)=h_T(x)+1\ge1,\qquad A\bigl(B(y)\bigr)=y+1=y^{\uparrow1}.
\]
The point $B(A(x))$ and $x^{\uparrow1}$ are points of the upper ray of $T$ of the same height $h_T(x)+1$, hence equal. This proves a $1/2$-interleaving
and hence $d_I(T,G)=1/2$.

Finally, $0\le\mathcal C_{\mathrm{up}}\le\mathcal C$ for
these set maps by the same pointwise cost comparison,
so both unrestricted infima are zero as $N\to\infty$.
The inverse $F_N^{-1}$ switches between the two branches
at adjacent half-intervals below the merger. It is neither
continuous nor ancestor preserving. Thus these pairs
belong to neither of the two larger admissible classes
used in Theorems~\ref{thm:p1-A} and~\ref{thm:p1-B}.
\end{proof}

\subsection{Compact height slabs and optimal maps}
Attainment needs a compactness hypothesis on the trees. The hypothesis used here bounds the height on both sides and asks the resulting slabs to be compact; it is weaker than compactness of sublevels.

\begin{definition}[Compactness of height slabs]
\label{rt:p1:slab-compactness}
An oriented real height tree is \emph{height-slab compact} if the set
\[
 T_{[a,b]}=\{x\in T:a\le h_T(x)\le b\}
\]
is compact for every pair of finite real numbers $a\le b$.
The height fiber at $t\in\mathbb R$ is
$T_t=\{x\in T:h_T(x)=t\}$. Empty slabs and fibers are allowed.
\end{definition}

This condition is strictly weaker than compactness of all height
sublevels $T_{\le b}=\{x\in T:h_T(x)\le b\}$. Indeed, each slab
is a closed subset of its upper sublevel, so compact sublevels
imply compact slabs. Conversely, the oriented line
$T=\mathbb R$ with $h_T(x)=x$ has compact slabs $[a,b]$, whereas
its sublevel $(-\infty,b]$ is unbounded and therefore noncompact.

\begin{proposition}[Completeness and compact fibers]
\label{rt:p1:slab-equivalence}
An oriented real height tree is height-slab compact if and only if
it is complete as a metric space and every height fiber is compact.
\end{proposition}

\begin{proof}
\smallskip
\noindent\textbf{Compact slabs imply the two stated properties.}\enspace
Each fiber is the slab $T_{[t,t]}$, so it is compact. Let $(x_n)$
be a Cauchy sequence in $T$. By
\eqref{rt:p1:height-lipschitz}, its heights form a Cauchy sequence
in $\mathbb R$ and hence are bounded. Choose finite $a\le b$
containing all of these heights. The sequence lies in the compact
slab $T_{[a,b]}$ and therefore has a subsequence
$x_{n_k}\to x\in T_{[a,b]}$. For any $\kappa>0$, the Cauchy
property gives $d_T(x_n,x_m)<\kappa/2$ for all $n,m$ sufficiently
large. Choose a sufficiently late subsequence term with
$d_T(x_{n_k},x)<\kappa/2$. For every sufficiently large $n$, the
triangle inequality then gives $d_T(x_n,x)<\kappa$.
Thus the entire Cauchy sequence converges, proving completeness.

\smallskip
\noindent\textbf{Complete trees with compact fibers have totally
bounded slabs.}\enspace
Assume now completeness and compactness of every fiber. Fix finite
$a\le b$ and set $Z=T_{[a,b]}$. An empty slab is compact, so
assume $Z$ is nonempty. Since $h_T$ is continuous, $Z$ is closed
in $T$, and hence complete. We show that $Z$ is totally bounded:
for every positive radius, finitely many open metric balls cover $Z$.
Suppose this fails at a radius $r_0>0$. Choose $x_1\in Z$.
After $x_1,\ldots,x_n$ have been chosen, their open
radius-$r_0$ balls do not cover $Z$, so choose $x_{n+1}$
outside their union. This gives
\[
 d_T(x_n,x_m)\ge r_0\qquad(n\ne m).
\]
The heights lie in the compact real interval $[a,b]$. Passing
to a subsequence, they converge to some $t\in[a,b]$.
Discard finitely many terms so that
$|h_T(x_n)-t|<r_0/16$ for every remaining $n$.
The pairwise separation remains valid. For distinct indices,
\eqref{rt:p1:path-formula} gives
\[
 h_T(x_n\vee x_m)
 =\frac{d_T(x_n,x_m)+h_T(x_n)+h_T(x_m)}2
 \ge t+\frac{7r_0}{16}.
\]
Set $t_1=t+r_0/4$. Since $h_T(x_n)<t+r_0/16<t_1$, the point
\[
 z_n=\anc_T(x_n,t_1)
\]
exists and belongs to the fiber $T_{t_1}$. We claim that
$z_n\vee z_m=x_n\vee x_m$ for $n\ne m$. The point $x_n\vee x_m$
is an ancestor of $x_n$ of height at least $t+7r_0/16>t_1$, so
Lemma~\ref{lem:p1-common-height}(1) gives
$z_n\preceq x_n\vee x_m$; likewise $z_m\preceq x_n\vee x_m$.
Hence $x_n\vee x_m$ is a common ancestor of $z_n,z_m$, and
$z_n\vee z_m\preceq x_n\vee x_m$ by
Lemma~\ref{lem:p1-common-height}(2). Conversely,
$x_n\preceq z_n\preceq z_n\vee z_m$ and
$x_m\preceq z_m\preceq z_n\vee z_m$, so $z_n\vee z_m$ is a common
ancestor of $x_n,x_m$ and $x_n\vee x_m\preceq z_n\vee z_m$.
Antisymmetry of $\preceq$ proves the claim. Therefore, by
\eqref{rt:p1:path-formula},
\[
 d_T(z_n,z_m)
 =2h_T(x_n\vee x_m)-2t_1
 \ge2\Bigl(t+\frac{7r_0}{16}\Bigr)-2\Bigl(t+\frac{r_0}{4}\Bigr)
 =\frac{3r_0}{8}.
\]
Compactness of $T_{t_1}$ gives a finite cover by open balls of radius
$3r_0/16$. Each such ball contains at most one $z_n$, because
two points in it would have distance strictly smaller than
$3r_0/8$. A finite cover cannot contain the infinitely many
distinct points $z_n$, a contradiction. This proves total
boundedness of $Z$.

\smallskip
\noindent\textbf{Completeness and total boundedness give compactness.}\enspace
Here is the sequential argument with its compactness conclusion.
Given a sequence in $Z$, cover $Z$ by finitely many balls of
radius $1/2$. One of these balls contains infinitely many of
its terms. At the next stage, a finite cover by balls of radius
$1/4$ has a member containing infinitely many terms from that
first infinite subsequence. Continue with radii $2^{-k}$,
each time retaining an infinite subset of the preceding indices.
Choose an increasing-index diagonal subsequence. For each $k$,
all sufficiently late terms of that subsequence belong to a single
radius-$2^{-k}$ ball, so their pairwise distances are less than
$2^{1-k}$. The subsequence is Cauchy and therefore converges
in the complete set $Z$.

To see directly why this implies compactness, let $\mathcal U$
be an open cover of $Z$. There is a radius $\lambda>0$ such
that, for every $x\in Z$, the relative ball $B_Z(x,\lambda)$
is contained in some member of $\mathcal U$. If there were no
such radius, one could choose $x_n\in Z$ for which
$B_Z(x_n,1/n)$ is contained in no cover member. A convergent
subsequence $x_{n_k}\to x$, whose existence was just proved,
contradicts this: choose $U\in\mathcal U$ containing $x$ and
$r>0$ with $B_Z(x,r)\subset U$. For large $k$,
$d_T(x_{n_k},x)<r/2$ and $1/n_k<r/2$, and hence
$B_Z(x_{n_k},1/n_k)\subset U$. Having obtained $\lambda$,
choose a finite radius-$\lambda$ ball cover by total boundedness
and place each ball inside a member of $\mathcal U$. These
finitely many members cover $Z$. Thus $Z$ is compact.
\end{proof}

We will also use separability of every height-slab compact tree.
For each pair of positive integers $k,m$, cover the compact slab
$T_{[-k,k]}$ by finitely many open balls of radius $1/m$ centered
at points of that slab. Empty slabs contribute no centers. The
union of the resulting finite sets of centers over all $k,m$
is countable. To check density at $x\in T$, choose $k$ with
$|h_T(x)|\le k$; the chosen centers for that slab approach $x$
within $1/m$ as $m$ increases. Thus the union is dense in $T$.

\begin{lemma}[Sequential compactness of exact-height maps]
\label{rt:p1:map-compactness}
Let $T,G$ be oriented real height trees, with $T$ separable and
$G$ height-slab compact. Suppose $s_n\to s$ is a sequence
of finite real numbers and that
$F_n:T\to G$ preserves ancestors with
$h_G(F_nx)=h_T(x)+s_n$ for every $x\in T$. Then some subsequence
converges at every point to an ancestor-preserving, $1$-Lipschitz map
$F:T\to G$ with $h_G(Fx)=h_T(x)+s$. Convergence along that
subsequence is uniform on each compact subset of $T$.
\end{lemma}

\begin{proof}
\smallskip
\noindent\textbf{A countable dense set.}\enspace
Separability of $T$ provides a countable dense subset. Enumerate
it as $(x_j)_{j\ge1}$, allowing repetitions if necessary.

\smallskip
\noindent\textbf{A subsequence on the dense set.}\enspace
The convergent sequence $(s_n)$ is bounded both below and above,
say $m_0\le s_n\le M_0$ for every $n$. For each fixed $j$,
all points $F_n(x_j)$ belong to the compact slab
$G_{[h_T(x_j)+m_0,\,h_T(x_j)+M_0]}$.
A sequence in a compact metric space has a
convergent subsequence: choose successive finite ball covers with
radii tending to zero and retain a nested infinite subset of indices
in one ball at each stage. The resulting diagonal subsequence is
Cauchy. The closures of its tails in the compact space are nonempty
nested compact sets. Their intersection is nonempty, because an empty
intersection would make their open complements a cover with a finite
subcover, contradicting nestedness and nonemptiness. Any point in
that intersection is the limit: once a tail has diameter less than
a given tolerance, its closure has diameter at most that tolerance
and contains the chosen point. Apply this fact first at $x_1$, then to a
subsequence at $x_2$, and continue. Choose the diagonal subsequence
by selecting its $j$th index from the $j$th nested infinite set of
indices, increasing the indices at every step. For each fixed $j$,
its tail is contained in the subsequence selected for $x_j$.
Thus $F_n(x_j)$ converges for every $j$ along one subsequence.
Relabel this subsequence by $n$.

\smallskip
\noindent\textbf{Extension of convergence to every point.}\enspace
Every $F_n$ is $1$-Lipschitz by Lemma~\ref{rt:p1:exact-height}.
Fix $x\in T$ and a tolerance $\kappa>0$. Choose $x_j$ with
$d_T(x,x_j)<\kappa/3$. For all sufficiently large $n,m$, convergence
at $x_j$ gives $d_G(F_nx_j,F_mx_j)<\kappa/3$. Therefore
\begin{align*}
 d_G(F_nx,F_mx)
 &\le d_G(F_nx,F_nx_j)+d_G(F_nx_j,F_mx_j)
       +d_G(F_mx_j,F_mx)\\
 &\le 2d_T(x,x_j)+d_G(F_nx_j,F_mx_j)<\kappa.
\end{align*}
The sequence $F_nx$ is Cauchy. The target $G$ is complete by
Proposition~\ref{rt:p1:slab-equivalence}, so this sequence
converges to a point of $G$. Define that limit to be $Fx$.

\smallskip
\noindent\textbf{Properties of the limit.}\enspace
For $x,z\in T$, continuity of the metric gives
\[
 d_G(Fx,Fz)=\lim_{n\to\infty}d_G(F_nx,F_nz)\le d_T(x,z).
\]
Thus $F$ is $1$-Lipschitz. Height continuity, already proved in
\eqref{rt:p1:height-lipschitz}, gives
\[
 h_G(Fx)=\lim_{n\to\infty}h_G(F_nx)
        =\lim_{n\to\infty}(h_T(x)+s_n)=h_T(x)+s.
\]
If $x\preceq z$, then $F_nx\preceq F_nz$ for every $n$.
The closed-order characterization \eqref{rt:p1:closed-order}
therefore implies $Fx\preceq Fz$. This proves ancestor preservation.

Finally, let $\mathcal K\subset T$ be compact and let $\kappa>0$. Choose a
finite set $z_1,\ldots,z_{k_0}\in\mathcal K$ whose open balls of radius
$\kappa/3$ cover $\mathcal K$. Pointwise convergence makes
$\max_i d_G(F_nz_i,Fz_i)<\kappa/3$ for all sufficiently large $n$.
For $x\in \mathcal K$, choose $i$ with $d_T(x,z_i)<\kappa/3$. The Lipschitz
bounds for $F_n,F$ give
\[
 d_G(F_nx,Fx)
 \le d_T(x,z_i)+d_G(F_nz_i,Fz_i)+d_T(z_i,x)<\kappa.
\]
This estimate is independent of $x\in \mathcal K$, proving uniform
convergence on $\mathcal K$.
\end{proof}

\begin{proposition}[Optimal interleavings under compact height slabs]
\label{rt:p1:attainment}
Let $T,G$ be height-slab compact oriented real height trees,
or equivalently complete oriented real height trees with compact
height fibers. Assume $\delta=d_I(T,G)<\infty$. Then there exists a
$\delta$-interleaving. Every infimum in
\eqref{rt:p1:minimax-four}--\eqref{rt:p1:minimax-up} and
\eqref{rt:p1:continuous-identities} is a minimum,
attained by the same continuous pair of maps.
\end{proposition}

\begin{proof}
The equivalence of the two stated hypotheses is
Proposition~\ref{rt:p1:slab-equivalence}. The finite-net argument
preceding Lemma~\ref{rt:p1:map-compactness} shows that both
trees are separable.
For each integer $n\ge1$, choose an $\varepsilon_n$-interleaving
$(A_n,B_n)$ with
\[
 \delta\le\varepsilon_n<\delta+1/n.
\]
The left inequality holds because $\delta$ is the infimum of all
interleaving parameters, and the right inequality is available by
the definition of that infimum. Hence $\varepsilon_n\to\delta$.
Apply Lemma~\ref{rt:p1:map-compactness} to the maps $A_n:T\to G$.
After extracting a subsequence, they converge at every point to a
continuous ancestor-preserving map $A:T\to G$ of exact height
shift $\delta$. Apply the same lemma to the corresponding
subsequence of $B_n:G\to T$. Extracting a further subsequence
preserves the convergence of $A_n$, and gives pointwise convergence
of $B_n$ to a continuous ancestor-preserving map $B:G\to T$ of
the same exact height shift. All four types of maps are
$1$-Lipschitz.

It remains to pass both composition identities to the limit. This
requires accounting for the moving input to each outer map.
For a fixed $x\in T$,
\begin{align*}
 d_T(B_n(A_nx),B(Ax))
 &\le d_T(B_n(A_nx),B_n(Ax))+d_T(B_n(Ax),B(Ax))\\
 &\le d_G(A_nx,Ax)+d_T(B_n(Ax),B(Ax))\longrightarrow0.
\end{align*}
The first term tends to zero by convergence at $x$. The second
tends to zero because $Ax$ is a fixed point of $G$ and $B_n$
converges at every point of $G$. On the other hand,
\[
 B_n(A_nx)=x^{\uparrow2\varepsilon_n},\qquad
 d_T(x^{\uparrow2\varepsilon_n},x^{\uparrow2\delta})
       =2|\varepsilon_n-\delta|\longrightarrow0.
\]
Uniqueness of a limit in a metric space yields
$B(Ax)=x^{\uparrow2\delta}$.

For a fixed $y\in G$, the other composition satisfies
\begin{align*}
 d_G(A_n(B_ny),A(By))
 &\le d_G(A_n(B_ny),A_n(By))+d_G(A_n(By),A(By))\\
 &\le d_T(B_ny,By)+d_G(A_n(By),A(By))\longrightarrow0.
\end{align*}
Here the second term concerns the fixed point $By\in T$.
The original interleaving identities and
\eqref{rt:p1:shift-identities} also give
\[
 A_n(B_ny)=y^{\uparrow2\varepsilon_n}\longrightarrow
 y^{\uparrow2\delta}.
\]
Therefore $A(By)=y^{\uparrow2\delta}$. Both exact height
identities and both composition identities now hold, so $(A,B)$
is a $\delta$-interleaving. The computation in the proof of
Proposition~\ref{rt:p1:minimax} gives
$\mathcal C(A,B)=\mathcal C_{\mathrm{up}}(A,B)=\delta$.
Its continuous pair is admissible for all four minimizations
in Proposition~\ref{rt:p1:minimax} and attains their common infimum.
No step required $\delta>0$.
Corollary~\ref{rt:p1:continuous-attainment} applies to this
optimal interleaving and gives the two additional minima over
all continuous pairs without an order requirement.
\end{proof}

\subsection{Compact cores, finite distances, and separation}
\label{subsec:p1-compact-cores}
The main examples of height-slab compact trees are compact real trees with a ray attached at a root. For them the distance is always finite, so Proposition~\ref{rt:p1:attainment} applies to every pair, and $d_I$ separates height-isometry classes.

Let $(K,d_K)$ be a nonempty compact real tree with a distinguished
point $o$, called its root, and let $b\in\mathbb R$ be a prescribed
root height. Attach a copy of $[0,\infty)$ to $K$ by identifying its
point $0$ with $o$. Use the path metric on the resulting tree and
set
\begin{equation}
 h(x)=b-d_K(o,x)\quad(x\in K),\qquad
 h(t)=b+t\quad(t\in[0,\infty)).
 \label{rt:p1:core-height}
\end{equation}
The two definitions agree at the identified point. We call this an
\emph{oriented real tree with a compact core}. The core may consist
of one point. It need not have finitely many leaves or branch points.

For a core point, its upward ray follows the unique arc toward $o$
and then the attached ray. Along this path the height increases by
the traversed distance. For a point on the attached ray, use its
remaining upper part. These rays are coherent. Two rootward arcs
in $K$ intersect in an arc ending at $o$: their intersection is
nonempty and compact; if it contains two points, the arc between
them belongs to each of the two original arcs, by uniqueness of
arcs in a real tree. Consequently the intersection is a closed
subinterval of either rootward arc, with an initial point. The
upper rays therefore have an initial common point. The cases
involving points of the attached ray have the same property
directly on that ray. Thus the construction is an oriented real
height tree in the preceding sense.

\begin{corollary}[Attained formulas for arbitrary compact real cores]
\label{rt:p1:compact-core}
For two oriented real trees with compact cores, $d_I(T,G)$ is finite
and attained. Both costs in Propositions~\ref{rt:p1:minimax}
and~\ref{rt:p1:continuous-minimax} attain their minima over all
ancestor-preserving pairs, over their continuous subclass, and
over all continuous pairs. These conclusions allow infinitely many
branch points and infinitely many leaves.
\end{corollary}

\begin{proof}
Write $K_T,K_G$ for the compact cores, $o_T,o_G$ for their roots,
and $b_T,b_G$ for their root heights. If $c<b_T$, then
$T_{\le c}$ is a closed subset of $K_T$ and is compact. If
$c\ge b_T$, then $T_{\le c}$ is the union of $K_T$ and the
attached closed ray segment of length $c-b_T$, and is compact.
Thus every sublevel of $T$ is compact. Each finite height slab
is closed in its upper sublevel, so $T$ is height-slab compact.
Applying the same two cases with $K_G,b_G$ proves compactness
of all sublevels of $G$, and hence height-slab compactness of $G$.

The continuous height functions attain minima $m_T,m_G$ on the
respective compact cores. These are also the minima on the full
trees, because height only increases along either attached ray.
Define the finite nonnegative number
\[
 e=\max\{0,b_G-m_T,b_T-m_G\}.
\]
For $x\in T$, the inequality
$h_T(x)+e\ge m_T+e\ge b_G$ specifies a unique point $A(x)$
on the attached ray of $G$ at height $h_T(x)+e$. For $y\in G$,
the inequality $h_G(y)+e\ge m_G+e\ge b_T$ specifies a unique
point $B(y)$ on the attached ray of $T$ at height $h_G(y)+e$.
These maps preserve ancestors: ordered source points have ordered
heights and their images lie on a single target ray in that same
order. Their exact height shifts and
Lemma~\ref{rt:p1:exact-height} prove continuity.

The point $B(A(x))$ lies on the attached ray of $T$ and has height
$h_T(x)+2e$. This height is at least $b_T$, since
\[
 h_T(x)+2e\ge b_G+e\ge m_G+e\ge b_T.
\]
Hence $x^{\uparrow2e}$ also lies on that ray at the same height.
Uniqueness on the ray gives $B(A(x))=x^{\uparrow2e}$.
Likewise $A(B(y))$ lies on the attached ray of $G$ at height
$h_G(y)+2e$, and
\[
 h_G(y)+2e\ge b_T+e\ge m_T+e\ge b_G.
\]
Thus $A(B(y))=y^{\uparrow2e}$. We have constructed an
$e$-interleaving, so $d_I(T,G)\le e<\infty$.
Proposition~\ref{rt:p1:attainment} now supplies an optimal interleaving
and proves attainment of all four minimax expressions.
Corollary~\ref{rt:p1:continuous-attainment} gives attainment of
the two further expressions over arbitrary continuous pairs.
\end{proof}

A \emph{height-preserving isometry} from $T$ to $G$ is a bijection
$J:T\to G$ satisfying
$d_G(Jx,Jz)=d_T(x,z)$ and $h_G(Jx)=h_T(x)$ for every $x,z\in T$.
The order characterization \eqref{rt:p1:closed-order} shows that
such a bijection and its inverse both preserve ancestors.

\begin{corollary}[Separation and metric consequences]
\label{rt:p1:metric}
For height-slab compact oriented real height trees,
$d_I(T,G)=0$ if and only if there is a height-preserving isometry
between them. On their height-preserving isometry classes,
$d_I$ is an extended metric, allowing the value $+\infty$.
Its restriction to oriented real trees with compact cores is
a finite metric.
\end{corollary}

\begin{proof}
If $d_I(T,G)=0$, Proposition~\ref{rt:p1:attainment} provides a
$0$-interleaving $(A,B)$. Its identities are $BA=\mathrm{id}_T$
and $AB=\mathrm{id}_G$, so $A$ is a bijection with inverse $B$.
Both preserve height and are $1$-Lipschitz. For $x,z\in T$,
\[
 d_T(x,z)=d_T(BAx,BAz)\le d_G(Ax,Az)\le d_T(x,z).
\]
Both inequalities must be equalities, so $A$ is the required
height-preserving isometry. Conversely, a height-preserving
isometry and its inverse are continuous and preserve ancestors,
and their two compositions are identities. They form a
$0$-interleaving, giving $d_I(T,G)=0$.

For completeness, the triangle argument applies without any
finite-leaf assumption. Let $(A_1,B_1)$ be an
$\varepsilon_1$-interleaving between $T,G$, and let $(A_2,B_2)$ be an
$\varepsilon_2$-interleaving between $G,W$.
Here $A_1:T\to G$, $B_1:G\to T$, $A_2:G\to W$, and $B_2:W\to G$.
The continuous ancestor-preserving maps $A_2A_1:T\to W$ and
$B_1B_2:W\to T$ have exact shift $\varepsilon_1+\varepsilon_2$. For $x\in T$, shift
commutation from Lemma~\ref{rt:p1:exact-height} gives
\begin{align*}
 (B_1B_2)(A_2A_1)(x)
 &=B_1\bigl((B_2A_2)(A_1x)\bigr)\\
 &=B_1\bigl((A_1x)^{\uparrow2\varepsilon_2}\bigr)
  =(B_1A_1x)^{\uparrow2\varepsilon_2}\\
 &=x^{\uparrow2(\varepsilon_1+\varepsilon_2)}.
\end{align*}
For $z\in W$, the other composition satisfies
\begin{align*}
 (A_2A_1)(B_1B_2)(z)
 &=A_2\bigl((A_1B_1)(B_2z)\bigr)\\
 &=A_2\bigl((B_2z)^{\uparrow2\varepsilon_1}\bigr)
  =(A_2B_2z)^{\uparrow2\varepsilon_1}\\
 &=z^{\uparrow2(\varepsilon_1+\varepsilon_2)}.
\end{align*}
Thus these maps form an $(\varepsilon_1+\varepsilon_2)$-interleaving.
For height-slab compact trees, if either $d_I(T,G)$ or $d_I(G,W)$ is
infinite, the triangle inequality has infinite right side and is
automatic. If both are finite, Proposition~\ref{rt:p1:attainment} gives
optimal interleavings with $\varepsilon_1=d_I(T,G)$ and
$\varepsilon_2=d_I(G,W)$.
Their composition proves
$d_I(T,W)\le d_I(T,G)+d_I(G,W)$.
Nonnegativity follows from the definition, symmetry follows by
interchanging the two maps, and the identity maps give zero
self-distance. Separation was proved above. On the compact-core
subclass, all distances are finite by
Corollary~\ref{rt:p1:compact-core}.

Finally, the value is independent of the chosen height-isometric
representatives. If $J:T\to T'$ and $L:G\to G'$ are
height-preserving isometries, then an interleaving $(A,B)$ is
transported to $(LAJ^{-1},JBL^{-1})$. The transported maps
preserve ancestors and have the same height shift. Because a
height-preserving isometry maps the unique ancestor of each
point at height $h+u$ to the unique ancestor of its image at
that same height, it commutes with $\uparrow u$. Consequently
the two transported compositions are the required shifts.
Applying the inverse isometries gives the reverse transport,
so the sets of interleaving parameters agree. This proves
well-definedness on isometry classes and completes the metric
assertion.
\end{proof}

Finite merge trees are oriented real trees with compact cores, so Corollary~\ref{rt:p1:metric} contains Corollary~\ref{cor:p1-metric}, which was proved directly from the finite formula. Propositions~\ref{rt:p1:slab-equivalence} and~\ref{rt:p1:attainment} and Corollaries~\ref{rt:p1:compact-core} and~\ref{rt:p1:metric} give Theorem~\ref{thm:p1-C}.

\begin{proof}[Proof of Theorem~\ref{thm:p1-C}]
Let $T,G$ be oriented real height trees whose bounded closed height slabs are compact. By Proposition~\ref{rt:p1:slab-equivalence} this holds if and only if both trees are complete and all their height fibers are compact. If $d_I(T,G)<\infty$, Proposition~\ref{rt:p1:attainment} gives a $d_I(T,G)$-interleaving and shows that this continuous pair attains every infimum of Propositions~\ref{rt:p1:minimax} and~\ref{rt:p1:continuous-minimax}, that is, both infima of Theorem~\ref{thm:p1-B} in each of its three classes. For compact rooted real-tree cores with attached upper rays, Corollary~\ref{rt:p1:compact-core} gives finiteness and attainment, and Corollary~\ref{rt:p1:metric} shows that $d_I$ is a metric on height-preserving isometry classes.
\end{proof}

The unrestricted variational identities and the compactness argument of Proposition~\ref{rt:p1:attainment}
have different hypotheses. The former require only the oriented
real-tree geometry; the latter require compact finite height slabs
and finite interleaving distance. The compact-core corollary verifies
both extra conditions explicitly. The slab hypothesis is a sufficient
condition for attainment, not a necessary condition for every
individual pair. No claim of attainment on an arbitrary noncompact
or nonseparable oriented real tree is being inferred from the
pointwise raising construction.

\section{Limits of the attainment theorem}
\label{sec:p1-nonattainment}

The compactness condition in Proposition~\ref{rt:p1:attainment} is a
sufficient condition on the two trees, not a necessary condition for
each individual pair. Nevertheless, neither completeness alone nor
compactness of individual height fibers alone guarantees attainment.
We prove both statements by explicit examples. The examples concern
attainment only: the equalities of extended infima in
Proposition~\ref{rt:p1:minimax} continue to hold.

\subsection{Compact fibers without completeness}
Removing the endpoint of a ray destroys completeness while keeping every height fiber compact. The distance between the two rays is then not attained.

\begin{proposition}[A missing endpoint]
\label{rt:p1:open-ray-nonattainment}
For every $\delta>0$, the oriented real height trees
\[
 T=[0,\infty),\qquad G=(\delta,\infty),\qquad h_T(t)=t,
 \qquad h_G(t)=t,
\]
with their Euclidean metrics have compact height fibers and satisfy
$d_I(T,G)=\delta$. There is no $\delta$-interleaving between them.
\end{proposition}

\begin{proof}
Each space is a real interval, so the interval between any two points
is its unique arc and has the required Euclidean length. The upward
ray from a point $x$ consists of all points with coordinate at least
$x$. These rays are isometric, are coherent, and intersect in the
ray beginning at the larger of any two starting coordinates. Thus
both spaces satisfy the definition in Section~\ref{rt:p1:section}.
Each height fiber is either empty or a singleton, hence compact.
The sequence $(\delta+1/n)_{n\ge1}$ is Cauchy in $G$ and has no
limit in $G$, so $G$ is not complete.

Fix $\varepsilon>\delta$. Define
\[
 A_\varepsilon:T\longrightarrow G,\quad
 A_\varepsilon(x)=x+\varepsilon,
 \qquad
 B_\varepsilon:G\longrightarrow T,\quad
 B_\varepsilon(y)=y+\varepsilon.
\]
The first image coordinate is at least $\varepsilon>\delta$, and
the second is positive. Thus both maps take values in their asserted
targets. They preserve the usual order, have exact height shift
$\varepsilon$, and are continuous. Direct substitution gives
\[
 B_\varepsilon A_\varepsilon(x)=x+2\varepsilon
       =x^{\uparrow2\varepsilon},\qquad
 A_\varepsilon B_\varepsilon(y)=y+2\varepsilon
       =y^{\uparrow2\varepsilon}.
\]
They form an $\varepsilon$-interleaving. Consequently
$d_I(T,G)\le\delta$, because parameters arbitrarily close to
$\delta$ from above are feasible.

Conversely, an $\varepsilon$-interleaving would send $0\in T$ to a
point of $G$ of height exactly $\varepsilon$. Every point of $G$
has height strictly greater than $\delta$. Therefore every feasible
parameter satisfies $\varepsilon>\delta$. This proves both the
lower bound $d_I(T,G)\ge\delta$ and the absence of an interleaving
at the infimum.
\end{proof}

\subsection{The metric geometry of countable stars}
\label{subsec:p1-stars}
The counterexamples to attainment are stars: a root with an upper ray and possibly infinitely many branches of prescribed lengths hanging below it. Their metric, completeness and ancestor shifts are recorded first.

For a nonempty set $\mathcal L\subset(0,\infty)$ and a number
$c\in\mathbb R$, define the \emph{closed star with an upper ray}
$S(c;\mathcal L)$ as follows. It has a root $o$, an upper ray with
points $Y(u)$ for $u\ge0$, and one closed branch with points
$P(\ell,r)$ for $0\le r\le\ell$ for each $\ell\in\mathcal L$.
Identify $Y(0)$ and all points $P(\ell,0)$ with $o$. Apart from
these identifications, all displayed points are distinct. On one arm
use the difference of radial coordinates as distance; on two
different arms use their sum. Explicitly,
\begin{align*}
 d(Y(u),Y(v))&=|u-v|,\\
 d(P(\ell,r),P(\ell,s))&=|r-s|,\\
 d(P(\ell,r),P(\ell',s))&=r+s\quad(\ell\ne\ell'),\\
 d(P(\ell,r),Y(u))&=r+u.
\end{align*}
These formulas agree whenever a radial coordinate is zero. Define
\[
 h(Y(u))=c+u,\qquad h(P(\ell,r))=c-r.
\]
The two formulas give $h(o)=c$.

\begin{lemma}[Geometry and completeness of a star]
\label{rt:p1:star-geometry}
The space $S(c;\mathcal L)$ is a complete oriented real height
tree. If $\mathcal L$ is countable, it is separable. For $v\ge0$,
its ancestor shifts are
\begin{equation}
 Y(u)^{\uparrow v}=Y(u+v),\qquad
 P(\ell,r)^{\uparrow v}=
 \begin{cases}
  P(\ell,r-v),&v<r,\\
  Y(v-r),&v\ge r.
 \end{cases}
 \label{rt:p1:star-shifts}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the formulas define a metric.} The distance formulas are
nonnegative and symmetric, and they vanish only for points identified
in the construction. For the triangle inequality
$d(x,z)\le d(x,w)+d(w,z)$, let $r,s,t\ge0$ be the radial coordinates
of $x,z,w$; the root is assigned to any convenient arm. The five
possible configurations give
\begin{align*}
 &x,z,w\text{ on one arm:}&|r-s|&\le|r-t|+|t-s|;\\
 &x,z\text{ on one arm, }w\text{ on another:}&|r-s|&\le r+s\le(r+t)+(t+s);\\
 &x,z\text{ on different arms, }w\text{ on the arm of }x:&r+s&\le|r-t|+(t+s);\\
 &x,z\text{ on different arms, }w\text{ on the arm of }z:&r+s&\le(r+t)+|t-s|;\\
 &x,z,w\text{ on three different arms:}&r+s&\le(r+t)+(t+s).
\end{align*}
The third and fourth lines use $|r-t|\ge r-t$ and $|t-s|\ge s-t$.

\emph{Step 2: standard paths.} Two points on one arm are joined by the
interval between their coordinates. Two points on different arms are
joined by the two radial intervals from them to $o$. By the distance
formulas, each such path is isometric to an interval whose length is
the distance of its endpoints. Call it the \emph{standard path} $\Pi$
between its endpoints $x\ne z$.

\emph{Step 3: standard paths are the unique arcs.} Let $\Sigma$ be the
image of any arc from $x$ to $z$. First, every point $w\in\Pi$ other
than $x,z$ separates $x$ from $z$. If $w=o$, the arm of $x$ without $o$
and the union of the other arms without $o$ are disjoint and cover
$S(c;\mathcal L)\setminus\{o\}$; each is open, because a point of
radial coordinate $r>0$ has its open ball of radius $r$ inside its own
arm, all points of other arms being at distance at least $r$. If $w$
has radial coordinate $t>0$ on an arm, the points of that arm with
radial coordinate greater than $t$ and all remaining points other than
$w$ form two disjoint open sets covering
$S(c;\mathcal L)\setminus\{w\}$, by the same estimate with $r-t$ in
place of $r$. In both cases $x$ and $z$ lie in different sets, because
$w$ lies strictly between them on $\Pi$. A connected set containing
$x$ and $z$ must therefore contain $w$; applied to $\Sigma$, this gives
$\Pi\subseteq\Sigma$. Second, $\Sigma$ is homeomorphic to $[0,1]$ with
$x,z$ corresponding to $0,1$, and $\Pi$ is a connected subset of
$\Sigma$ containing both endpoints. A connected subset of $[0,1]$
containing $0$ and $1$ is all of $[0,1]$, so $\Pi=\Sigma$. This proves
uniqueness of arcs and the real-tree property.

\emph{Step 4: the upward rays and the shifts.} For $v\ge0$ define the
points on the right of \eqref{rt:p1:star-shifts}. Their heights and
their distances from the starting point are
\begin{align*}
 h(Y(u+v))&=c+u+v=h(Y(u))+v,& d(Y(u),Y(u+v))&=v,\\
 h(P(\ell,r-v))&=c-(r-v)=h(P(\ell,r))+v,& d(P(\ell,r),P(\ell,r-v))&=v,\\
 h(Y(v-r))&=c+(v-r)=h(P(\ell,r))+v,& d(P(\ell,r),Y(v-r))&=r+(v-r)=v,
\end{align*}
where the second line concerns $v<r$ and the third $v\ge r$.
More generally, the distance between the points with parameters
$v\le v'$ on one of these rays is $v'-v$, by the same three formulas.
Hence $v\mapsto x^{\uparrow v}$, defined by \eqref{rt:p1:star-shifts}, is
an isometric ray starting at $x$ and parametrized by the increase of
height; this is property~(1) of an oriented real height tree, with
$\gamma_x(h(x)+v)=x^{\uparrow v}$. Following one of these rays from any
of its later points gives the same ray, which is the coherence
property~(2). For property~(3): two rays from one branch coincide from
their shallower starting point on; two rays from different branches
coincide from $o$ on; if one starting point is on the upper ray, the
common ray begins at that point, and if both are, it begins at the one
with the larger coordinate. In every case the intersection is the ray
of a point. This verifies the axioms and proves
\eqref{rt:p1:star-shifts}.

\emph{Step 5: completeness.} Let $(x_n)$ be a Cauchy sequence and put
$r_n=d(x_n,o)$. The triangle inequality gives
\[
 |r_n-r_m|\le d(x_n,x_m),
\]
so $(r_n)$ converges in $\mathbb R$ to a number $r\ge0$. If $r=0$, then
$d(x_n,o)=r_n\to0$ and $x_n\to o$. If $r>0$, choose an index $n_0$ such
that, for all $n,m\ge n_0$,
\[
 r_n\ge r/2,\qquad d(x_n,x_m)<r.
\]
Two such points on different arms would have distance
$r_n+r_m\ge r$, which is impossible. Hence all terms after $n_0$ lie on
one arm. That arm is isometric to a closed interval $[0,\ell]$ or to
$[0,\infty)$, each of which is complete, so $(x_n)$ converges to a
point of that arm.

\emph{Step 6: separability.} When $\mathcal L$ is countable, take all
points with nonnegative rational radial coordinate on each arm, within
the permitted coordinate interval. This is a countable union of
countable sets. It is dense on each arm, including each finite
endpoint by approximation from below, and every point belongs to an
arm. Thus the star is separable.
\end{proof}

When distinguishing two stars, use subscripts $T,G$ on $Y,P$ and
$o$. A branch label is a length, and a radial coordinate is a depth
on that branch or a coordinate on the upper ray. These two kinds of
points must be distinguished when verifying composition identities.

\subsection{Explicit paired-branch interleavings}
The non-attainment proof for complete stars uses explicit interleavings at parameters arbitrarily close to the distance. They are built by pairing the branches of the two stars.

\begin{lemma}[Paired branches with inclusive capacity bounds]
\label{rt:p1:paired-star-interleaving}
Let $\delta,\eta\ge0$, and let
\[
 T=S(0;\mathcal L_1),\qquad G=S(\delta;\mathcal L_2)
\]
for nonempty positive length sets $\mathcal L_1,\mathcal L_2$.
Suppose a bijection $\phi:\mathcal L_1\to\mathcal L_2$ satisfies
\begin{equation}
 \ell-\eta\le\phi(\ell),\qquad
 \phi(\ell)-(2\delta+\eta)\le \ell
 \quad(\ell\in\mathcal L_1).
 \label{rt:p1:star-capacities}
\end{equation}
Then the maps defined below form an $\varepsilon$-interleaving,
where $\varepsilon=\delta+\eta$:
\begin{align}
 A_\eta(Y_T(u))&=Y_G(u+\eta),\qquad
 B_\eta(Y_G(v))=Y_T(v+2\delta+\eta),
 \label{rt:p1:paired-ray-maps}\\
 A_\eta(P_T(\ell,r))&=
 \begin{cases}
  Y_G(\eta-r),&0\le r\le\eta,\\
  P_G(\phi(\ell),r-\eta),&r>\eta,
 \end{cases}
 \label{rt:p1:paired-forward}\\
 B_\eta(P_G(\ell',s))&=
 \begin{cases}
  Y_T(2\delta+\eta-s),&0\le s\le2\delta+\eta,\\
  P_T(\phi^{-1}(\ell'),s-(2\delta+\eta)),&s>2\delta+\eta.
 \end{cases}
 \label{rt:p1:paired-reverse}
\end{align}
The capacity bounds are non-strict: the formulas allow images at
finite branch endpoints.
\end{lemma}

\begin{proof}
We verify that the formulas define maps. In the second case of
\eqref{rt:p1:paired-forward}, the target depth is positive and
\[
 r-\eta\le \ell-\eta\le\phi(\ell).
\]
In the second case of \eqref{rt:p1:paired-reverse}, write
$\ell=\phi^{-1}(\ell')$. Its target depth is positive and
\[
 s-(2\delta+\eta)\le \ell'-(2\delta+\eta)\le \ell.
\]
The ray coordinates in the first cases are nonnegative by the
conditions selecting those cases. At the source root, the forward
branch formula gives $Y_G(\eta)$ independently of the branch label,
which agrees with the first formula in
\eqref{rt:p1:paired-ray-maps} at $u=0$. The reverse formula gives
$Y_T(2\delta+\eta)$ independently of its branch label, agreeing
with the second ray formula at $v=0$. At the transition depth
$r=\eta$ or $s=2\delta+\eta$, the target is the respective
root. The piecewise descriptions are therefore consistent.

Both maps preserve ancestors. The two maps have the same form:
for a threshold $\mu\ge0$ and a bijection $\psi$ between the
branch labels, a map $F$ from one star to another sends the
upper-ray point of coordinate $u$ to the target upper-ray point of
coordinate $u+\mu$, and sends the branch point of label $\ell$ and
depth $r$ to the target upper-ray point of coordinate $\mu-r$ if
$r\le\mu$, and to the branch point of label $\psi(\ell)$ and depth
$r-\mu$ if $r>\mu$. For $A_\eta$ take $\mu=\eta$ and
$\psi=\phi$; for $B_\eta$ take $\mu=2\delta+\eta$ and
$\psi=\phi^{-1}$. By \eqref{rt:p1:star-shifts}, the ancestors of a
point $p$ are exactly the points $p^{\uparrow v}$, $v\ge0$. It
therefore suffices to prove
\begin{equation}
 F(p^{\uparrow v})=F(p)^{\uparrow v}\qquad(v\ge0)
 \label{rt:p1:threshold-commute}
\end{equation}
for every point $p$, because then the image of each ancestor of $p$ is
an ancestor of $F(p)$. On the upper ray,
$F(Y(u)^{\uparrow v})=F(Y(u+v))=Y'(u+v+\mu)=F(Y(u))^{\uparrow v}$,
where $Y'$ denotes the target upper ray. For a branch point
$p=P(\ell,r)$ there are three cases.
\begin{enumerate}
\item If $v\ge r$, then $p^{\uparrow v}=Y(v-r)$ and
      $F(p^{\uparrow v})=Y'(v-r+\mu)$. If $r\le\mu$, then
      $F(p)^{\uparrow v}=Y'(\mu-r)^{\uparrow v}=Y'(\mu-r+v)$.
      If $r>\mu$, then $v\ge r>r-\mu$, and
      $F(p)^{\uparrow v}=P'(\psi(\ell),r-\mu)^{\uparrow v}
      =Y'(v-r+\mu)$.
\item If $v<r$ and $r-v\le\mu$, then
      $F(p^{\uparrow v})=F(P(\ell,r-v))=Y'(\mu-r+v)$. If
      $r\le\mu$, this is $Y'(\mu-r)^{\uparrow v}$. If
      $r>\mu$, then $v\ge r-\mu$ and
      $P'(\psi(\ell),r-\mu)^{\uparrow v}=Y'(v-r+\mu)$.
\item If $v<r$ and $r-v>\mu$, then $r>\mu$, and both
      $F(P(\ell,r-v))$ and $P'(\psi(\ell),r-\mu)^{\uparrow v}$
      equal $P'(\psi(\ell),r-\mu-v)$, because $v<r-\mu$.
\end{enumerate}
In each case \eqref{rt:p1:threshold-commute} holds. Here $P'$ denotes
the branch points of the target star.

The exact height identities follow in every case. On the two
upper rays,
\[
 h_G(A_\eta Y_T(u))=\delta+u+\eta=u+\varepsilon,
\]
\[
 h_T(B_\eta Y_G(v))=v+2\delta+\eta
                 =(\delta+v)+\varepsilon.
\]
For a forward branch image, both cases of
\eqref{rt:p1:paired-forward} have height
$\delta+\eta-r=-r+\varepsilon$.
For a reverse branch image, both cases of
\eqref{rt:p1:paired-reverse} have height
$2\delta+\eta-s=(\delta-s)+\varepsilon$.
Lemma~\ref{rt:p1:exact-height} now implies that both maps are
$1$-Lipschitz and therefore continuous.

It remains to verify the two compositions as identities of points,
including their upper-ray coordinates. On the source upper rays,
substitution in \eqref{rt:p1:paired-ray-maps} gives
\[
 B_\eta A_\eta Y_T(u)=Y_T(u+2\delta+2\eta)
                    =Y_T(u+2\varepsilon),
\]
\[
 A_\eta B_\eta Y_G(v)=Y_G(v+2\delta+2\eta)
                    =Y_G(v+2\varepsilon).
\]
These are the required shifts by \eqref{rt:p1:star-shifts}.

For a point $P_T(\ell,r)$ there are three cases.
If $0\le r\le\eta$, the first map gives $Y_G(\eta-r)$,
and the second gives
\[
 B_\eta A_\eta P_T(\ell,r)
 =Y_T(\eta-r+2\delta+\eta)=Y_T(2\varepsilon-r).
\]
If $\eta<r\le2\varepsilon$, the first image is
$P_G(\phi(\ell),r-\eta)$. Its depth satisfies
$r-\eta\le2\varepsilon-\eta=2\delta+\eta$, so the
first case of \eqref{rt:p1:paired-reverse} applies and gives
\[
 B_\eta A_\eta P_T(\ell,r)
 =Y_T(2\delta+\eta-(r-\eta))=Y_T(2\varepsilon-r).
\]
If $r>2\varepsilon$, that depth is greater than
$2\delta+\eta$, so the second case applies. The inverse branch
label is $\phi^{-1}(\phi(\ell))=\ell$, and
\[
 B_\eta A_\eta P_T(\ell,r)
 =P_T(\ell,r-\eta-(2\delta+\eta))
 =P_T(\ell,r-2\varepsilon).
\]
The three cases agree exactly with
$P_T(\ell,r)^{\uparrow2\varepsilon}$ in
\eqref{rt:p1:star-shifts}. A case whose interval is empty requires
no points to be checked; thus the argument also covers zero
parameters.

For a point $P_G(\ell',s)$ the three cases use the reverse threshold.
If $0\le s\le2\delta+\eta$, the first image under $B_\eta$
is $Y_T(2\delta+\eta-s)$, and
\[
 A_\eta B_\eta P_G(\ell',s)
 =Y_G(2\delta+\eta-s+\eta)=Y_G(2\varepsilon-s).
\]
If $2\delta+\eta<s\le2\varepsilon$, put
$\ell=\phi^{-1}(\ell')$. The first image is
$P_T(\ell,s-(2\delta+\eta))$, whose depth is at most
$2\varepsilon-(2\delta+\eta)=\eta$. The first case of
\eqref{rt:p1:paired-forward} gives
\[
 A_\eta B_\eta P_G(\ell',s)
 =Y_G(\eta-(s-(2\delta+\eta)))=Y_G(2\varepsilon-s).
\]
If $s>2\varepsilon$, this intermediate depth is greater than
$\eta$, and the second case gives branch label
$\phi(\phi^{-1}(\ell'))=\ell'$ and depth
\[
 s-(2\delta+\eta)-\eta=s-2\varepsilon.
\]
Thus the final point is $P_G(\ell',s-2\varepsilon)$.
Again all three cases are exactly
$P_G(\ell',s)^{\uparrow2\varepsilon}$.
Both composition identities, both exact height identities, ancestor
preservation, and continuity have now been established.
\end{proof}

\subsection{Complete trees with a positive unattained distance}
Two stars whose branch lengths are dense in $(1,2)$, with the length $2$ present in one star only, are at a positive distance that is approached by paired-branch interleavings but not attained.

Fix $\theta=\sqrt{2}/10$, and define the length sets
\begin{equation}
 \mathcal L_1=(\mathbb Q\cap(1,2))\cup\{2\},\qquad
 \mathcal L_2=(\mathbb Q+\theta)\cap(1,2).
 \label{rt:p1:dense-length-sets}
\end{equation}
Both sets are countably infinite and dense in $(1,2)$. Translation
by $\theta$ preserves density: for any interval $(u,v)\subset(1,2)$,
a rational number in $(u-\theta,v-\theta)$ gives a point of
$\mathcal L_2\cap(u,v)$. Each nonempty open subinterval contains
infinitely many points of each set. Otherwise a smaller open
subinterval avoiding its finitely many points would contradict
density. The endpoint $2$ belongs to $\mathcal L_1$ and not to
$\mathcal L_2$.

\begin{lemma}[Arbitrarily close bijections of the length sets]
\label{rt:p1:close-length-bijection}
For every $\eta>0$ there is a bijection
$\phi_\eta:\mathcal L_1\to\mathcal L_2$ satisfying
\[
 |\phi_\eta(\ell)-\ell|<\eta\qquad(\ell\in\mathcal L_1).
\]
\end{lemma}

\begin{proof}
Choose enumerations of the two sets without repetition. Starting
with the empty finite partial bijection, perform the following two
steps at each stage. First, take the first element $\ell$ of the
enumeration of $\mathcal L_1$ not yet in its domain. Choose an unused
$\ell'\in\mathcal L_2$ with $|\ell'-\ell|<\eta$ and add $\ell\mapsto \ell'$.
Such a point exists because $(\ell-\eta,\ell+\eta)\cap(1,2)$ is a
nonempty open interval, also when $\ell=2$, and contains infinitely
many points of $\mathcal L_2$, whereas only finitely many have been
used. Second, take the first element $\ell'$ of the enumeration of
$\mathcal L_2$ not yet in the image. Choose an unused
$\ell\in\mathcal L_1$ with $|\ell-\ell'|<\eta$ and add $\ell\mapsto \ell'$.
The same argument, using density of $\mathcal L_1$ and $1<\ell'<2$,
proves the existence of this choice.

Let $\phi^{(j)}$ be the finite partial bijection obtained after $j$
stages. At every stage the map remains injective, since both choices
use an unused point in the domain and an unused point in the image,
and every added pair obeys the asserted strict bound:
\[
 \phi^{(j)}\subseteq\phi^{(j+1)},\qquad
 |\phi^{(j)}(\ell)-\ell|<\eta\quad\text{for every }\ell\text{ in the domain of }\phi^{(j)} .
\]
After $j$
stages, the first $j$ elements of the enumeration of $\mathcal L_1$
belong to the domain: each first step fills the first missing
element, and the second steps can only add more elements.
The analogous statement holds for the first $j$ elements of
$\mathcal L_2$ in the image, using the second steps. The union of
all these finite partial bijections is therefore defined on all
of $\mathcal L_1$, is one-to-one, and has image all of
$\mathcal L_2$. It is the required bijection.
\end{proof}

\begin{proposition}[Positive-distance nonattainment on complete stars]
\label{rt:p1:complete-star-nonattainment}
Let $\delta>0$ and use the length sets in
\eqref{rt:p1:dense-length-sets}. The trees
\[
 T_{\mathcal L_1}=S(0;\mathcal L_1),\qquad
 G_{\mathcal L_2}=S(\delta;\mathcal L_2)
\]
are complete and separable oriented real height trees, each having
a noncompact height fiber. They satisfy
\[
 d_I(T_{\mathcal L_1},G_{\mathcal L_2})=\delta,
\]
but admit no $\delta$-interleaving. None of the four minimax
infima in \eqref{rt:p1:minimax-four}--\eqref{rt:p1:minimax-up}
is attained for this pair.
\end{proposition}

\begin{proof}
Lemma~\ref{rt:p1:star-geometry} proves completeness, separability,
and the oriented real height tree properties. Every branch in
either tree has length greater than $1$. The points of depth $1$
on their distinct branches therefore exist, and by the distance
formula for different arms their pairwise distance is
\[
 d\bigl(P(\ell,1),P(\tilde\ell,1)\bigr)=1+1=2\qquad(\ell\ne\tilde\ell).
\]
In $T_{\mathcal L_1}$ these points form the fiber
of height $-1$, and in $G_{\mathcal L_2}$ they form the fiber of
height $\delta-1$. Neither fiber is compact. To see this directly,
cover a putatively compact fiber by open metric balls of radius
$1/2$. Compactness would give a finite subcover. Each ball contains
at most one of these points, since two points in the ball would
have distance less than $1$, contradicting their distance $2$.
This cannot cover infinitely many points.

The point $P_T(2,2)$ exists and has height $-2$. Every point of
$G_{\mathcal L_2}$ has height strictly greater than $\delta-2$:
on branch $\ell'$ its height is at least $\delta-\ell'>\delta-2$,
and on the upper ray it is at least $\delta$. An
$\varepsilon$-interleaving would have to send $P_T(2,2)$ to
height $-2+\varepsilon$. Hence
\[
 -2+\varepsilon>\delta-2,
 \quad\hbox{and therefore}\quad \varepsilon>\delta.
\]
This gives $d_I(T_{\mathcal L_1},G_{\mathcal L_2})\ge\delta$
and excludes the parameter $\delta$ itself.

For the upper bound, let $\eta>0$ and take the bijection
$\phi_\eta$ from Lemma~\ref{rt:p1:close-length-bijection}.
Its bound implies
\[
 \ell-\eta<\phi_\eta(\ell),\qquad
 \phi_\eta(\ell)-(2\delta+\eta)<\ell-2\delta\le \ell.
\]
Thus it satisfies both inclusive capacity bounds in
\eqref{rt:p1:star-capacities}. Lemma~\ref{rt:p1:paired-star-interleaving}
provides the explicit $(\delta+\eta)$-interleaving
\eqref{rt:p1:paired-ray-maps}--\eqref{rt:p1:paired-reverse}.
Such a parameter exists for every $\eta>0$, so
$d_I(T_{\mathcal L_1},G_{\mathcal L_2})\le\delta$.
Together with the lower bound this proves the asserted value
and its nonattainment.

By Proposition~\ref{rt:p1:minimax}, each of the four minimax infima
equals this same finite number $\delta$. If a pair of maps
attained one of them, its corresponding cost would be at most
$\delta$. The raising construction in
\eqref{rt:p1:raising} would then produce a
$\delta$-interleaving. This contradicts the endpoint obstruction
just proved. No one of these infima is therefore a minimum.
\end{proof}

In particular, choosing $\delta=1/4$ gives an explicit complete-tree
counterexample at a positive finite distance. Completeness cannot
replace the compactness control in Proposition~\ref{rt:p1:attainment}.
Together with Proposition~\ref{rt:p1:open-ray-nonattainment}, this
also shows why the complete-space and compact-fiber requirements
in the height-slab criterion cannot simply be discarded separately.

\subsection{Finite analogues with exact optimal values}

The following finite family tests the same explicit map formulas,
including equality at a finite target endpoint. It is a family of
finite analogues; it is not a sequence converging to the complete
infinite stars in interleaving distance.

\begin{proposition}[Exact distances for finite paired stars]
\label{rt:p1:finite-star-values}
For $N\ge1$ and $\delta>0$, set
\[
 \mathcal L_{1,N}=\left\{1+\frac jN:1\le j\le N\right\},
 \qquad
 \mathcal L_{2,N}=\left\{1+\frac{j-1/2}{N}:1\le j\le N\right\},
\]
\[
 T_N=S(0;\mathcal L_{1,N}),\qquad
 G_N=S(\delta;\mathcal L_{2,N}).
\]
Then
\[
 d_I(T_N,G_N)=\delta+\frac1{2N},
\]
and this distance is attained by the paired-branch maps in
Lemma~\ref{rt:p1:paired-star-interleaving}.
\end{proposition}

\begin{proof}
Put $\eta_N=1/(2N)$ and write
$\ell_j=1+j/N$, $\ell'_j=1+(j-1/2)/N$. The largest source branch
has length $\ell_N=2$, and the largest target branch has length
$\ell'_N=2-\eta_N$. The minimum heights are consequently
\[
 \min h_{T_N}=-2,
 \qquad
 \min h_{G_N}=\delta-2+\eta_N.
\]
If an $\varepsilon$-interleaving exists, its forward image of
the source leaf of height $-2$ must belong to $G_N$ and have
height $-2+\varepsilon$. Thus
\[
 -2+\varepsilon\ge\delta-2+\eta_N,
 \quad\hbox{so}\quad \varepsilon\ge\delta+\eta_N.
\]

Pair $\ell_j$ with $\ell'_j$. This defines a bijection
$\phi_N:\mathcal L_{1,N}\to\mathcal L_{2,N}$. The identities
\[
 \ell_j-\eta_N=\ell'_j,\qquad
 \ell'_j-(2\delta+\eta_N)=\ell_j-2\delta-2\eta_N\le \ell_j
\]
verify \eqref{rt:p1:star-capacities} with its non-strict
inequalities. Lemma~\ref{rt:p1:paired-star-interleaving}
therefore gives a $(\delta+\eta_N)$-interleaving, including
the case in which the forward image is a branch endpoint.
This attains the preceding lower bound.
\end{proof}

The scalar values in Proposition~\ref{rt:p1:finite-star-values}
converge to the value in
Proposition~\ref{rt:p1:complete-star-nonattainment}. The finite trees themselves, however, do not approach the infinite ones.

\begin{proposition}[Convergence of values is not convergence of trees]
\label{rt:p1:finite-star-nonconvergence}
For every $N\ge1$,
\[
 d_I(T_{\mathcal L_1},T_N)=1,
 \qquad d_I(G_{\mathcal L_2},G_N)=1.
\]
\end{proposition}

\begin{proof}
In each comparison the two trees have the same root height. For either comparison, suppose an $\varepsilon$-interleaving
exists with $0\le\varepsilon<1$. Choose
$p\in(\max\{2\varepsilon,1\},2)$. The infinite star has
infinitely many branches of length greater than $p$. Their points
at depth $p$ have a common height $c-p$, where $c$ is the common
root height. Their forward images all have height
$c-p+\varepsilon<c$ in the finite star. In a finite star with $N$
branches, a point of height $c-q$ with $q>0$ is the point of depth
$q$ on a branch of length at least $q$, and each branch contains at
most one such point. A height fiber below the root therefore has at
most $N$ points. On the other hand, the return identity
sends each of these source points to depth
$p-2\varepsilon>0$ on its original branch. These returned points
are distinct. Hence their forward images must have been distinct,
which is impossible in a fiber of at most $N$ points. This proves
the lower bound $1$ for both distances.

For the reverse bound, each tree has all branch lengths at most
$2$ and has a branch of length greater than $1$. Choose one such
branch in each tree. In either direction, map an upper-ray point
of coordinate $u$ to coordinate $u+1$ in the target. Map a branch
point of depth $r\le1$ to the target upper-ray point of coordinate
$1-r$, and a branch point of depth $r>1$ to depth $r-1$ on the
chosen target branch, independently of its source branch. The
latter depth is at most $1$, so the maps are well-defined. They
are maps of the form $F$ considered in the proof of
Lemma~\ref{rt:p1:paired-star-interleaving}, with threshold $\mu=1$ and
with $\psi$ the constant map onto the chosen target branch. The
verification of \eqref{rt:p1:threshold-commute} there does not use
injectivity of $\psi$, so both maps preserve ancestors. If $c$ is the
common root height, their heights are
\[
 h\bigl(F(Y(u))\bigr)=c+u+1,\qquad
 h\bigl(F(P(\ell,r))\bigr)=\begin{cases}c+(1-r),&r\le1,\\ c-(r-1),&r>1,\end{cases}
\]
that is, the source height plus $1$ in every case, and
Lemma~\ref{rt:p1:exact-height} supplies continuity. An upper-ray
point returns to coordinate $u+2$. For a branch point with
$r\le1$, the first image is on the upper ray and the second is
at coordinate $2-r$. For $1<r\le2$, the first image has branch
depth $r-1\le1$ and the second is again on the upper ray at
coordinate $1-(r-1)=2-r$. Since every branch length is at most
$2$, these returns are exactly the shifts by $2$ in
\eqref{rt:p1:star-shifts}. The same computation applies in the
reverse direction. Thus these maps form a $1$-interleaving and
prove the stated upper bounds.
\end{proof}

Propositions~\ref{rt:p1:open-ray-nonattainment}, \ref{rt:p1:complete-star-nonattainment}, \ref{rt:p1:finite-star-values} and~\ref{rt:p1:finite-star-nonconvergence} give Theorem~\ref{thm:p1-D}.

\begin{proof}[Proof of Theorem~\ref{thm:p1-D}]
Let $\delta>0$. Proposition~\ref{rt:p1:open-ray-nonattainment} gives oriented real height trees with compact height fibers at interleaving distance $\delta$ with no $\delta$-interleaving. Proposition~\ref{rt:p1:complete-star-nonattainment} gives complete separable countably branching stars $T_{\mathcal L_1},G_{\mathcal L_2}$ at interleaving distance $\delta$ with no optimal interleaving. Proposition~\ref{rt:p1:finite-star-values} gives the finite stars $T_N,G_N$ with
\[
 d_I(T_N,G_N)=\delta+\frac1{2N}\longrightarrow\delta=d_I(T_{\mathcal L_1},G_{\mathcal L_2})\qquad(N\to\infty),
\]
each value being attained, and Proposition~\ref{rt:p1:finite-star-nonconvergence} gives $d_I(T_{\mathcal L_1},T_N)=d_I(G_{\mathcal L_2},G_N)=1$ for every $N$.
\end{proof}

\section{Concluding remarks}
\label{sec:p1-scope}
Theorems~\ref{thm:p1-A}--\ref{thm:p1-D} answer Pegoraro's question in its scalar form, extend the answer to trees with infinitely many branches, and delimit exactly when the optimum is attained. Their consequences are collected here.

For finite merge trees, Theorem~\ref{thm:p1-A} settles Pegoraro's conjecture in its scalar form: it identifies the interleaving distance with the minimum of the four-error cost, combined by an inner maximum and measured by suprema over the full trees, and the minimum is attained among ancestor-preserving maps, among continuous ancestor-preserving maps and among all continuous maps. The aggregation is part of the correct statement, not a convention: with an inner minimum the identity fails already for two-leaf trees with injective vertex heights and root degree two (Proposition~\ref{prop:p1-translated-fork}), which belong to the original class of~\cite[Definition~3 and Assumption~1(G)]{pegoraro2025}. Suprema are needed as well, because an error on an upper ray need not attain its supremum; restricting to the pairs whose pointwise maxima exist leaves the finite optimum unchanged (Section~\ref{subsec:p1-why-suprema}).

Because the identity is constructive, every candidate pair is a certificate. A pair of maps of cost $\varepsilon$, whatever produced it (a matching heuristic, a numerical optimizer or a combinatorial search), is turned by ancestral raising into an exact $\varepsilon$-interleaving with $1$-Lipschitz maps, so its cost is a certified upper bound for $d_I$. The same holds for the one-sided cost, which uses only upward height errors and the heights of common ancestors, has the same minimum, never exceeds the four-error cost, and can be strictly smaller at a fixed pair (Proposition~\ref{prop:p1-fork-ray}). For finite trees the leaf-map formula of Theorem~\ref{thm:p1-exact-leaf-maps} makes the optimum effective: a minimizing pair is found among finitely many index maps, every image on every edge and on the upper ray is explicit (Section~\ref{sec:p1-certificates}), and for rational heights all comparisons are exact. The enumeration is exponential in the leaf counts; its role is that of a complete certificate and of a self-contained proof of the established formula~\cite[Lemma~4.1]{pinedaLeaf2026}, while efficient exact algorithms are developed in~\cite{sea2026}.

No finiteness is needed for the identity itself: Theorem~\ref{thm:p1-B} holds on every oriented real height tree, with infinitely many leaves and branch points, without compactness, separability or a locally finite cell structure, and in the extended sense when the distance is infinite. The raising argument is pointwise: it uses only unique ancestors at higher levels, the intrinsic path-distance formula and common ancestors. The candidate maps may be ancestor preserving without being continuous, or continuous without preserving ancestors, but they cannot drop both requirements: for unrestricted set maps the infimum of the costs vanishes at positive distance (Proposition~\ref{rt:p1:arbitrary-maps-fail}). The variational characterization therefore extends the finite-leaf characterizations of Beurskens et al.~\cite{beurskens2026} and Gasparovic et al.~\cite{gasparovic2025}, and the locally finite class of Bauer, Bjerkevik and Fluhr~\cite{bauerBjerkevikFluhr2025}, to the full class of oriented real trees, for the two path-return costs specified here.

Attainment, in contrast, is delimited by compact height slabs, and Theorem~\ref{thm:p1-C} separates it from the identity. When every bounded height slab is compact, equivalently when the trees are complete with compact height fibers, a finite distance is always realized by an optimal interleaving, which minimizes both costs in all three candidate classes at once. This covers every compact rooted real tree with an attached upper ray, on whose height-isometry classes $d_I$ is therefore a finite metric, and extends the finite attainment of Beurskens et al.~\cite[Theorem~6]{beurskens2026} to trees with infinitely many leaves and branch points; it also covers trees unbounded below, such as the oriented line, so the condition is strictly weaker than compactness of sublevel sets. Theorem~\ref{thm:p1-D} shows that the condition cannot be split: compact fibers without completeness fail already for an open ray, and complete countably branching stars have a positive distance that no interleaving attains, although their finite analogues attain values converging to it. The slab condition is sufficient for attainment; it is not claimed to be necessary for each individual pair of trees.

All of these conclusions have analytic proofs. The computations of Section~\ref{sec:p1-code} test explicit formulas and are not used in any proof.

\section{Code availability and reproducibility}
\label{sec:p1-code}
The computations described below test explicit formulas of Sections~\ref{sec:p1-examples}--\ref{sec:p1-nonattainment}; none of them is used in a proof. The code, the recorded outputs and the instructions for running them are archived on Zenodo under the MIT license~\cite{codeI}, \doi{10.5281/zenodo.24989327}.

\emph{Exact checks.} A Python program that uses only the standard library and exact rational arithmetic recomputes, by exhaustive enumeration of the finite leaf-map formula of Theorem~\ref{thm:p1-exact-leaf-maps}, the interleaving distance of every explicit finite example: the rays of Proposition~\ref{prop:p1-ray-distance}, the translated fork of Proposition~\ref{prop:p1-translated-fork}, the fork and the ray of Proposition~\ref{prop:p1-fork-ray}, the protected leaf-height change of Proposition~\ref{prop:p1-protected-birth} and Remark~\ref{rem:p1-protected-range}, the trees of Proposition~\ref{rt:p1:arbitrary-maps-fail}, and the paired stars of Proposition~\ref{rt:p1:finite-star-values} with $N\le5$ branches and $\delta\in\{1/4,1\}$. The $25$ computed values coincide with the stated ones.

\emph{GPU check of the paired stars.} An exact-integer program on an NVIDIA GeForce RTX~3050 GPU checked the paired stars of Proposition~\ref{rt:p1:finite-star-values} with $64$, $128$, $256$, $512$, $1024$ and $2048$ branches. At $33\,558\,336$ integer depth points it tested the branch capacities, the exact height shifts and the composition identities, in truncated branch depth, for the maps of Lemma~\ref{rt:p1:paired-star-interleaving}; the complete point identities are proved in that lemma. An independent exact rational program on the CPU checked $767$ further cases. No discrepancy occurred.

\emph{How to run.} In the archive, the command \texttt{python run\_all.py} compares the SHA-256 hashes of the GPU sources with those stored in the recorded report and runs the exact checks; it needs Python~3.9 or later and takes a few seconds. Repeating the GPU run requires an NVIDIA GPU and the CUDA toolkit.

The finite families are analogues of the explicit formulas, not a sequence of trees converging to the infinite counterexample: by Proposition~\ref{rt:p1:finite-star-nonconvergence} they stay at interleaving distance one from the infinite stars. Neither the compactness argument of Proposition~\ref{rt:p1:attainment} nor the infinite-tree counterexample is deduced from numerical sampling.

\end{document}